\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,top=24mm,bottom=23mm,headheight=16pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,array,xcolor,fancyhdr,amsthm,titlesec,needspace,tikz}
\usetikzlibrary{calc,arrows.meta,positioning}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{charter}
\usepackage[scaled=.94]{helvet}

\definecolor{ink}{HTML}{15334B}
\definecolor{sea}{HTML}{006D69}
\definecolor{aqua}{HTML}{E8F4F2}
\definecolor{copper}{HTML}{984018}
\definecolor{sand}{HTML}{FBEBDD}
\definecolor{slate}{HTML}{486172}
\usepackage[hypertexnames=false,colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Latchezar P. Tomov},pdftitle={Arithmetic tensor geometry and algebraic topology: How divisibility counts encode a triangulated surface},pdfsubject={How divisibility counts encode a triangulated surface}}
\titleformat{\section}{\raggedright\sffamily\color{ink}\bfseries\Large}{\thesection.}{0.5em}{}
\titleformat{\subsection}{\raggedright\sffamily\color{sea}\bfseries\large}{\thesubsection}{0.6em}{}
\titlespacing{\section}{0pt}{11pt plus 3pt minus 3pt}{5pt}
\titlespacing{\subsection}{0pt}{8pt plus 2pt minus 2pt}{4pt}
\newcommand{\pan}[1]{\par\vspace{2pt}\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{aqua}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}#1}}\endgroup\par\vspace{2pt}}
\newcommand{\lead}[1]{\textcolor{ink}{\textbf{#1}}}
\newtheoremstyle{surface}{7pt}{5pt}{\normalfont}{}{\sffamily\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{surface}
\newtheorem{thm}{Theorem}[section]
\newtheorem{marginalthm}{Theorem}

\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{ex}[thm]{Example}
\numberwithin{equation}{section}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\sr}{srk}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sd}{sd}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\Delta}
\newcommand{\bo}{\boxtimes}
\newcommand{\restr}{\succeq}
\newcommand{\T}{\mathcal T}
\newcommand{\minorfont}{\small\sffamily\color{slate}}
\newcommand{\figtext}[2]{\par{\small\textcolor{sea}{\sffamily\bfseries Figure #1.} #2\par}\vspace{4pt}}
\newcommand{\paperTitle}[2]{{\sffamily\bfseries\color{ink}\fontsize{24}{29}\selectfont #1\par}\vspace{3pt}{\sffamily\large\color{sea}#2\par}\vspace{6pt}}
\usepackage{tabularx,ragged2e}
\usetikzlibrary{decorations.markings}
\newcommand{\picturehead}[1]{\par\medskip{\sffamily\bfseries\color{sea}\large #1\par}\nobreak}
\newcommand{\defterm}[2]{\par\noindent\textcolor{ink}{\sffamily\bfseries #1.}\enspace #2\par}
\newcommand{\turnto}[2]{\par\smallskip{\sffamily\footnotesize\color{slate}\hyperref[#1]{#2\quad$\longrightarrow$\quad p.~\pageref*{#1}}\par}}
\newcommand{\plate}[2]{\par\smallskip{\small\textcolor{sea}{\sffamily\bfseries #1.}\enspace #2\par}}
\newcommand{\entry}[2]{\(\displaystyle #1\)& #2\\[4pt]}
\newcolumntype{Y}{>{\RaggedRight\arraybackslash}X}
\newcommand{\code}[1]{{\ttfamily\small\color{sea}\detokenize{#1}}}
\tikzset{vtx/.style={circle,draw=ink,fill=white,inner sep=2pt,minimum size=5.8mm,text=ink,font=\small\sffamily},
         dotv/.style={circle,fill=ink,inner sep=1.65pt},
         arrowat/.style={postaction={decorate},decoration={markings,mark=at position .53 with {\arrow{Stealth[length=2.8mm,width=2.2mm]}}}}}

\newcommand{\prooflink}[2]{\unskip\nobreak\hskip.7em plus 1fill\mbox{\sffamily\footnotesize\hyperref[pr:#1]{#2\enspace$\longrightarrow$\enspace p.~\pageref*{pr:#1}}}\par}
\makeatletter
\g@addto@macro\appendix{}
\makeatother
\begin{document}
\paperTitle{Arithmetic tensor geometry\\and algebraic topology}{How divisibility counts encode a triangulated surface}
{\sffamily\bfseries Latchezar P. Tomov}\quad {\minorfont Department of Informatics, New Bulgarian University, Sofia}\\
{\minorfont\href{https://orcid.org/0000-0003-1902-6473}{ORCID 0000-0003-1902-6473}\qquad\href{mailto:lptomov@nbu.bg}{lptomov@nbu.bg}\qquad Research manuscript, 22 December 2026}
\medskip
\par\begingroup\lefthyphenmin=3\relax\righthyphenmin=3\relax
\lead{Abstract.} The new AI-driven theory of arithmetic tensor geometry is particularly well suited to machine computation, which makes it difficult for humans. Like most people, I tend to think in pictures.
\par In early 2026, I began studying algebraic topology under the guidance of \href{https://orcid.org/0000-0002-0798-9857}{Stoyan Apostolov}. My efforts to write a readable and entertaining textbook on algebraic topology, \href{https://luchesart.github.io/Topology-in-Action-From-geometric-intuition-to-algebra-physics-and-control/\#en/path/1/1}{\emph{Topology in Action}} (available in \href{https://luchesart.github.io/Topology-in-Action-From-geometric-intuition-to-algebra-physics-and-control/Topology_in_Action_Expanded_EN.pdf}{English} and \href{https://luchesart.github.io/Topology-in-Action-From-geometric-intuition-to-algebra-physics-and-control/Topology_in_Action_Expanded_BG.pdf}{Bulgarian}), led me to picture the entries of a three-way tensor as coefficients of oriented triangles in a simplicial complex.
\par Having used control theory to study the zeros of a polynomial and its derivative in my work on Sendov's theorem~\cite{sendovcontrol}, I turned to sums of two primes. Here even the fact that $12=5+7$ and $16=5+11$ have a summand in common affects the ideal gain of the controller~\cite[pp.~3--5]{primecontrol}.
\par It occurred to me to keep track of the intermediate edge of a triangle much as I had kept track of the common prime. The two ways of reaching a vertex cancel in $\partial_1\partial_2=0$, yet recording them separately gives a tensor which determines a closed connected surface up to homeomorphism. Its subrank $Q$ and rank $R$ give $3\chi=3Q-R+2$, while its rational face rank detects orientability.
\par We can go back to the primes and realize any integral $2$-cycle on a three-coloured complex as a difference of divisibility counts. In our example two lists of $54$ primes agree in their counts of $p$ with $d\mid p+2$ for every $d\le125\,000$, yet their differences at triple products of prime labels give a fundamental cycle of the torus.
\par Conversely, we obtain the subrank over $\Z_p$ from the simplex weights and two torsion orders, one from absolute and one from relative homology. For a tetrahedron with opposite edge pairs weighted $2,3,5$ we determine all multipliers of the full diagonal over $\Z$ in every tensor power. From two copies we can extract nine ones over every $\Z_p$ but only eight over $\Z$, where the least positive multiplier for nine equal entries is $30$. All $25$ results are formalized in Lean.\par AI assisted with proving the theorems, writing the text and formalizing the results in Lean, following the main idea and the overall plan I provided. Through several iterations of this joint work, we obtained the results described in this paper at very little cost in tokens (a small fraction of a regular ChatGPT Pro subscription). The main purpose of this paper is to help experts in algebraic topology and geometry understand this new theory better and to give all mathematicians a clearer picture of it.
\par\endgroup
\medskip
\pan{\small\lead{One calculation to follow.} In each list exactly one $p+2$ is divisible by $53\cdot107$. Multiply this divisor by $239$ and only the first list contributes. Multiply it by $241$ and only the second does. On pp.~\pageref{intro}--\pageref{firstedge} the two contributions cancel along the same edge of a triangulated torus.}
\medskip

{\small\lead{Keywords.} Arithmetic tensor geometry, simplicial homology, divisibility counts, integral subrank, torsion, triangulated surfaces, barycentric subdivision.\\
\lead{MSC 2020.} 15A69, 55U10, 05B35, 05C10, 11C20.}
\par\medskip{\small\sffamily\bfseries\href{https://luchesart.github.io/Arithmetic-tensor-geometry-and-algebraic-topology/}{Interactive proof map}\quad\textcolor{slate}{\textperiodcentered}\quad\href{https://luchesart.github.io/Arithmetic-tensor-geometry-and-algebraic-topology/lab.html}{Numerical laboratory (25 experiments)}\quad\textcolor{slate}{\textperiodcentered}\quad\href{https://luchesart.github.io/Arithmetic-tensor-geometry-and-algebraic-topology/Lean.zip}{Download Lean.zip}\par}
\clearpage
\phantomsection\pdfbookmark[1]{Reading guide}{guide}
\paperTitle{Two ways into the argument}{Which surface do the numbers describe? Which divisions does the surface allow?}
\lead{Start with an integer.} The two lists agree at $53\cdot107$ and at every other divisor up to $125\,000$. Turn to pp.~\pageref{intro}--\pageref{firstedge} to see how one cancellation becomes an edge of a cycle. On p.~\pageref{bothways} the three ranks $(8,26,17)$ identify the torus.

\lead{Start with a surface.} Draw a loop on the projective plane that bounds only after doubling. On p.~\pageref{torsionworked} the same factor of two decides whether we can extract a tenth diagonal entry. On the tetrahedral sphere, changing six edge weights creates a different obstruction (p.~\pageref{tetra}).

\pan{\small\lead{Where the two arguments meet.} The table on p.~\pageref{dictionary} pairs each operation on counts with its geometric meaning. The register on p.~\pageref{proofregister} connects all $25$ results to their Lean proofs.}

\medskip
{\sffamily\bfseries\large\color{ink}Contents\par}\smallskip
\newcommand{\route}[2]{\noindent\hyperref[#1]{\makebox[2.15em][l]{\textbf{\ref*{#1}}}#2}\nobreak\leaders\hbox to .65em{\hss\textcolor{slate!58}{.}\hss}\hfill\nobreak\ \pageref{#1}\par}
\begingroup\small\setlength{\parskip}{2.2pt}
\route{intro}{How a divisor can pick out a triangle}
\noindent\hyperref[dictionary]{\makebox[2.15em][l]{}One calculation in two languages}\nobreak\leaders\hbox to .65em{\hss\textcolor{slate!58}{.}\hss}\hfill\nobreak\ \pageref{dictionary}\par
\route{cycles}{Marginal sums, cycles and arithmetic measurements}
\route{branches}{Counting the occupied labels}
\route{flags}{The tensor of a triangulated surface}
\route{erase}{How ranks recover a surface and erasures change the data}
\route{torsion}{How torsion affects division by primes}
\route{tetra}{The weighted tetrahedron and every tensor power}
\route{mixcopies}{Why two copies give eight unit entries (Theorem~\ref*{squareexact})}
\route{spectral}{What survives repeated subdivision}
\route{examples}{Examples, verification and questions}
\noindent\hyperref[conclusions]{\makebox[2.15em][l]{}Conclusion. What the two subjects tell each other}\nobreak\leaders\hbox to .65em{\hss\textcolor{slate!58}{.}\hss}\hfill\nobreak\ \pageref{conclusions}\par
\smallskip
\route{symbols}{Symbols, spaces and maps}
\route{terms}{Glossary of concepts}
\route{piccube}{From eight binary words to a closed surface}
\route{picglue}{Gluing a polygon, Euler characteristic and torsion}
\route{pichodge}{The Hodge Laplacian and the shortest representative}
\route{picforest}{Which graph? A worked erasure on the tetrahedron}
\route{piclocal}{Why the second tensor power costs 30}
\route{picpatch}{What is lost at the boundary of a patch?}
\route{leanaudit}{What the Lean theorems check}
\route{classification}{From the three ranks to a homeomorphism}
\route{primecertificate}{The 108 primes of the opening example}
\route{square8}{Eight unit entries in the square of the weighted tetrahedron}
\smallskip
\route{prsurfaces}{Proofs for surfaces, erasures and the Hodge estimate}
\route{prtorsion}{Proofs for torsion and local diagonal extraction}
\route{prweights}{Proofs for the weighted tetrahedron and its powers}
\route{prsubdiv}{Proofs for subdivision, density and boundary estimates}
\endgroup

\smallskip
{\small\textcolor{slate}{The proof links lead to Appendices M--P. Follow the theorem number there to return to the text.}}
\clearpage

\section{How can a divisor pick out a triangle?}\label{intro}
It takes a square and two pairs of arrows to draw a torus. How many primes does it take? I shall use $108$ of them, in two lists of $54$. There is no claim of minimality. What matters is that the difference of two counts will give the coefficient of a triangle, and that from three integers computed on the resulting table we shall recover the torus.\par Start with just two primes, one from each list.
\[
 \begin{aligned}
 p_+&=1\,000\,017\,000\,209,&p_++2&=53\cdot107\cdot239\cdot737\,819,\\
 p_-&=1\,000\,048\,406\,207,&p_-+2&=53\cdot107\cdot241\cdot731\,719.
 \end{aligned}
\]
The divisor $53\cdot107$ occurs once on each side. Multiplying it by $239$ selects $p_+$, while multiplying it by $241$ selects $p_-$. Can we complete the lists so that \emph{every} divisor up to $125\,000$ gives equal counts and the differences at larger products fit together into a surface of our choosing?

For a set of primes $\mathcal P$, write $N_{\mathcal P}(d)=\#\{p\in\mathcal P:d\mid p+2\}$. Here are four rows for the completed lists $\mathcal P_+,\mathcal P_-$ in Appendix~\ref{primecertificate}, with $\delta N=N_{\mathcal P_+}-N_{\mathcal P_-}$.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Factors tested & $d$ & $N_{\mathcal P_+}(d)$ & $N_{\mathcal P_-}(d)$ & $\delta N(d)$\\
\midrule
None & $1$ & 54 & 54 & 0\\
$53\cdot107$ & $5\,671$ & 1 & 1 & 0\\
$53\cdot107\cdot239$ & $1\,355\,369$ & 1 & 0 & $+1$\\
$53\cdot107\cdot241$ & $1\,366\,711$ & 0 & 1 & $-1$\\
\bottomrule
\end{tabular}
\end{center}

\picturehead{Where to put the factors}
\begin{center}
\begin{tikzpicture}[x=1.28cm,y=1.28cm,font=\sffamily\small]
\fill[aqua] (0,0) rectangle (1,1);
\draw[slate!58] (0,0) grid[step=1] (3,3);
\foreach \x in {0,1,2}{\foreach \y in {0,1,2}{\draw[slate!65] (\x,\y)--++(1,1);}}
\foreach \x in {0,3}{\draw[sea,very thick,arrowat] (\x,0)--(\x,3);}
\foreach \y in {0,3}{\draw[ink,very thick,arrowat] (0,\y)--(3,\y);}
\draw[copper,line width=1.5pt] (0,0)--(1,1);
\foreach \x in {0,...,3}{\foreach \y in {0,...,3}{
\pgfmathtruncatemacro{\vv}{3*mod(\x,3)+mod(\y,3)}
\node[vtx,minimum size=4.8mm,inner sep=1pt,font=\sffamily\footnotesize] at (\x,\y){\vv};}}
\node[anchor=west,text width=9.6cm,align=left,ink] at (3.58,1.52) {
Identify opposite sides along matching arrows. Gluing the vertical sides gives a cylinder. Gluing its circular ends gives a torus.\\[5pt]
To the nine vertices, twenty-seven edges and eighteen faces we assign $54$ distinct prime labels. These small primes tell us which divisors to test.\\[5pt]
In the shaded square, vertex $0$ carries $53$, the diagonal $04$ carries $107$, and the lower and upper triangles carry $239$ and $241$.};
\end{tikzpicture}
\end{center}
\plate{The torus before gluing}{All four corners of the large square represent vertex $0$, while the highlighted diagonal in the lower-left cell participates in four flags, drawn separately on the next page.}

The label primes run from $53$ to $347$. Since $347^2<125\,000<53^3$, we can test every pair of labels below the cutoff and no triple. Each $p+2$ in our lists has exactly three label factors and one auxiliary prime above the cutoff. The choice of \emph{which} three labels go together is where topology enters.

\clearpage
\phantomsection\pdfbookmark[2]{One edge, four counts}{oneedge}\label{firstedge}
\picturehead{One edge, four counts}
In the shaded square, set $e=04$, $t_0=[0,3,4]$, and $t_1=[0,4,1]$. Choosing an endpoint of $e$ together with one of its two incident faces, and joining that endpoint to the midpoint $M$ of $e$ and the barycentre $C_i$ of the chosen face, cuts out a small triangle that records a \emph{flag}—a nested triple of vertex, edge, and face.

\begin{center}
\begin{tikzpicture}[font=\sffamily\small]
\coordinate (A) at (0,0);\coordinate (B) at (5.4,0);\coordinate (D) at (0,5.4);\coordinate (C) at (5.4,5.4);
\coordinate (M) at (2.7,2.7);\coordinate (P) at (3.6,1.8);\coordinate (Q) at (1.8,3.6);
\fill[aqua] (A)--(M)--(P)--cycle (C)--(M)--(Q)--cycle;
\fill[sand] (A)--(M)--(Q)--cycle (C)--(M)--(P)--cycle;
\draw[slate] (A) rectangle (C);
\draw[slate!55] (P)--(2.7,0) (P)--(B) (P)--(5.4,2.7) (Q)--(0,2.7) (Q)--(D) (Q)--(2.7,5.4);
\draw[slate] (A)--(P)--(C)--(Q)--cycle (P)--(Q);
\draw[copper,very thick] (A)--(C);
\foreach \pt/\s in {A/0,B/3,C/4,D/1}{\node[vtx] at (\pt){\s};}
\node[vtx,draw=copper] at (M){$M$};
\node[vtx,draw=sea] at (P){$C_0$};\node[vtx,draw=sea] at (Q){$C_1$};
\foreach \x/\y/\sign/\col in {2.1/1.49/+/sea,1.49/2.1/-/copper,3.91/3.3/-/copper,3.3/3.91/+/sea}
\node[\col,font=\large\bfseries] at (\x,\y){$\sign$};
\node[anchor=west,text width=8.7cm,align=left,ink] at (6,2.7){
Hold the edge factor $107$ fixed; let rows index $53$ and $71$ (vertices $0$ and $4$) and columns index $239$ and $241$ (faces $t_0$ and $t_1$).\\[6pt]
\(\displaystyle
\begin{array}{c|rr|r}
 \delta N & t_0 & t_1 & \mathrm{sum}\\ \hline
 0 &+1&-1&0\\
 4 &-1&+1&0\\ \hline
 \mathrm{sum}&0&0&
\end{array}\)\\[7pt]
The top row records the two shifted primes displayed on p.~\pageref{intro}, whose flag triangles meet along the half-edge $0M$.};
\end{tikzpicture}
\end{center}
\plate{Two descriptions of the same cancellation}{With vertex $0$ and edge $04$ fixed, the two faces contribute $+1$ and $-1$. Adding the entries computes both the difference at $53\cdot107$ and the coefficient of $0M$ in the boundary of the signed triangles.}

Try summing in the other direction. Fix vertex $0$ and face $t_0$. The two edges $04$ and $03$ now contribute opposite signs along $0C_0$. This is the familiar calculation that the boundary of a boundary is zero. What happens if we stop one step earlier and keep the two terms in separate positions?

\picturehead{Why the cancellations fit together}
Going counterclockwise around every old triangle induces opposite directions on each shared edge, including the edges identified by gluing. This gives a \emph{coherent orientation}. Now order the corners of a flag by dimension, from old vertex to edge midpoint to face centre. In the drawing the order $(0,M,C_0)$ is clockwise. We give it sign $+1$, as prescribed by the product of incidence signs in \eqref{flag}. The order $(0,M,C_1)$ is counterclockwise and has sign $-1$.

The $18\cdot6=108$ flags split evenly between the two signs. Each incident pair of labels has exactly two completions, one of each sign. For each flag we choose a prime $p$ for which $p+2$ is the product of the three label primes and an auxiliary prime above $125\,000$. A divisor below or at the cutoff can see at most two labels. This explains why every one of those counts agrees, without testing the divisors one by one.
\par Keeping the edge as an index gives the \emph{flag tensor}. Keeping all three indices and reading them as the corners of a small triangle gives a chain on the subdivided surface. The two descriptions assign exactly the same coefficient to every flag.
\pan{\small\lead{What is invisible?} With the label primes known, the common pair counts already tell us which vertices, edges and faces are incident. They leave two possible nonnegative integral completions on these flags. Subtract one from the other and we obtain a fundamental cycle of the torus.}

\clearpage
\phantomsection\pdfbookmark[2]{From arithmetic to topology and back}{bothways}\label{bothways}
\picturehead{Going back from the numbers to the surface}
Set the drawing aside. Use the prime labels $\alpha_i,\beta_e,\gamma_t$ for vertices, edges and faces to form the table of differences at the triple products.
\[
 U_{iet}=\delta N(\alpha_i\beta_e\gamma_t).
\]
A reader who knows only the three axes of $U$ can ask three questions. How large a unit diagonal can we extract by linear maps along the axes? That is the \emph{subrank} $Q$. How many simple product tables do we need to add to make $U$? That is the \emph{rank} $R$. How many of the matrices obtained by fixing a face are linearly independent? That is the \emph{face rank} $r_F$.

For our two lists the answers over $\Q$ are $8$, $26$ and $17$. Suppose we are told that $U$ is the unweighted flag tensor of a closed connected triangulated surface and which axis indexes faces. Theorem~\ref{reconstruct} now lets us reconstruct the surface from these three numbers alone.
\begin{center}
\begin{tabularx}{\linewidth}{@{}l l Y@{}}
\toprule
Quantity & Here & What we learn\\
\midrule
$v=Q+1$ & $9$ & Number of vertices\\
$m=R+1$ & $27$ & Number of edges\\
$f=2m/3$ & $18$ & Each edge belongs to two faces and each face has three edges\\
$\chi=v-m+f$ & $0$ & Vanishing Euler characteristic narrows the surface to a torus or Klein bottle\\
$f-r_F$ & $1$ & A one-dimensional space of edge-cancelling face combinations confirms orientability\\
\bottomrule
\end{tabularx}
\end{center}
The last row distinguishes the torus from the Klein bottle. Over $\F_2$ both would give $f-r_F=1$. The classical classification takes over once we know $\chi$ and orientability. Our step is to recover both from the tensor, using $3\chi=3Q-R+2$ and $f-r_F=\dim H_2(K;\Q)$ over $\Q$.

\picturehead{Can we reverse the construction?}
\lead{Prescribe the difference first.} Give me any integer tensor. I can add one label on each axis so that every line sums to zero, and remove those labels to recover the tensor. Both operations are tensor restrictions. Theorem~\ref{arith} realizes the positive and negative parts of the resulting cycle by two sets of primes in every sufficiently large interval $[X,2X)$ once the cutoff is fixed.

\lead{Let topology decide a division.} Keep the same intermediate simplices in two consecutive boundary matrices. Theorem~\ref{content} associates two homology groups with that choice. On p.~\pageref{torsionworked} one group contains a class of order two. Its effect can be measured by counting the diagonal entries we can extract, ten over $\Q$ and nine over $\F_2$.

\lead{Use the same table twice.} For the weighted tetrahedron the weights themselves obstruct division. After we add the three labels, the difference table $D$ still has integral subrank two. Two separate extractions give four units in $D\bo D$. Joint maps acting on pairs of labels give eight, and Theorem~\ref{squareexact} proves that eight is optimal.

\pan{\small\lead{Two roles for primes.} The label $53$ specifies a divisor to test. The prime $2$ in $\F_2$ specifies the arithmetic in which we solve the equations. We can change the second prime while keeping every entry of the original integer table fixed.}

\clearpage
\phantomsection\pdfbookmark[2]{One calculation in two languages}{parallelguide}\label{dictionary}
\picturehead{One calculation in two languages}
Fix vertex $0$ and face $t_0=[0,3,4]$. The two edges of $t_0$ at vertex $0$ carry the labels $103$ and $107$. In the two samples these are exactly the label primes that can complete a triple with $53$ and $239$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\small]
 \coordinate (x) at (.25,.1); \coordinate (y) at (4.75,.1); \coordinate (z) at (2.50,2.77);
 \coordinate (o) at (2.50,.99);
 \coordinate (m) at (2.50,.1); \coordinate (n) at (1.375,1.435);
 \fill[sand] (x)--(m)--(o)--cycle;
 \fill[aqua] (x)--(n)--(o)--cycle;
 \draw[ink,semithick] (x)--(y)--(z)--cycle;
 \foreach \p in {y,z,m,n} \draw[slate] (o)--(\p);
 \draw[slate] (o)--(3.625,1.435);
 \draw[ink,very thick] (x)--(o);
 \foreach \p in {x,y,z,m,n,o} \node[dotv] at (\p){};
 \node[below left,ink] at (x) {$0$};
 \node[below right,ink] at (y) {$3$};
 \node[above,ink] at (z) {$4$};
 \node[below,copper] at (m) {$03$};
 \node[above left,sea] at (n) {$04$};
 \node[above right,ink,inner sep=2pt] at (o) {$t_0$};
 \node[sea] at (1.44,.85) {$+$};
 \node[copper] at (1.91,.37) {$-$};
 \node[anchor=west,ink] at (5.5,2.56) {Difference of the triple counts};
 \node[anchor=west,sea] at (5.5,1.94) {$\delta N(53\cdot107\cdot239)=+1$};
 \node[anchor=west,copper] at (5.5,1.41) {$\delta N(53\cdot103\cdot239)=-1$};
 \draw[slate!55] (5.62,1.02)--(13.45,1.02);
 \node[anchor=west,ink] at (5.5,.57) {$\delta N(53\cdot239)=+1-1=0$};
 \node[anchor=west,slate,font=\sffamily\footnotesize] at (5.5,-.02) {Omit the edge label. The common side cancels.};
\end{tikzpicture}
\end{center}
The two shaded flag triangles meet along the radial segment from vertex $0$ to the barycentre of $t_0$, traversing it with opposite orientations, while the remaining four flags of $t_0$ do not participate in this sum. In the table of counts, this boundary cancellation is simply summation along a single coordinate line.

\medskip
{\small\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}Y Y Y@{}}
\toprule
\textbf{What do we observe?} & \textbf{Arithmetic tensor geometry} & \textbf{Algebraic topology}\\
\midrule
All pair counts agree. \newline Theorem~\ref{marginaliso} &
The difference table has vanishing sums along all three axes. &
The signed triangles form a $2$-cycle representing a class in $H_2$.\\\addlinespace[6pt]
The three ranks are $8,26,17$. \newline Theorem~\ref{reconstruct} &
Retaining the intermediate edge index defines the unweighted flag tensor and its three ranks. &
Vanishing Euler characteristic and a one-dimensional rational $2$-cycle space identify the torus.\\\addlinespace[6pt]
Erase the four entries over edge $04$. \newline Theorems~\ref{sharp} and \ref{stability} &
Pairwise margins now determine the surviving table uniquely, yet the subrank stays at eight. &
No nonzero multiple of the fundamental cycle avoids that edge, though a common forest survives.\\\addlinespace[6pt]
A diagonal entry is lost at $p=2$. \newline Theorem~\ref{content} &
On the projective cone every full minor is even, while a minor one size smaller is a unit. &
In the selected subcomplex an orientation-reversing loop bounds only after doubling ($2$-torsion).\\\addlinespace[6pt]
Two copies yield eight units. \newline Theorem~\ref{squareexact} &
Combining label pairs across two copies extracts $\dd_8$, whereas the product of two optimal one-copy unit diagonals gives $\dd_4$. &
Adjoining three balancing anchors turns the weighted tetrahedron into a cycle with the same gain.\\\addlinespace[6pt]
Subdivide every face repeatedly. \newline Corollary~\ref{topcycles} &
Subtracting each rank's leading face-proportional term isolates a constant offset before any limit. &
Those constant remainders preserve both $\chi$ and the top Betti number across all scales.\\
\bottomrule
\end{tabularx}}
\smallskip
{\small The first row holds for any support. The reconstruction in the second row uses an unweighted surface flag tensor. The cone and weighted tetrahedron illustrate two different reasons for a loss of unit entries.}

\pan{\small\lead{Try the erasure in the drawing.} Erasing $04$ removes the green flag and leaves the orange one. The difference at $53\cdot239$ becomes $-1$. One erasure makes the surviving table uniquely recoverable. To lower $Q$ we need at least as many erasures as it takes to disconnect the graph. Theorem~\ref{sharp} shows that this threshold is exact.}

\clearpage
\subsection{The tensor operations and the two questions}\label{rankdefs}
In the counting model of \cite[\S\S1,36--38]{tomov}, three divisibility tests apply to the same integer. Summing out one test fixes a row of ones on one axis. To extract a diagonal we are free to choose maps on all three axes. Why should the first operation detect a cycle and the second detect torsion?

The link is the intermediate simplex. Its incidence numbers occur twice, once in each boundary. Keeping its index lets us test the two sets of columns together. Changing the coefficient ring changes which of these tests can be passed.

\picturehead{What we can do to a table}
Over a nonzero commutative ring $D$ with identity we work in finite free modules with chosen bases. Applying matrices $P,C,B$ along the three axes of a table $U$ gives
\[
 V_{rst}=\sum_{i,j,k} P_{ri}C_{sj}B_{tk}\,U_{ijk}.
\]
A row of ones contracts one axis to a marginal sum. Deleting a row of an identity matrix erases a label. Both are \emph{restrictions}. We write $T\restr_D U$ if $U=(L_1\otimes L_2\otimes L_3)T$ for $D$-linear maps $L_i$. With $d=0$ allowed for the empty diagonal, put
\[
 \dd_d=\sum_{i=1}^{d} e_i\otimes e_i\otimes e_i,\qquad
 Q_D(T)=\max\{d:T\restr_D\dd_d\},\qquad
 R_D(T)=\min\{d:\dd_d\restr_D T\},
\]
the subrank and rank, respectively. In $T^{\bo n}$ we group corresponding factors of the $n$ copies. A \emph{flattening} uses one axis for rows and the other two for columns. Over a field each flattening rank lies between $Q$ and $R$.

The same operations apply to a table of counts, to its signed difference and to the coefficients of a chain.

\pan{\lead{The integral question on a sphere.} Weight the opposite edge pairs of a tetrahedron by $2,3,5$. For its tensor $W$ we prove
\[
 W\restr_{\Z}a\dd_3
 \quad\Longleftrightarrow\quad
 6\mid a\ \text{ or }\ 10\mid a\ \text{ or }\ 15\mid a .
\]
At each prime one of the three divisors is a unit. Over $\Z$ the smallest positive multiplier is $6$. For two copies we might expect $6^2=36$. The answer is $30$. For $n$ copies, take the exponents of $2,3,5$ in $a\ne0$. We can extract $a\dd_{3^n}$ precisely when the two smallest exponents add up to at least $n$ (Theorem~\ref{full}).}

\subsection{What the comparison with earlier work tells us}
Transportation tables \cite{bolker,deloera} and simplicial incidence matrices \cite{martin,betti,houlberg} explain the cancellation. Wang \cite[Theorem~1.3]{wang} uses special tables for $n^2+1$. We prescribe any pair with equal margins and realize it using $p+2$ with $p$ prime. For a surface we then recover its topology from three ranks and find the exact erasure threshold.

Over a field, selecting the same columns twice leads to matroid intersection \cite{edmonds,furue,ganz1}. Simplicial tree counts use squared torsion orders \cite{duval}. Our minor formula pairs \emph{two different groups} for each selection and takes a gcd over selections.

Ganz and Alasmari \cite{ganz2,alasmari} exhibit persistent failures of local restrictions to glue. For $W$ the limit $Q_\Z(W^{\bo n})^{1/n}\to3$ follows from \cite[\S12.6]{ganz2}. Our finite results give every admissible multiplier in every power of $W$ and the exact integral subrank of its square.\par\clearpage

\section{The ambiguity is a cycle}\label{cycles}
\lead{The smallest calculation.} Project the four words $000,011,101,110$ onto any two positions. We obtain $00,01,10,11$ once each. The same holds for $001,010,100,111$. With $e_i$ the basis vector of label $i$, the first table minus the second is
\[
 (e_0-e_1)\otimes(e_0-e_1)\otimes(e_0-e_1),
\]
whose eight terms represent the coherently oriented faces of an octahedron. (By contrast, the barycentric flag tensor of the octahedron in Table~1 indexes edges explicitly, uses six small triangles per face, and has rank eleven.)

\lead{From labels to faces.} Assign distinct colours to three finite alphabets $X_1,X_2,X_3$, so that identical symbols in different positions represent distinct vertices. Given a set $\Omega\subseteq X_1\times X_2\times X_3$ of admissible cells, view each $(x,y,z)\in\Omega$ as a filled triangle $[x,y,z]$ ordered by colour, and let $C_\Omega$ be the simplicial complex generated by these triangles and their faces.

Denote by $M_i$ marginal summation over axis $i$ (with tables extended by zero outside $\Omega$), and let $D_\Omega$ be the set of all differences $U-V$ of tables $U,V\in\mathbb N^\Omega$ satisfying $M_iU=M_iV$ for $i=1,2,3$. Because componentwise addition and reversal preserve equal margins, $D_\Omega$ forms an abelian group.
\par\noindent For a full grid on three symbols per axis, Houlberg \cite[p.~17]{houlberg} identifies line sums with the blocks of the top boundary, up to signs. The same signs occur in the incidence calculation of Betti et al. \cite[Example~4.1 and proof of Theorem~4.3]{betti}. We spell out the passage to arbitrary support and to differences of nonnegative tables.
\begin{marginalthm}[The integral ambiguity of three pairwise measurements]\label{marginaliso}
For every support $\Omega$ there is a canonical group isomorphism
\[
 \Phi_\Omega:D_\Omega\xrightarrow{\ \sim\ }H_2(C_\Omega;\Z),\qquad
 T\longmapsto\left[\sum_{(x,y,z)\in\Omega}T_{xyz}[x,y,z]\right],
\]
whose inverse reads off the coefficients of the unique $2$-cycle in each homology class. Moreover, given a fixed nonnegative table $V$, adding a cycle $T$ yields another admissible table with the same pairwise margins if and only if $V+T\geq0$ entrywise.
\end{marginalthm}
\begin{proof}
In $\partial_2[x,y,z]=[y,z]-[x,z]+[x,y]$, the coefficient of $[y,z]$ collects the sum over $x$. Ordering the edge blocks as $(23,13,12)$ gives
\begin{equation}\label{boundary}
 \partial_2 T=(M_1T,-M_2T,M_3T),
\end{equation}
with absent edges contributing empty sums. Vanishing of all three margins is therefore equivalent to $\partial_2 T=0$, so every $T\in D_\Omega$ defines a $2$-cycle. Conversely, decomposing any integral $2$-cycle $T$ into its positive and negative parts $T^\pm=\max(\pm T,0)$ gives $M_iT^+=M_iT^-$ by \eqref{boundary}, whence $T=T^+-T^-\in D_\Omega$.

The complex has dimension at most two, so $\im\partial_3=0$. Each class has a unique cycle and reading its coefficients inverts $\Phi_\Omega$. For a fixed $V$, the only possible table is $V+T$, which is admissible exactly when it is nonnegative.
\end{proof}
\clearpage
\lead{How the isomorphism behaves when the support changes.}
Whenever $\Omega\subseteq\Gamma$, extending tables by zero outside $\Omega$ preserves all pairwise sums and corresponds under Theorem~\ref{marginaliso} to the natural inclusion
\[
  H_2(C_\Omega;\Z)\hookrightarrow H_2(C_\Gamma;\Z).
\]
This map is injective because $C_\Gamma$ still lacks $3$-simplices, so no nonzero $2$-cycle can become a boundary; its image consists precisely of classes vanishing on $\Gamma\setminus\Omega$, and discarding those zero coordinates restores the original cycle equations.

\lead{What changes when we forbid one cell?}\label{cubemove}
In the $2\times2\times2$ cube, setting $t=T_{000}$ forces $T_{100}=-t$ along the edge $*00$, and similarly $T_{010}=T_{001}=-t$; stepping across one more edge flips the sign back to $+t$. Displaying the first two bits as row and column indices for each value of the third bit gives all eight coefficients:
\begin{center}
\begin{tikzpicture}[x=1.05cm,y=1.05cm,font=\sffamily]
\foreach \xoff/\bit in {0/0,4/1}{
 \begin{scope}[shift={(\xoff,0)}]
 \node[ink] at (1,2.95) {Third bit $\bit$};
 \foreach \i in {0,1}{
 \node[slate] at (-.32,1.5-\i){$\i$};
 \node[slate] at (.5+\i,2.32){$\i$};
 \foreach \j in {0,1}{
 \pgfmathtruncatemacro{\parity}{mod(\i+\j+\bit,2)}
 \ifnum\parity=0 \def\shadecell{aqua}\def\labelcell{+t}\def\cellink{sea}
 \else \def\shadecell{sand}\def\labelcell{-t}\def\cellink{copper}\fi
 \filldraw[fill=\shadecell,draw=white,very thick] (\j,1-\i) rectangle ++(1,1);
 \node[\cellink] at (.5+\j,1.5-\i){$\labelcell$};
 }}
 \end{scope}
}
\draw[ink,very thick] (.05,1.05) rectangle (.95,1.95);
\draw[ink,->,thick] (-1.92,.70) node[below,align=center]{\small start at\\[-1pt]$000$} -- (.02,1.39);
\draw[ink,<->,thick] (2.12,1.5) -- (3.45,1.5);
\node[slate,font=\small\sffamily] at (2.86,.98) {flip};
\end{tikzpicture}
\end{center}
Thus $T_{ijk}=(-1)^{i+j+k}t$, so both $D_\Omega$ and $H_2(C_\Omega;\Z)$ are infinite cyclic on the full cube. Forbidding even a single cell forces its entry—and hence $t$ itself—to vanish: puncturing one face of the octahedron destroys its fundamental cycle (see Appendix~\ref{piccube}).

\pan{\lead{Can we actually make the move?} On the full binary cube, if $V$ places $1$ at every word of odd weight and $0$ elsewhere, the inequality $V+T\geq0$ holds precisely for $t\in\{0,1\}$, leaving two integer tables in the fibre; starting from $V=0$, by contrast, permits only $t=0$, even though the underlying homology group is unchanged.}

\lead{Where the cube enters the Laplacian.} Equipping edges and triangles with the standard Euclidean inner product, the top Hodge Laplacian $L=\partial_2^*\partial_2$ over $\mathbb R$ satisfies
\[
 \langle T,LT\rangle=\|\partial_2T\|^2
   =\|M_1T\|^2+\|M_2T\|^2+\|M_3T\|^2 ,
\]
so harmonic chains ($LT=0$) coincide with tables whose pairwise margins vanish. Each triangle has three boundary edges, and two distinct binary words share an edge—with matching sign in \eqref{boundary}—precisely when they lie at Hamming distance one. On the full cube we therefore obtain
\[
 L=3I+A_{\rm cube},\qquad \ker L=\mathbb R\bigl((-1)^{i+j+k}\bigr)_{i,j,k},
\]
where the vertices of the cube represent the eight \emph{triangles} of the octahedron. The Lean proofs are \code{Pairwise.image_exact} for extension by zero and \code{Pairwise.Hodge.kernel} for the alternating kernel over a commutative ring with torsion-free additive group.
\clearpage

\subsection{Keeping the whole tensor in the kernel}

Reserve one \emph{anchor} $0_i\in X_i$ on each axis and call $X_i^\circ=X_i\setminus\{0_i\}$ the active labels. Write $0$ for an anchor in a subscript. If $\pi_i$ deletes that coordinate, put
\[
 E_i e_j=e_j-e_{0_i}\quad(j\in X_i^\circ),\qquad
 E=E_1\otimes E_2\otimes E_3,\qquad
 \pi=\pi_1\otimes\pi_2\otimes\pi_3 ,
\]
where each column of $E_i$ balances a single active entry against its anchor.
\begin{prop}[Integral coordinates on the cycle group]\label{anchor}
On a full product support, $E$ and $\pi$ define mutually inverse isomorphisms between arbitrary active tables and $2$-cycles; when cells are forbidden, an active table $Y$ defines an admissible cycle precisely when $(EY)_x=0$ at every forbidden cell $x$. Moreover, over any coefficient ring,
\[
 Y\restr EY\restr Y ,
\]
so passage to cycles preserves rank, subrank, and the entire restriction preorder.
\end{prop}
\begin{proof}
Use the free coordinates of \cite[eq.~(6)]{houlberg}, allowing different alphabet sizes. A zero line sum fixes its anchor entry as minus the sum of the others. Iterate by the number of anchors. This gives $E$, over any ring. For three symbols per axis see also \cite[Prop.~9]{potapov} and, for deleted cells, \cite[\S11]{coshida}. Extending by zero imposes exactly the stated equations. The maps $E$ and $\pi$ act factor by factor and $\pi_i E_i=I$, proving the restriction claim.
\end{proof}
On one binary axis, $E_i\pi_i$ sends $e_1$ to $e_1-e_0$. Orthogonal projection onto the same line gives $(e_1-e_0)/2$. The oblique projection keeps the coefficients integral. Taking its tensor product along the three axes explains why our completion needs no denominators.

\subsection{What bounded divisibility counts can miss}\label{probes}
Wang \cite[Theorem~1.3 and Proposition~3.1]{wang} matches bounded divisor counts for special tables using $n^2+1$ and also controls Liouville signs. Here we prescribe both tables, use $p+2$ with $p$ prime and work in every sufficiently large dyadic interval. A label is detected when its assigned prime, called a \emph{probe}, divides $p+2$. Both constructions put triple products beyond the cutoff.
\begin{thm}[Finite arithmetic realization]\label{arith}
Fix nonnegative integer tables $U,V$ with identical pairwise margins. For every sufficiently large integer $D$ we can choose distinct probe primes, one per label, so that for every sufficiently large real $X$ there are disjoint prime sets $\mathcal P_U,\mathcal P_V\subset [X,2X)$ satisfying
\begin{equation}\label{dcounts}
 \#\{p\in\mathcal P_U:d\mid p+2\}
 =\#\{p\in\mathcal P_V:d\mid p+2\}\qquad(1\le d\le D),
\end{equation}
The probes $\ell_{ij}\in(D^{1/3},D^{1/2}]$ include the anchors. The count at $\ell_{1j}\ell_{2k}\ell_{3h}$ is $U_{jkh}$ on $\mathcal P_U$ and $V_{jkh}$ on $\mathcal P_V$.
\end{thm}
\begin{proof}
By the prime number theorem there are enough probes. For each cell prescribe $p\equiv\ell-2\bmod\ell^2$ at its three probes and avoid $0,-2\bmod q$ at all other primes $q\le D$ (use $1$ at $2$ and $2$ at $3$). The Chinese remainder theorem gives a reduced residue class. The prime number theorem for fixed progressions \cite{davenport} supplies enough distinct primes in $[X,2X)$ to fill both tables.

Each assigned probe divides $p+2$ exactly once. No other prime up to $D$ divides it. Thus $d\le D$ tests at most two labels or gives zero on both samples. Equal margins give \eqref{dcounts}. The triple product exceeds $D$ and picks out its cell.
\end{proof}
\clearpage First fix $D$ and the probes, then take $X$ large. The modulus depends on $D$. There is no uniformity here for growing $D$. All the resulting values of $p+2$ are composite.

\begin{cor}\label{indist}
For each integral tensor $Y$ and every sufficiently large integer $D$, one can choose probes as above so that, for every sufficiently large real $X$, two disjoint prime samples in $[X,2X)$ satisfy \eqref{dcounts} and their three-probe count difference is $\Z$-restriction equivalent to $Y$.
\end{cor}
\begin{proof}
Apply Theorem~\ref{arith} to $U=(EY)^+$ and $V=(EY)^-$, and invoke Proposition~\ref{anchor}.
\end{proof}

\section{How many diagonal entries can the sums conceal?}\label{branches}
Wang \cite[eq.~(1.4) and \S7.3]{wang} treats a fibre where each active diagonal entry is zero or one. What if one label can occur several times? In the model of \cite{tomov} each $p$ has three outcomes $\epsilon_i(p)\in\{0,1\}$ and a nonempty tag set $J_p\subseteq[k]$. With $0$ denoting failure its contribution is
\[
 \sum_{j\in J_p} e_{j\epsilon_1(p)}\otimes e_{j\epsilon_2(p)}
                    \otimes e_{j\epsilon_3(p)} .
\]
Every active triple is $(j,j,j)$ with some multiplicity $a_j\ge0$. The support size $r=\#\{j:a_j>0\}$ counts occupied labels. The total $s=\sum_j a_j$ counts successes with their tags, hence counts successful candidates themselves precisely when each such candidate has one tag.

Given an observed table $U\ge0$ with active diagonal $b$, consider all nonnegative integer tables sharing the pairwise margins of $U$ whose active block remains diagonal, and set
\[
 \begin{split}
 l_j&=\max\{0,b_j-\min(U_{j00},U_{0j0},U_{00j})\},\\
 u_j&=b_j+\min(U_{jj0},U_{j0j},U_{0jj}),\qquad
 B=U_{000}+\sum_j b_j .
 \end{split}
\]
\begin{thm}[Exact support and multiplicity]\label{support}
The admissible active diagonals are precisely the integer tuples satisfying
\begin{equation}\label{box}
 l_j\le a_j\le u_j,\qquad \sum_j a_j\le B,\qquad a_j\in\Z .
\end{equation}
Write $F=\{j:l_j>0\}$, $f_0=|F|$, $L=\sum l_j$, and $U_F=\sum_{j\in F}u_j$, and list the capacities $u_j$ of optional tags ($l_j=0<u_j$) in nonincreasing order $v_1\ge\cdots\ge v_o$. For each support size $r=f_0+h$ ($0\le h\le o$), the attainable total multiplicities $s$ form the integer interval
\begin{equation}\label{joint}
 L+h\ \le\ s\ \le\ \min\left(B,U_F+\sum_{i=1}^{h}v_i\right),
\end{equation}
understood as empty whenever its lower bound exceeds its upper bound.
\end{thm}
\begin{proof}
Setting $\delta_j=a_j-b_j$, Proposition~\ref{anchor} writes the full table perturbation as $\sum_j\delta_j(e_j-e_0)^{\otimes3}$, whose entries carry signs $+,-,+$ and $-$ as the number of active indices drops from three to zero. Nonnegativity at two-index cells bounds $\delta_j$ above, one-index cells bound $\delta_j$ below, and the triple-anchor cell $(0,0,0)$ imposes $\sum_j\delta_j\le U_{000}$, yielding \eqref{box}. Activating $h$ optional tags requires at least one unit in each, giving $s\ge L+h$, while greedily selecting the $h$ largest optional capacities $v_1,\ldots,v_h$ and incrementing entries one unit at a time achieves every integer up to the upper bound in \eqref{joint}.
\end{proof}
Wang’s case has $l_j=0$, $u_j=1$, $B=k$, hence $s=r$. In general \eqref{box} describes the table fibre. Fixing individual tag sets can impose further constraints.

\begin{ex}\label{branchesex}
Set $b=(1,0,0)$ and $U_{000}=5$, place counts $(1,4,2)$ along the matching active labels in each of the three two-active-index patterns, and set all other entries to zero. Then $l=(1,0,0)$, $u=(2,4,2)$, and $B=6$; at total multiplicity $s=6$, the occupied support size $r$ can equally well be $2$ or $3$.
\end{ex}
\begin{samepage}
\begin{center}
\begin{tikzpicture}[x=1.1cm,y=.56cm,font=\sffamily\small]
\foreach \x in {1,...,6}{\draw[slate!23] (\x,.6)--(\x,3.37);\node[slate] at (\x,.16){\x};}
\foreach \y/\a/\b in {1/1/2,2/2/6,3/3/6}{
\node[ink,anchor=east] at (.6,\y){$r=\y$};
\draw[sea,very thick] (\a,\y)--(\b,\y);
\foreach \x in {\a,...,\b}{\fill[sea] (\x,\y) circle(2.6pt);}}
\node[slate] at (6.6,.16){$s$};
\draw[copper,rounded corners] (5.78,1.63) rectangle (6.22,3.38);
\node[anchor=west,align=left,copper] at (7.0,2.52){$(1,3,2)$\\$(2,4,0)$};
\draw[copper,->] (7,2.78)--(6.26,2.94);
\draw[copper,->] (7,2.23)--(6.26,2.1);
\end{tikzpicture}
\end{center}
\figtext{1}{The integer points in \eqref{joint}. The two highlighted diagonals produce identical pairwise margins once the balancing anchor cells adjust.}
\end{samepage}

\section{The tensor of a triangulated surface}\label{flags}
Where Theorem~\ref{marginaliso} passed from a table to its simplicial boundary, we now invert the construction: starting from two consecutive boundary maps whose composite $\partial_1\partial_2$ vanishes, we prevent cancellation by assigning each intermediate edge its own tensor coordinate.

\lead{How to make a three-way table out of a surface.} Let $K$ be a finite simplicial triangulation of a closed connected surface with vertex, edge, and face sets $V,E,F$ of sizes $v,m,f$ (so every edge lies on two triangles and the link of every vertex forms a single cycle). Each nested triple $i\in e\subset t$ defines a \emph{flag}, endowing every triangle with $3\cdot2=6$ flags as depicted in Figure~2. Fixing arbitrary orientations on edges and triangles, set
\[
 A=\partial_1,\qquad B=\partial_2^{\,t},\qquad
 a_e=A_{\cdot e},\qquad b_e=B_{\cdot e},
\]
so that $a_e$ records the signed endpoints of $e$ and $b_e$ records how its two incident faces traverse $e$. Given edge weights $w_e$, we define the weighted and unweighted \emph{flag tensors} by
\begin{equation}\label{flag}
 \T_w(K)=\sum_{e\in E}w_e\,a_e\otimes e_e\otimes b_e,\qquad
 \T(K)=\T_{\boldsymbol 1}(K).
\end{equation}
Reversing an edge's orientation flips signs in both $a_e$ and $b_e$, leaving $\T_w(K)$ invariant, while reversing a triangle merely negates one basis vector along the third axis, leaving all rank and subrank invariants unchanged.

\begin{samepage}
\begin{center}
\begin{tikzpicture}[scale=.90,font=\small]
\coordinate (a) at (0,0);\coordinate (b) at (5,0);\coordinate (c) at (2.5,3.75);
\coordinate (p) at (2.5,0);\coordinate (q) at (3.75,1.875);\coordinate (r) at (1.25,1.875);\coordinate (t) at (2.5,1.25);
\foreach \u/\v/\col/\sgn in {a/p/sand/-,p/b/aqua/+,b/q/sand/-,q/c/aqua/+,c/r/sand/-,r/a/aqua/+}{
\filldraw[fill=\col,draw=slate,thin] (\u)--(\v)--(t)--cycle;
\node[ink] at (barycentric cs:\u=1,\v=1,t=1){$\sgn$};}
\foreach \u in {a,b,c}{\fill[ink] (\u) circle(2pt);}
\foreach \u in {p,q,r}{\fill[copper] (\u) circle(2pt);}
\fill[sea] (t) circle(2.6pt);
\node[below] at (a){$i$};\node[below] at (b){$j$};\node[above] at (c){$k$};
\node[below,copper] at (p){$e=ij$};
\draw[-{Stealth},thick,sea] (2.62,1.24)--(5.8,1.24) node[right] {triangle $t=[i,j,k]$};
\node[anchor=west,ink] at (6,3.13){$a_e=e_j-e_i$};
\node[anchor=west,ink] at (6,2.43){$B_{te}=+1$};
\node[anchor=west,copper] at (6,.52){$(i,e,t)\ \mapsto\ -1$};
\node[anchor=west,sea] at (6,-.13){$(j,e,t)\ \mapsto\ +1$};
\end{tikzpicture}
\end{center}
\figtext{2}{Barycentric subdivision splits one triangle into six small flag triangles, each specifying a vertex, an incident edge, and the enclosing face; the two flags sharing edge $ij$ carry opposite signs.}
\end{samepage}

Joining each face centre to the vertices and edge midpoints gives the $6f=4m$ flag triangles of $\sd K$, ordered by dimension. Summing \eqref{flag} over vertices gives zero since each $a_e$ has sum zero. Summing over edges gives $AB^t=\partial_1\partial_2=0$. The face sums vanish precisely for coherent orientations if $2\ne0$, and for any choice in characteristic two. Over $\Z$, coherent orientations make $\T(K)$ a fundamental cycle of $\sd K$, with $2m$ flags of each sign and identical pairwise margins. It generates $H_2(\sd K;\Z)\simeq\Z$ \cite{hatcher}.

\lead{The entry before we add.} For any vertex $i$ and face $t$, retaining the intermediate index $e$ disaggregates the boundary identity into single flags:
\[
  \underbrace{\sum_e (\partial_1)_{ie}(\partial_2)_{et}}_{\text{boundary of the boundary of }t}=0,
  \qquad
  \underbrace{\T(K)_{iet}}_{\text{one signed flag}}
       =(\partial_1)_{ie}(\partial_2)_{et}.
\]
On our torus the right-hand side is also $\delta N(\alpha_i\beta_e\gamma_t)$. The intermediate edge $e$ in the boundary calculation supplies the middle probe $\beta_e$ in the divisor.

\lead{Check the sign on the torus.} Along the directed edge $e:0\to4$, vertex $0$ is the tail ($A_{0,e}=-1$). Face $t_0=[0,3,4]$ traverses $e$ backwards ($B_{t_0,e}=-1$), giving $(-1)(-1)=+1$, whereas $t_1=[0,4,1]$ traverses $e$ forwards and yields $-1$—recovering the exact count differences observed on p.~\pageref{intro}.

\lead{What changes with the weights?} In $A\diag(w)B^t$, the column of a triangle $t$ vanishes if and only if its three edge weights agree, since each corner receives the signed difference of its two incident edge weights in $t$. Connectedness of the dual graph then forces constant weights globally; thus the weighted tetrahedron of \S\ref{tetra} genuinely deforms a cycle, though Proposition~\ref{anchor} restores it to an exact cycle upon adjoining three anchors.

\subsection{Subrank as two simultaneous independence conditions}

Extracting a diagonal from a slice-diagonal tensor over a field $k$ reduces to choosing a common subset of edges whose boundary columns are linearly independent on both outer axes simultaneously (illustrated on the tetrahedron in Appendix~\ref{picforest}). For arbitrary matrices $A,B$ over $k$ sharing a column index set, write $S=\{e:w_e\ne0\}$, denote column submatrices by $A_J$, and recall that the \emph{slice rank} $\sr_k$ counts the fewest rank-one-factor slices needed to sum to a tensor.
\begin{lem}[Rank-one slices]\label{minmax}
For $T=\sum_{e\in S}w_ea_e\otimes e_e\otimes b_e$ over a field $k$, one has
\begin{align}
 Q_k(T)=\sr_k(T)
 &=\max\{|I|: I\subseteq S,\ \rk A_I=\rk B_I=|I|\}\notag\\
 &=\min_{J\subseteq S}\big(\rk A_J+\rk B_{S\setminus J}\big).\label{edmonds}
\end{align}
\end{lem}
Left inverses on a common independent set extract a diagonal. A partition of $S$ gives a slice cover. Edmonds’ theorem \cite{edmonds} makes these bounds meet. Ganz \cite[Lemma~4.3 and Theorem~4.4]{ganz1} uses the same min--max theorem on contracted rank-one lists in a product criterion.\prooflink{minmax}{Proof}
When $A=\partial_1$, column independence means acyclicity in the primal graph $G$. When $K$ is coherently oriented, $B=\partial_2^t$ is the incidence matrix of the dual graph $G^*$, so independence means a dual forest; even on a nonorientable surface, where edge signs in $B$ may agree, any dual forest still admits a $\pm1$ maximal minor over $\Z$ by deleting one root per tree and peeling leaves inductively.

\clearpage
\section{Recovering a surface and erasing an edge}\label{erase}

On the tetrahedron a path and a star both span the vertices. Only the path avoids a dual cycle (Appendix~\ref{picforest}). Let $\lambda$ be the fewest edge deletions disconnecting the primal graph $G$. Each mixed triangle contributes two cut edges, so a cut traces cycles in the simple dual graph. Thus $\lambda\ge3$. Erasing an edge sets its middle slice to zero.

\begin{thm}[Sharp erasure threshold]\label{sharp}
For $\T(K)$, the minimum number of edge erasures needed to drop the subrank below $v-1$ is $\lambda$, both over $\Z$ and over every field. Among erasure sets of size $\lambda$, the subrank drops precisely on the minimum edge cuts of $G$—together, on the tetrahedron alone, with the minimum edge cuts of $G^*$.
\end{thm}
\lead{Why the dual graph matters.} Disconnecting $G$ lowers the vertex rank. For fewer than $\lambda$ erasures the key is to find a surviving primal spanning tree whose dual edges are also acyclic.\prooflink{sharp}{Proof}

\subsection{How three ranks determine the surface}

For a closed orientable surface of genus $g$, $\chi=v-m+f=2-2g$. At a given $\chi$, how do we test orientability (Appendix~\ref{picglue})?

\begin{thm}[Reconstruction]\label{reconstruct}
Over $\Z$ and over every field $k$, the unweighted flag tensor $\T(K)$ satisfies
\begin{equation}\label{euler}
 Q=v-1,\qquad R=m-1,\qquad 3\chi(K)=3Q-R+2 .
\end{equation}
Over a field $k$, one also has $\sr_k(\T(K))=Q$, while the face flattening has rank $r_F=f-\dim_k H_2(K;k)$. Consequently, the triple $(Q,R,r_F)$ over $\Q$ uniquely determines the closed connected surface up to homeomorphism.
\end{thm}
\lead{Reading the three numbers.} A common forest supplies $\dd_{v-1}$. The edge slices $a_e b_e^t$ have just the one relation $\sum_e a_e b_e^t=0$ up to scaling. Hence $R=m-1$. Now $v=Q+1$ and $3f=2m$ give \eqref{euler}. Over $\Q$ the dimension $f-r_F$ is one for an orientable surface and zero otherwise.\prooflink{reconstruct}{Proof}
For an orientable surface of genus $g$, \eqref{euler} reads $6g=R-3Q+4$: although subdividing $K$ inflates both $Q$ and $R$, this linear combination remains invariant. Moreover, Kronecker multiplicativity of restrictions against the matching vertex and edge flattenings ensures $Q(\T(K)^{\bo n})=Q^n$ and $R(\T(K)^{\bo n})=R^n$ for all $n\ge1$.

\pan{\small\lead{From a surface to primes and back.} When $K$ is coherently oriented, applying Theorem~\ref{arith} to the positive and negative parts of $\T(K)$ produces two disjoint sets of $2m$ primes whose triple-divisor count difference equals $\T(K)$. When $K$ is nonorientable, we first pass to the cycle $E\T(K)$ via Proposition~\ref{anchor}: realizing its two signs by primes and then dropping the three anchor labels recovers $\T(K)$ and the homeomorphism type of $K$ (even though the enlarged tripartite support complex differs from $K$).}

\picturehead{Why the third number matters}
Both the torus and the Klein bottle have $\chi=0$ and therefore obey $R=3Q+2$. Over $\Q$, however, the torus has $r_F=f-1$—reflecting the fundamental cycle formed by summing its coherently oriented faces—whereas an orientation-reversing loop on the Klein bottle eliminates that relation and forces $r_F=f$. Over $\F_2$, signs disappear and both surfaces yield $r_F=f-1$.

\clearpage
\subsection{One erasure breaks the cycle before it lowers the subrank}\label{hodge}

Whereas $G^*$ places a vertex inside each original face of $K$, let $\Gamma$ denote the dual graph of $\sd K$, placing one vertex at each of the $4m$ flags and joining flags that share two labels.

\phantomsection\label{erasureexample}\lead{Which sum changes first?} Returning to p.~\pageref{dictionary}, suppose we erase all four flags over edge $04$ from our two prime samples. The prime $1\,000\,017\,000\,209$ vanishes from $\mathcal P_+$, while $1\,000\,054\,621\,199$ survives over edge $03$ in $\mathcal P_-$, shifting the pairwise counts at $53\cdot239$ from $(1,1)$ to $(0,1)$ and destroying marginal indistinguishability. Nevertheless, Theorem~\ref{sharp} keeps the subrank at $v-1=8$, and breaking the single global relation among the $27$ edge slices leaves the remaining $26$ slices linearly independent, keeping the rank at $26$ as well: a fundamental cycle requires every flag, whereas a full diagonal needs only a well-chosen spanning tree.

Fix a coherent orientation on $K$, writing $\sigma_\tau\in\{\pm1\}$ for the sign of flag $\tau$ in $\T(K)$ and $\gamma>0$ for the spectral gap (first positive Laplacian eigenvalue) of the connected graph $\Gamma$.

\lead{Before erasure.} Write $P,N$ for the indicators of the two signs. The flags form the balanced, oriented closed triangulation $\sd K$, coloured by dimension. Its margin kernel is spanned by $P-N$ by \cite[proof of Theorem~4.3]{betti}. The nonnegative real tables with the margins of $P$ are $P+t(P-N)$, $-1\le t\le0$. Only $P,N$ are integral.

\begin{thm}[Loss of ambiguity and stability]\label{stability}
If all flags over $h$ original edges ($1\le h\le m$) are deleted, every surviving table is uniquely determined by its three pairwise margins, and every real table $u$ supported on the surviving flags satisfies
\begin{equation}\label{hodgeineq}
 \sum_{i=1}^{3}\|M_i u\|_2^2\ \ge\ \gamma\,\frac{h}{m}\,\|u\|_2^2 .
\end{equation}
Furthermore, over $\Z$ and over every field the truncated flag tensor has rank $m-h$ for all $h\ge1$, while its subrank remains $v-1$ whenever $h<\lambda$.
\end{thm}
Multiplying each entry $u_\tau$ by $\sigma_\tau$ converts every pairwise marginal sum into a difference across an edge of $\Gamma$, identifying the left-hand side of \eqref{hodgeineq} with the Dirichlet energy on $\Gamma$; vanishing on $4h$ erased flags pins down the constant mode, and the spectral gap $\gamma$ supplies the quantitative bound.\prooflink{stability}{Proof}
In particular, if two surviving real tables have combined marginal discrepancy at most $\varepsilon$ in $\ell_2$, their entries differ by at most $\varepsilon\sqrt{m/(\gamma h)}$ in $\ell_2$.

\begin{cor}[The representative of least norm]\label{canonical}
Prior to erasure, combine the three margin maps into $M$, set $N=4m$, and let $\sigma$ be the flag sign vector. Among real tables supported on the flags with margins $Mu$, the unique table of minimum Euclidean norm is the orthogonal projection
\[
 Cu=u-\frac{\langle u,\sigma\rangle}{N}\sigma ,
\]
and any two real tables $u,v$ on the flags satisfy the sharp stability estimate
\begin{equation}\label{optprojection}
 \gamma\|Cu-Cv\|_2^2\le \|Mu-Mv\|_2^2 ,
\end{equation}
where $\gamma$ is the largest constant for which the inequality holds universally.
\end{cor}
Projecting off the one-dimensional kernel $\mathbb R\sigma$ minimizes the norm, and testing against a Fiedler eigenvector of $\Gamma$ (twisted by $\sigma$) saturates \eqref{optprojection}.\prooflink{canonical}{Proof}
Here $C$ projects onto $\im\partial_2^*=(\ker\partial_2)^\perp$ (p.~\pageref{minpic}). The constant $\gamma$ is sharp before erasure. After erasure $\gamma h/m$ is a guaranteed lower bound.

\clearpage
\section{How homology controls division by primes}\label{torsion}
Having used tensor ranks to read off surface topology, we now reverse the question: when we build a tensor out of consecutive boundary maps, how does integral homology dictate the primes at which a diagonal entry is lost?

\subsection{A content formula for successive boundaries}

For an integer matrix of rank $r$, the gcd of its $r$-rowed minors is the order of the torsion subgroup of its cokernel. For example, $(2)$ has cokernel $\Z/2\Z$. How do two such orders enter one coefficient? Recall that relative chains for $(K,L)$ are chains of $K$ modulo those in $L$ (Appendix~\ref{picglue}).

Let $K$ be any finite simplicial complex, fix a dimension $i\ge1$, and set $E=K_i$, $A=\partial_i$, and $B=\partial_{i+1}^{\,t}$. Writing $K^{(j)}$ for the $j$-skeleton and $K_I=K^{(i-1)}\cup I$ for any subset $I\subseteq E$, attach integer weights $w_e$ and formal indeterminates $x_e$ to form the symbolic matrix
\[
 P(x)=A\diag(w_ex_e)B^t .
\]
Let $D_j\ge0$ denote the greatest common divisor of all integer coefficients of all $j\times j$ minors of $P(x)$ (with gcd zero for an empty family or a family of zeros), and write $t(H)=|\Tor H|$ for the order of the torsion subgroup of a finitely generated abelian group $H$ ($t(H)=1$ when $H$ is torsion-free).

\begin{thm}[Paired torsion formula]\label{content}
With integral homology coefficients, the minor content $D_j$ satisfies
\begin{equation}\label{contentform}
 D_j=\gcd_I\left[
 \left(\prod_{e\in I}|w_e|\right)
 t\big(H_{i-1}(K_I)\big)\,
 t\big(H_i(K^{(i+1)},K_{E\setminus I})\big)\right] ,
\end{equation}
as $I$ ranges over all $j$-element subsets of $E$ that are $\Q$-linearly independent in both $A$ and $B$. Consequently, for the weighted tensor $T_w=\sum_{e\in E}w_e a_e\otimes e_e\otimes b_e$ and every prime $p$,
\begin{equation}
 p\nmid D_j
 \ \Longleftrightarrow\ Q_{\F_p}(T_w)\ge j
 \ \Longleftrightarrow\ T_w\restr_{\Z_p}\dd_j
 \ \Longleftrightarrow\ T_w\restr_{\Z/p^h\Z}\dd_j\quad(h\ge1).
\end{equation}
\end{thm}
Expanding $\det P_{U,V}(x)$ via Cauchy--Binet isolates distinct subsets $I$ into distinct monomials $\prod_{e\in I}x_e$; via Smith normal form, the minor gcds of $A_I$ and $B_I^t$ equal the two paired torsion orders in \eqref{contentform}, and coprimality to $p$ supplies local left inverses on both outer axes.\prooflink{content}{Proof}

\picturehead{Why the selection occurs twice}
Follow a single selection $I\subseteq E$ along the chain complex
\[
 C_{i+1}\ \xrightarrow{\ \partial_{i+1}\ }\ 
 \underbrace{C_i}_{\text{coordinates indexed by }E}\
 \xrightarrow{\ \partial_i\ }\ C_{i-1}.
\]
Although $\partial_i\partial_{i+1}=0$, inserting the diagonal multiplier $\diag(w_e x_e)$ on $C_i$ decouples the terms: extracting the coefficient of $\prod_{e\in I}x_e$ restricts the outgoing boundary $\partial_i$ to the columns in $I$ (computing homology of $K_I$), while projecting the incoming boundary $\partial_{i+1}$ onto the rows in $I$ quotients out $E\setminus I$ (computing relative homology modulo $K_{E\setminus I}$).

\pan{\small\lead{The test at a prime.} To extract $\dd_j$ over $\Z_p$, one need only exhibit a single doubly independent $j$-set $I$ whose weights and paired torsion orders are coprime to $p$. Different primes may rely on different subsets $I$; our next example shows what happens when no choice escapes the prime $2$.}

\clearpage
\phantomsection\picturehead{How one class of order two costs one diagonal entry}\label{torsionworked}
On the real projective plane, an orientation-reversing loop $c$ cannot bound an integral $2$-chain even though $2c$ does (Appendix~\ref{torsionpic}). To translate this division-by-two obstruction into a drop in tensor subrank, take the six-vertex, ten-face triangulation $L$ of $\mathbb{RP}^2$ from Table~1, with triangles
\[
 012,\ 013,\ 024,\ 035,\ 045,\ 125,\ 134,\ 145,\ 234,\ 235 .
\]
\begin{center}
\begin{tikzpicture}[font=\sffamily\small]
\coordinate (a) at (0,0);\coordinate (b) at (4.6,0);\coordinate (c) at (1.35,1.22);\coordinate (o) at (2.24,3.55);
\fill[aqua] (a)--(b)--(c)--cycle;
\draw[slate] (a)--(o)--(b);
\draw[slate,dashed] (o)--(c);
\draw[sea,very thick] (a)--(b)--(c)--cycle;
\foreach \p/\t in {a/0,b/1,c/2,o/o}{\node[vtx] at (\p){$\t$};}
\node[sea] at (2.13,.37){$t$};
\node[anchor=west,text width=9.8cm,align=left,ink] at (5.45,1.72){
Adjoin a single apex $o$ and form the tetrahedron $o*t$ over every triangle $t$ of $L$ to build the simplicial cone $K=o*L$.\\[5pt]
Assign weight $1$ to every base triangle of $L$ and weight $0$ to every lateral triangle meeting $o$, so that each tetrahedron retains a single weighted face in its boundary.};
\end{tikzpicture}
\end{center}
\plate{One tetrahedron of the cone}{The cone $K=o*L$ is defined combinatorially; the sketch illustrates how one $3$-simplex attaches to its base without requiring an embedding of $\mathbb{RP}^2$ in $\mathbb R^3$.}

Applying Theorem~\ref{content} to $K=o*L$ at dimension $i=2$, any $10$-set $I$ of nonzero weight must consist of all ten base triangles. Because each tetrahedron $o*t$ meets $I$ exclusively at its base $t$, $B_I^t$ is the identity matrix (with $o$ ordered first) and contributes relative torsion $1$. On the outgoing side, $K_I$ consists of $L$ together with the six cone edges from $o$, yielding $H_1(K_I;\Z)\simeq\Z^5\oplus\Z/2\Z$ with torsion generated by the loop $0\to1\to4\to0$; hence \eqref{contentform} gives $D_{10}=1\cdot2\cdot1=2$.

\lead{Check it directly.} First put every $x_t=1$. Take the ten edges of $L$ disjoint from vertex $0$ in lexicographic order. The determinant is $-2$. Deleting row $14$ and column $235$ leaves determinant $-1$. Modulo two the ten columns sum to zero, so every ten-rowed minor is even. Restoring the variables multiplies each minor by the product of its selected $x_t$. The coefficient gcds are therefore $D_{10}=2$ and $D_9=1$.

\picturehead{Where is the factor two?}
Writing $[ijk]$ for an oriented base triangle and setting $c=[01]+[14]-[04]$, the integral $2$-chain
\[
\begin{aligned}
z={}&[012]+[013]+[024]+[035]-[045]\\
 &-[125]-[134]+[145]+[234]-[235]
\end{aligned}
\]
satisfies $\partial_2 z=2c$. To verify directly that no integral combination of base triangles can have boundary $c$, sum the coefficients of the five edges $14,15,23,25,34$ modulo $2$: every base triangle meets either zero or two of these edges, so every boundary evaluates to $0\bmod2$, whereas $c$ evaluates to $1\bmod2$. (In the full cone $K$, the three lateral triangles over $c$ would fill it—which is precisely why $K_I$, rather than $K$, governs the first factor of \eqref{contentform}.)

\lead{From a minor to a diagonal.} Each tetrahedron isolates one base triangle. Inverting the selected boundary submatrix yields a unit diagonal. Over a field the first flattening bounds its size by the rank of $\partial_2$ restricted to the base triangles.

\pan{\small\lead{When can we divide by two?} Over a nonzero commutative ring $D$ the minor $-1$ gives nine units. The minor $-2$ gives ten if $2$ is a unit. Reduction to any residue field bounds the size by ten. If $2$ is a nonunit, take a maximal ideal containing it. In the residue field the ten columns sum to zero, so nine is optimal. Thus $\Z$, $\F_2$ and $\Z/4\Z$ all give subrank $9$. The unweighted flag tensor of $L$ itself has subrank $5$.}

\clearpage\subsection{How much must we multiply the diagonal?}

Clearing a denominator of $12=2^2\cdot3$ in $\Z_2$ costs only $2^2$. Return to a coherently oriented closed connected triangulated surface $K$ with integer edge weights. Put $S_b=\{e:v_p(w_e)\le b\}$, with $v_p(0)=+\infty$. Let $q_b$ be the largest size of a forest in $S_b$ common to $G$ and $G^*$.
\begin{thm}[Local scalar profile]\label{local}
For every integer $b\ge0$, the largest dimension $d$ satisfying $\T_w(K)\restr p^b\dd_d$ over $\Z_p$ is $q_b$, and the same maximum holds over $\Z/p^h\Z$ whenever $h>b$.
\end{thm}
A common forest gives integral left inverses and $p^b/w_e\in\Z_p$. Conversely, lift the maps to $\Z_p$ in the modular case. In the sum of output slices retain only $S_b$. The result is $p^b(I_d+pC)$ with $C$ integral, of rank $d$ over $\Q_p$. Cauchy--Binet gives a common forest of size $d$.\prooflink{local}{Proof}
Notice how $q_b$ differs from the determinantal content: when every edge of the tetrahedron carries weight $p$, $v_p(D_3)=3$ sums the three valuations along a spanning path, whereas diagonal extraction requires only $b=1$, minimizing the \emph{maximum} valuation along the path.

\section{A tetrahedron with a diagonal at every prime}\label{tetra}
Ganz \cite[Theorems~1.2--1.4]{ganz2} gives families with full local subrank and a persistent integral gap. Alasmari \cite[Theorems~1.1 and~1.11]{alasmari} treats diagonal sources, including the passage from weights $(a,b)$ to $(1,ab)$ for coprime $a,b>1$. For our six dependent edge directions, we determine all multiples of the full diagonal in every power.

Label the vertices $0,1,2,3$, index each face by the unique vertex it omits, and orient faces as the boundary of $[0,1,2,3]$, so that an edge $e=ij$ connects vertices $i,j$ on the first axis and faces $k,l$ (its complementary pair $\bar e=kl$) on the third. Writing
\[
 L=\{x\in\Z^4:\textstyle\sum_i x_i=0\},\qquad M_e=a_e b_e^t ,
\]
each edge slice is a rank-one matrix supported on complementary pairs, satisfying
\begin{equation}\label{opposite}
 M_e=\pm(e_i-e_j)(e_k-e_l)^t,\qquad \sum_e M_e=0 .
\end{equation}
In any linear relation $\sum_e c_e M_e=0$, inspecting a single off-diagonal entry $(i,k)$ equates the coefficients of the two incident edges meeting there; connectedness across incident pairs forces all six $c_e$ to coincide. Below, a \emph{path} means a three-edge simple path visiting all four vertices.

\begin{lem}[Rank-one directions]\label{directions}
Every nonzero integral rank-one matrix lying in the $\Q$-span of $\{M_e\}_{e\in E}$ has the form $dM_e$ for a unique edge $e$ and a nonzero integer $d$.
\end{lem}
\begin{proof}
Any nonzero matrix $xy^t$ in $\operatorname{span}_\Q\{M_e\}$ has zero diagonal along with vanishing row and column sums: zero diagonal forces $\operatorname{supp}(x)\cap\operatorname{supp}(y)=\varnothing$, while vanishing sums force both supports to contain at least two indices. The supports must therefore partition $\{0,1,2,3\}$ into two complementary pairs with opposite entries on each pair, identifying $xy^t$ as a scalar multiple of a unique $M_e$; integrality then fixes $d\in\Z\setminus\{0\}$.
\end{proof}

\begin{thm}[Exact integral criterion]\label{path}
Given arbitrary nonzero integer edge weights $w_e$ on the tetrahedron, put
\[
 h_e=\gcd\left(|w_e|,\lcm_{f\ne e}|w_f|\right).
\]
For any integer $a\ne0$, the weighted tetrahedral flag tensor $W$ satisfies
\begin{equation}
 W\restr_{\Z}a\dd_3
 \quad\Longleftrightarrow\quad
 \text{there exists a spanning path $P$ such that $h_e\mid a$ for every $e\in P$.}
\end{equation}
\end{thm}
At full size the outer maps are isomorphisms on $L\otimes\Q$. Lemma~\ref{directions} forces each middle combination to be a multiple of one $M_e$. Independence on both sides forces a spanning path. Shifting by $\sum_f M_f=0$ gives the modulus $h_e$.\prooflink{path}{Proof}

\subsection{The choice of weights}
Assign primes $2,3,5$ to the three pairs of opposite edges:
\begin{equation}\label{weights}
 w_{01}=w_{23}=2,\qquad w_{02}=w_{13}=3,\qquad w_{03}=w_{12}=5 .
\end{equation}
Here $h_e=w_e$. A path uses opposite edges of one weight separated by an edge of a second weight.

\begin{samepage}
\begin{center}
\begin{tikzpicture}[font=\sffamily\small,line cap=round]
\foreach \offset/\titletext/\first/\second/\third/\fourth/\col/\midcol/\numb/\mn in
{0/{6}/0/1/3/2/sea/copper/2/3,5.25/{10}/0/1/2/3/sea/ink/2/5,10.5/{15}/0/2/1/3/copper/ink/3/5}{
\begin{scope}[xshift=\offset cm]
\coordinate (a) at (0,0);\coordinate (b) at (0,1.9);\coordinate (c) at (3.15,1.9);\coordinate (d) at (3.15,0);
\draw[slate!43,densely dashed] (a)--(d) (b)--(d) (a)--(c);
\draw[\col,line width=1.6pt] (a)--node[left]{\numb}(b) (c)--node[right]{\numb}(d);
\draw[\midcol,line width=1.6pt] (b)--node[above]{\mn}(c);
\foreach \pt/\lab in {a/\first,b/\second,c/\third,d/\fourth}
{\node[draw=ink,fill=white,circle,inner sep=2pt,minimum size=5.5mm] at (\pt){\lab};}
\node[ink] at (1.575,-.6){$a=\titletext$};
\end{scope}}
\end{tikzpicture}
\end{center}
\figtext{3}{Three spanning paths. Each least positive multiplier is the lcm of the three edge weights.}
\end{samepage}

\lead{What the torsion formula sees.} A path has weights $(a,b,a)$ and unimodular forest minors. Thus $D_3(W)=\gcd(12,18,20,45,50,75)=1$. Every prime admits an invertible path. No one path works over $\Z$ with multiplier one.

\begin{cor}[Local and integral subrank]\label{gap}
Under the weights \eqref{weights},
\[
 W\restr_{\Z}a\dd_3\quad\Longleftrightarrow\quad
 6\mid a\ \text{or}\ 10\mid a\ \text{or}\ 15\mid a .
\]
In particular, $Q_{\Z}(W)=2$, whereas $Q_{\Z_p}(W)=Q_{\Z/N\Z}(W)=3$ for every prime $p$ and every modulus $N\ge2$.
\end{cor}
At each prime one of the three products is a unit. The Chinese remainder theorem combines the maps over prime powers. Over $\Z$, $a=1$ fails all tests, but $2\cdot3-5=1$ gives two units after projection.\prooflink{gap}{Proof}
Subtracting $6\dd_3$ from $10\dd_3$ gives $4\dd_3$, which fails the test. The two witnesses use different factor maps.

\subsection{Why taking a power does not remove the obstruction}

For the square, multiplying two full one-copy scalar diagonals costs at least $6^2=36$. Choosing the second path conditionally lowers the cost to $30$ (Appendix~\ref{piclocal}).

\begin{thm}[All full diagonals in all powers]\label{full}
Let $W$ carry the weights \eqref{weights}, and for $a\ne0$ set $x=v_2(a)$, $y=v_3(a)$, and $z=v_5(a)$. For every $n\ge1$,
\begin{equation}\label{capacities}
 W^{\bo n}\restr_{\Z} a\dd_{3^n}
 \quad\Longleftrightarrow\quad
 x+y\ge n,\quad x+z\ge n,\quad y+z\ge n .
\end{equation}
Consequently, the least positive integer $\mu_n$ satisfying $W^{\bo n}\restr_{\Z}\mu_n\dd_{3^n}$ is
\begin{equation}\label{leastscalar}
 \mu_{2k}=30^k,\qquad \mu_{2k+1}=6\cdot30^k .
\end{equation}
\end{thm}
\lead{Why pairs?} The two weight-$5$ edges span a plane in $L\otimes\Q$. Take a nonzero covector killing that plane. Its $n$th tensor power cannot kill a basis. By rigidity, some basis word therefore avoids weight $5$ in every position. Its weight divides $a$, so $x+y\ge n$. Repeat for $3$ and $2$.\prooflink{full}{Proof}

\clearpage
\begin{cor}[Finite powers and the limit]\label{powers}
For every $n\ge1$, the integral subrank of $W^{\bo n}$ satisfies
\begin{equation}\label{powerbounds}
 \max\{2^n,3^{n-1}\}\le Q_{\Z}(W^{\bo n})<3^n,\qquad
 \lim_{n\to\infty}Q_{\Z}(W^{\bo n})^{1/n}=3 ,
\end{equation}
whereas over every $\Z_p$ and every quotient $\Z/N\Z$ ($N\ge2$) its subrank equals $3^n$.
\end{cor}
The limit follows from Ganz’s localization formula \cite[\S12.6]{ganz2}. For the finite bound we use the first copy to combine three blocks. With $t=n-1$ their multipliers $2\cdot6^t$, $3\cdot15^t$, $2\cdot10^t$ have gcd one.\prooflink{powers}{Proof}

\begin{samepage}
\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,block/.style={draw=sea,rounded corners=3pt,fill=aqua,minimum width=2.55cm,minimum height=.72cm}]
\node[block] (a) at (0,0){$W^{\bo(t+1)}$};
\node[block] (b) at (3.8,0){$(2,3,2)\bo W^{\bo t}$};
\draw[->,ink] (a)--(b);
\foreach \y/\c in {1.05/6,0/15,-1.05/10}{
\node[block] (p\c) at (8,\y){$\ifnum\c=15 3\else 2\fi\cdot\c^t\dd_{3^t}$};
\draw[->,slate] (b.east)--(p\c.west);}
\node[block,draw=copper,fill=sand] (c) at (12.45,0){$\dd_{3^t}$};
\foreach \n in {6,10,15}{\draw[->,copper] (p\n.east)--(c.west);}
\node[copper,font=\sffamily\footnotesize] at (12.45,.78){Bézout};
\end{tikzpicture}
\end{center}
\figtext{4}{The three scaled diagonals have a common size. At $t=1$ their multipliers give $-2\cdot12+45-20=1$.}
\end{samepage}

\begin{cor}[An actual cycle with the same obstruction]\label{anchoredW}
Adjoining three anchors turns $W$ into an exact tripartite cycle $EW$ inheriting all local, modular, and integral subranks of Corollaries~\ref{gap} and~\ref{powers}, and realizable as a difference of triple prime-divisor counts via Theorem~\ref{arith}.
\end{cor}
\begin{proof}
Adjoin one fresh anchor (distinct from vertex $0$) along each axis of $W$; the integral restriction equivalence $W\restr_{\Z} EW\restr_{\Z} W$ of Proposition~\ref{anchor} commutes with tensor powers and base change, and applying Theorem~\ref{arith} to $(EW)^\pm$ realizes the cycle in prime counts.
\end{proof}

\subsection{How many unit entries can we keep?}\label{mixcopies}
In $W^{\bo2}$ the least positive multiplier at size nine is $30$. The product of two optimal one-copy unit diagonals has size four. How many units survive if we mix the paired labels?

\begin{thm}[Strict gain for the square of an integral cycle]\label{squareexact}
Under the weights \eqref{weights}, write $Q_n=Q_{\Z}(W^{\bo n})$. Then
\[
  Q_{\Z}\big((EW)^{\bo 2}\big)=Q_2=8>4=Q_1^2=Q_{\Z}(EW)^2 ,
\]
and for every $n=2k+r$ ($r\in\{0,1\}$, $n\ge1$),
\[
 \max\{8^k 2^r,\,3^{n-1}\}\ \le\ Q_n=Q_{\Z}\big((EW)^{\bo n}\big)\ <\ 3^n .
\]
\end{thm}
\lead{What changes at eight?} At size nine both outer maps must be invertible on $(L\otimes L)\otimes\Q$. At eight each may kill a line. Choosing the alternating six-cycle on p.~\pageref{square8} identifies factors from different edge pairs. We can now combine their weights while keeping each selected slice of rank one. The resulting integer basis has determinant $27676-27675=1$. Theorem~\ref{full} excludes nine. Theorem~\ref{squareconstruction} constructs eight.\prooflink{squareexact}{Proof}

\pan{\small\lead{What does the eight measure?} Let $D$ be the triple-count difference realizing $EW$ in Corollary~\ref{anchoredW}. Taking the product of the two one-copy unit diagonals yields four entries. Joint integral maps on the paired labels in $D\bo D$ isolate eight independent entries from the same data.}

\clearpage
\section{What survives repeated subdivision?}\label{spectral}
\pan{\small\lead{Two ways of making a larger table.} Whereas \S\ref{tetra} took Kronecker powers of a fixed triangulation, here we repeatedly subdivide the faces of a \emph{single} surface into six, letting $Q_n$ and $R_n$ denote the invariants of the unweighted flag tensor $\T(\sd^n K)$. Because the underlying manifold never changes, do the normalized invariants per face still distinguish one surface from another?}
Replacing each of the eighteen faces of our torus by six triangles gives $108\cdot6$ flags. The fundamental cycle lifts to the new triangulation. We shall see why the limiting ranks per face forget the torus, while the exact remainders retain it (p.~\pageref{remainders}).

\lead{A different use of the word spectral.} Here $\Phi$ assigns a nonnegative real number to each complex tensor and $\Phi(0)=0$. For three ordered sites on a unit equilateral triangle we use $\Phi(T)=2^{2H(T)/3}$ for $T\ne0$. The factor $2/3$ is the reciprocal of the half-perimeter \cite{euclid,atg}. We follow Wang \cite[\S2.3, (H1)--(H3)]{wang} and specify the laws used below.
\begin{itemize}\setlength{\itemsep}{1pt}
\item \emph{Monotonicity and calibration:} $T\restr_{\C} U$ implies $\Phi(T)\ge\Phi(U)$, with $\Phi(\dd_d)=d$;
\item \emph{Direct-sum additivity:} $\Phi(T\oplus U)=\Phi(T)+\Phi(U)$ on block-disjoint coordinates along all three axes;
\item \emph{Matrix normalization:} any tensor having one factor fixed to a nonzero vector and matrix rank $d$ across the other two axes evaluates to $d^{2/3}$.
\end{itemize}
The first two \emph{basic laws} give $Q_{\C}\le\Phi\le R_{\C}$ and subadditivity since $T\oplus U$ restricts to $T+U$. Matrix normalization enters replication and the sharper rate in Theorem~\ref{uniform}. An example is the uniform quantum functional \cite[Corollary~3.31 in the preprint]{cvz}. With one fixed factor and matrix rank $d$, the marginal entropies are bounded by $(0,\log_2 d,\log_2 d)$ up to order. The equal diagonal attains these bounds, giving $d^{2/3}$. We require neither symmetry nor multiplicativity.

\subsection{Repeating tags while keeping one failure label}
Given a table $U$ on three anchored alphabets, form its $N$-fold shared-anchor sum $U[N]$ by taking $N$ copies of $U$ whose active labels $j$ are relabelled to disjoint pairs $(j,t)$ ($1\le t\le N$) while all three failure anchors $0_i$ remain shared across copies. Write $k=\max_i |X_i^\circ|$.
\begin{prop}[The coefficient of repeated measurements]\label{replicate}
For every $N\ge1$, a functional obeying the basic laws and matrix normalization satisfies
\begin{equation}
 0\le \Phi(U[N])-N\Phi(\pi U)
 \le (Nk+1)^{2/3}+2(Nk)^{2/3}.
\end{equation}
In particular, for the diagonal active fibres of \S\ref{branches}, \eqref{joint} characterizes the exact set of attainable pairs $(\lim_{N\to\infty}\Phi(U[N])/N,\, s)$.
\end{prop}
\begin{proof}
Deleting the anchors leaves $N$ disjoint copies of $\pi U$. For the excess, adapt Wang’s three slices for $T_B$ \cite[proof of Theorem~2.4]{wang}. Assign each remaining entry to its first anchor axis. The first slice has matrix rank at most $Nk+1$. Each later one has an earlier axis confined to $Nk$ active labels, hence rank at most $Nk$. Apply subadditivity and matrix normalization. A diagonal active block with $r$ nonzero entries rescales to $\dd_r$ over $\C$, so $\Phi(\pi U)=r$.
\end{proof}
The exponent $2/3$ is sharp. For $U=e_0\otimes e_1\otimes e_1$, $\pi U=0$ and $U[N]$ is a single slice of matrix rank $N$, so $\Phi(U[N])=N^{2/3}$.

\clearpage
\subsection{A lower bound at a finite place}\label{adicbound}
At a prime $p$, Theorem~\ref{local} trades size $q_b$ against divisibility by $p^b$. Assume a coherently oriented surface with at least one nonzero integer weight. Under contraction monotonicity, the scaling law in Appendix~\ref{pr:adic} with $\tau\ge0$, and $P_{p,\tau}(\dd_d)=\tfrac32\log_2 d$ for $d\ge1$, the best lower bound from scalar diagonals is
\[
  \max_{b\ge0,\ q_b>0}\left(\tfrac32\log_2 q_b-\tau b\log_2 p\right).
\]
For our weighted tetrahedron $W$, every prime already achieves $q_0=3$ with zero penalty, even though the global integral subrank drops to two.\prooflink{adic}{Hypotheses and proof}

\subsection{A universal density for successive subdivisions}
Märte \cite[Theorem~1.1 and Proposition~3.1]{marte} compares a subdivided complex with one simplex for the spectrum of the down-Laplacian in top dimension. Our observable is a tensor functional. For a closed triangle $D$ put $a_n=\Phi(\T(\sd^n D))$ using \eqref{flag} with just one incident face per boundary edge.
\begin{thm}[Subdivision density]\label{density}
For every functional $\Phi$ obeying the basic laws, there exists a constant $\alpha_\Phi\in[1/2,3/2]$, independent of the closed connected triangulated surface $K$, such that $a_n/6^n$ decreases weakly to $\alpha_\Phi$ and
\begin{equation}\label{densityestimate}
 \left|\frac{\Phi(\T(\sd^n K))}{f6^n}-\alpha_\Phi\right|
 \le\frac{3(n+1)}{3^n}\qquad(n\ge0).
\end{equation}
\end{thm}
Detaching the $f$ original triangles bounds $\Phi(\T(\sd^n K))$ above by $fa_n$, while projecting away all patch-boundary vertices decouples the interior blocks from below; because each patch has $6^n$ faces against $O(n2^n)$ boundary incidences, both normalized bounds converge to a common surface-independent density.\prooflink{density}{Proof}
Since $\alpha_\Phi$ erases all memory of $K$, where does the topology go under subdivision? We track the top cycles first.

\subsection{What is carried by the six triangles?}
\begin{cor}[Subdivision on top cycles]\label{topcycles}
Set $K_n=\sd^n K$. Over any nonzero commutative ring with identity, assigning coefficient $A_{ve}B_{Fe}z_F$ to each flag $(v,e,F)$ (ordered by dimension) and iterating defines a linear isomorphism $Z_2(K)\xrightarrow{\sim} Z_2(K_n)$. Over any field, writing $\beta_2=\dim Z_2(K)$ and $r_{V,n},r_{E,n},r_{F,n}$ for the three flattening ranks of $\T(K_n)$, one has
\begin{align}
 f_n&=6^n f,\qquad m_n=6^n m,\qquad 2v_n=f6^n+2\chi, \label{stagecounts}\\
 r_{V,n}&=Q_n=v_n-1,\qquad r_{E,n}=R_n=m_n-1,\qquad
 r_{F,n}=f6^n-\beta_2. \label{stageranks}
\end{align}
\end{cor}
The coefficient on any one child recovers $z_F$ after multiplication by its incidence sign. No division by six is involved, even in characteristics two and three. We compare this sign with the standard subdivision operator in Appendix~\ref{pr:topcycles}.\prooflink{topcycles}{Proof}

Geometrically, sorting barycentric coordinates locates each point inside a unique child simplex up to shared faces, assembling an explicit homeomorphism $|K_n|\simeq|K|$.\prooflink{geometry}{Geometric proof}

\lead{One depth works for all surfaces.} Notice that the error bound $3(n+1)/3^n$ in \eqref{densityestimate} depends neither on the surface $K$ nor on the specific functional $\Phi$ obeying the basic laws, even though the limiting value $\alpha_\Phi$ varies with $\Phi$.

\clearpage\phantomsection\picturehead{Where the topology remains in the ranks}\label{remainders}
Writing $f_n=f6^n$ and rearranging \eqref{stagecounts}--\eqref{stageranks} \emph{before} dividing by $f_n$ isolates three constant remainders:
\[
 \boxed{\quad Q_n-\tfrac12 f_n=\chi-1,\qquad
 R_n-\tfrac32 f_n=-1,\qquad r_{F,n}-f_n=-\beta_2.\quad}
\]
Recovering $f_n=\tfrac23(R_n+1)$ from the second identity and substituting into the other two reads off $\chi$ and (outside characteristic two) orientability at every subdivision depth $n$. Dividing by $f_n$ and passing to the limit sends all three constant offsets to zero, reconciling exact topological reconstruction (Theorem~\ref{reconstruct}) with universal asymptotic density (Theorem~\ref{density}).

\subsection{Counting the cost at a vertex}
In the proof of Theorem~\ref{density}, every edge touching a patch boundary was charged a full unit of tensor rank. Grouping all edges incident to a common boundary vertex into a single fixed-vertex matrix slice allows matrix normalization to remove the polynomial factor $n+1$:

\begin{thm}[A uniform boundary estimate]\label{uniform}
Assume in addition that any slice with one nonzero fixed factor (in any position) and matrix rank $d$ has value $d^{2/3}$, and put
\[
 r=2^{2/3},\qquad C=\frac{3r}{2-r}=\frac{3}{2^{1/3}-1}.
\]
For every $n\ge0$,
\begin{equation}\label{newrate}
 \left|\frac{\Phi(\T(K_n))}{f6^n}-\alpha_\Phi\right|
 \le \min\left\{\frac{3(n+1)}{3^n},\frac{C2^n-(C-3)r^n}{6^n}\right\}
 <\frac{12}{3^n},
\end{equation}
and the second expression inside the minimum likewise bounds $a_n/6^n-\alpha_\Phi$ from above.
\end{thm}
Let $d_n(x)$ count triangles incident to a boundary vertex $x$. Its slice has rank at most $d_n(x)$. The recurrence for $\sum_x d_n(x)^{2/3}$ gives $O(2^n)$.\prooflink{uniform}{Proof}

\subsection{How much does the limiting density determine?}
Returning to functionals constrained solely by the basic laws, we ask whether fixing the leading density $\alpha_\Phi$ and the triangulation sequence $K_n$ pins down the constant remainder.
\begin{thm}[Densities and constant corrections]\label{range}
Across all functionals satisfying the basic laws, the attainable subdivision densities $\alpha_\Phi$ fill the entire interval $[1/2,3/2]$. Moreover, for each $a\in[1/2,3/2]$ and $b(a)=\min(3-2a,2a-1)$, every constant offset
\[
 c\in[\,2-2a-b(a),\,2-2a\,]
\]
is realized on the subdivided tetrahedron by a functional satisfying $\Phi(\T(K_n))=4a6^n+c$ for all $n\ge0$.
\end{thm}
Convex combinations of the three flattening ranks $(r_V,r_E,r_F)$ obey all basic laws, and trading weight between $\tfrac12(r_V+r_E)$ and $r_F$ varies the constant offset while holding the leading slope $a$ fixed.\prooflink{range}{Proof}
At $a=1$, $\tfrac12(r_V+r_E)$ gives $4\cdot6^n$ and $r_F$ gives $4\cdot6^n-1$. The interval is exact within these convex combinations. We leave open whether the basic laws allow further corrections. Neither example satisfies matrix normalization (Appendix~\ref{densitypicture}).
\turnto{densitypicture}{Two functionals on the same sequence of spheres}

\clearpage
\section{Examples, verification and questions}\label{examples}
Table~1 summarizes our invariants across six benchmark triangulations: the penultimate column records how many three-edge deletions lower the subrank below $v-1$, while the final column lists the face-flattening ranks over $\Q$, $\F_2$, and $\F_3$ respectively.
\begin{center}
{\sffamily\small\bfseries\color{sea}Table 1.\quad Six triangulations and the first exceptional erasures\par}
\smallskip
\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Surface or triangulation &$v$&$m$&$f$&$\chi$&$Q$&$R$&Failures &Face ranks\\
\midrule
Tetrahedron &4&6&4&2&3&5&8/20&3,3,3\\
Triangular bipyramid &5&9&6&2&4&8&2/84&5,5,5\\
Octahedron &6&12&8&2&5&11&0/220&7,7,7\\
Projective plane &6&15&10&1&5&14&0/455&10,9,10\\
Periodic $3\times3$ torus &9&27&18&0&8&26&0/2925&17,17,17\\
Subdivided tetrahedron &14&36&24&2&13&35&0/7140&23,23,23\\
\bottomrule
\end{tabular}
\end{center}
On $\mathbb{RP}^2$, the drop in face rank from $10$ over $\Q$ and $\F_3$ to $9$ over $\F_2$ witnesses the mod-$2$ fundamental cycle. Among triple erasures, the tetrahedron exhibits four primal vertex-isolating stars and four dual face-isolating triangles, while the triangular bipyramid fails only on the two degree-$3$ apices; note also that although the octahedron and $\mathbb{RP}^2$ share subrank $Q=5$, their tensor ranks $11$ and $14$ separate their Euler characteristics immediately.

\subsection{Reproducibility and scope of formal verification}
The program \texttt{examples.py} builds the boundary matrices, computes the ranks and checks all $1\,203$ pairs and $10\,844$ triples of erased edges in Table~1. It exports maps and dual-forest certificates to \texttt{witnesses.json}. For the weights \eqref{weights}, \texttt{weighted.py} checks all $729$ entries of $30\dd_9$ and the modular extractions for $2\le N\le500$. Omitting label $3$ in each copy of each outer factor gives determinants $1$ and $-1$. The proofs are independent of these scripts.

\lead{Which statements have been checked?} All $25$ numbered results, from Theorem~\ref{marginaliso} to Theorem~\ref{squareconstruction}, have proofs in Lean~4.33.1. Appendix~\ref{leanaudit} gives the correspondence on p.~\pageref{proofregister}. Some printed statements combine several theorems. For example, at full size the equivalence in \code{FullDiagonal.full_iff} quantifies over all powers and all nonzero integer multipliers. The two minimality theorems then solve the even and odd cases of \eqref{leastscalar}.

The proof map \code{Proof_Index.html} opens the statement, its Lean type and the corresponding source. One can change an edge of the torus or a coefficient ring on the cone to see why a hypothesis matters. The examples illustrate the proofs. The Lean project checks them independently of the browser and the numerical scripts.

\picturehead{Checking the arithmetic examples}
We transcribed the arrays of Appendix~\ref{primecertificate} into Lean. The proof of \code{Torus108.primes_to_torus} checks primality and the small counts, then identifies the differences at the triple products with the flag tensor of a torus. For the cone the calculation starts from the simplices themselves. Deleting vertices recovers the three boundary matrices, and \code{ConeExample.Simplicial.simplicial_subrank} gives the answer over any nonzero commutative ring. The programs \code{torus.py} and \code{torsion.py} give independent checks.

\clearpage
\phantomsection\label{fouror}\picturehead{Four, eight or nine?}
What can matrix multiplication settle? With the three maps of Appendix~\ref{square8} it verifies $\dd_8$. In the proof map choose row seven, $S_{16}-11S_{35}$. Among its $64$ entries only $(7,7)$ is nonzero. Even checking all eight rows leaves one question unanswered. Could some other maps give $\dd_9$? Theorem~\ref{full} excludes every such triple of integer maps.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Question & Result in \code{SquareWitness}\\
\midrule
Do the matrices reproduce all $512$ output entries? & \code{all_coordinates}, \code{exact_test}\\
Is eight the maximum size attainable over $\Z$? & \code{square_greatest}\\
How do the values $2,4,8$, and $30$ fit together? & \code{one_and_two}\\
Does the anchored cycle $EW$ achieve the same maxima? & \code{cycle_square}\\
\bottomrule
\end{tabular}
\end{center}
The anchored cycle $EW$ is realized by Theorem~\ref{arith}. The theorem gives existence for sufficiently large scales. The $108$ explicit primes in Appendix~\ref{primecertificate} belong to the separate torus example.

\subsection{Eight primes one can check directly}\label{eightprimes}
For a self-contained hand check of Theorem~\ref{arith} at $D=1000$ and $X=20\,000\,000$, assign probe pairs $(11,13)$, $(17,19)$, and $(23,29)$ to the three binary axes, write $u$ for a word's three-probe product, and select primes $p=uq-2$ with prime cofactor $q>1000$, grouped by word parity:
\begin{center}
\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}crrr@{\qquad}crrr@{}}
\toprule
Word&$u$&$q$&$p$&Word&$u$&$q$&$p$\\
\midrule
000&4301&4733&20\,356\,631 &001&5423&3917&21\,241\,889\\
011&6061&3301&20\,007\,359 &010&4807&4357&20\,944\,097\\
101&6409&3121&20\,002\,487 &100&5083&3967&20\,164\,259\\
110&5681&3533&20\,070\,971 &111&7163&3023&21\,653\,747\\
\bottomrule
\end{tabular}
\end{center}
Testing $d=13\cdot19=247$ matches $110$ on the left and $111$ on the right (count $1$ each), whereas $247\cdot29=7163$ isolates $111$ alone; \texttt{probes.py} verifies primality by trial division and confirms equality of all $1\,000$ bounded divisor counts, recovering the octahedral $2$-cycle of \S\ref{cycles}.

\subsection{What remains open in this calculation}\label{questions}
The square has integral subrank eight and local subrank nine. Does $Q_\Z(W^{\bo n})/3^n\to1$ as $n\to\infty$? The root limit of Corollary~\ref{powers} does not decide whether the relative loss vanishes.

For a point $\Phi$ of the planar asymptotic spectrum, can we compute $\alpha_\Phi$? If we subtract $f6^n\alpha_\Phi$ from $\Phi(\T(\sd^n K))$, does the remainder converge to a topological invariant of $K$? Theorem~\ref{uniform} gives a bound of order $f2^n$. Under the basic laws alone the density and face counts do not determine the constant term, by Theorem~\ref{range}.

\clearpage
\phantomsection\pdfbookmark[2]{What the two subjects tell each other}{lastpage}\label{conclusions}
\picturehead{Conclusion. What the two subjects tell each other}
Why did $53\cdot107$ occur once in each list? In one list the third label was $239$, in the other $241$. In the drawing on p.~\pageref{firstedge} the two small triangles traverse the segment $0M$ in opposite directions. The difference of the two counts and the boundary coefficient of that segment are the same integer.

There is a second way to read the drawing. Fix the old vertex and the old face. Two edges join them in the incidence calculation of $\partial_1\partial_2$. Add the two contributions and we obtain zero. Keep the edge index for every vertex and every face and we obtain the flag tensor. This choice of what to sum and what to keep connects the two theories.

\lead{How much of a surface fits into three integers?} For an unweighted flag tensor of a closed connected triangulated surface, $Q$ and $R$ give $3\chi=3Q-R+2$. The rational face rank supplies the missing bit of information, orientability. In our example $(8,26,17)$ gives $\chi=0$ and $18-17=1$. The last subtraction distinguishes the torus from the Klein bottle. Theorem~\ref{arith} also lets us run the experiment backwards, prescribing a cycle first and then finding two prime samples that realize it.

\lead{What does one erased edge destroy?} On a closed connected oriented surface the fundamental cycle uses every flag. One erased edge therefore restores unique recovery on the surviving flags. A diagonal of size $v-1$ needs only a spanning tree whose dual edges form a forest. The first possible loss of subrank occurs at the edge connectivity $\lambda$. At that size the minimum primal cuts account for every loss, with the additional minimum dual cuts on the tetrahedron (Theorem~\ref{sharp}).

\lead{Where does the factor of two come from?} The cone on the projective plane is contractible. The class of order two lies in a selected subcomplex. Theorem~\ref{content} explains why it appears in the minors by pairing an absolute and a relative homology group for the same choice of simplices. At $p=2$ the largest unit diagonal drops from ten entries to nine. On the tetrahedral sphere the forest minors are units. Here the obstruction comes from the weights.

\lead{What does the limit miss?} For the weighted tetrahedron $W$, Ganz’s formula \cite[\S12.6]{ganz2} gives $Q_\Z(W^{\bo n})^{1/n}\to3$. At finite depth Theorem~\ref{full} determines every allowed multiplier of the full diagonal. If $\mu_n$ is the least positive one, then
\[
 \mu_{2k}=30^k\quad(k\ge1),\qquad \mu_{2k+1}=6\cdot30^k\quad(k\ge0).
\]
With two copies we can extract nine ones over every $\Z_p$. Over $\Z$ the least positive multiplier for nine equal entries is $30$. Insist on ones and the maximum is eight. Separate one-copy extractions give only four. The eight come from the integral bases in Appendix~\ref{square8}. Whether the fraction of missing units tends to zero remains open.

\pan{\small\lead{What survives subdivision?} On dividing the three rational ranks by the number $f_n$ of faces we obtain the same limits $(1/2,3/2,1)$ for every surface. Subtract the leading terms instead. At every depth the remainders are\[  (Q_n-\tfrac12 f_n,\ R_n-\tfrac32 f_n,\ r_{F,n}-f_n)=(\chi-1,-1,-\beta_2). \]The torus gives $(-1,-1,-1)$, the sphere $(1,-1,-1)$ and the Klein bottle $(-1,-1,0)$.}
\smallskip
For a general functional satisfying the basic laws, Theorem~\ref{density} bounds the error per face by $3(n+1)/3^n$. Whether a topological remainder survives for a given planar spectral point remains open.\par We began by keeping the terms of a sum that vanishes. We end by keeping the terms in the three ranks that vanish in the limit after division by the face count. In both calculations those terms determine the surface.
\turnto{primecertificate}{Check the two lists of primes}
\turnto{bothways}{Recover the torus from the three ranks}

\clearpage

\appendix
\section{Symbols, spaces and maps}\label{symbols}
Symbols introduced temporarily inside a single proof retain their local definition there; the four tables below collect the global notation shared across sections.

\picturehead{Reading a three-way table}
\begin{tabularx}{\linewidth}{@{}>{\color{ink}}p{34mm}Y@{}}
\toprule
\entry{X_1,X_2,X_3}{Finite label alphabets along the three axes; identical symbols in distinct positions always denote distinct vertices.}
\entry{\Omega,\ C_\Omega}{Set of admissible triples and the three-coloured simplicial complex generated by those triangles and their faces; cells outside $\Omega$ carry zero.}
\entry{e_i,\ e_e}{Standard basis vectors: $e_i$ has $1$ at coordinate $i$ and $0$ elsewhere, while $e_e$ is indexed directly by an edge $e$.}
\entry{U_{ijk},\ M_\ell U}{Individual table entry and pairwise marginal sum along axis $\ell$, e.g.\ $(M_2U)_{ik}=\sum_j U_{ijk}$.}
\entry{u^+,u^-}{Entrywise positive and negative parts $\max(u,0)$ and $\max(-u,0)$, satisfying $u=u^+-u^-$.}
\entry{X_i^\circ,\ \pi,\ E}{Active (non-anchor) label sets, projection deleting anchor coordinates, and cycle embedding sending $e_j\mapsto e_j-e_0$ on each axis.}
\entry{a_j,b_j,l_j,u_j}{Candidate and observed active diagonal counts, together with their lower and upper feasible bounds in \S\ref{branches}.}
\entry{r,s,B}{Occupied active support size, total active multiplicity $\sum_j a_j$, and global capacity bound $U_{000}+\sum_j b_j$.}
\entry{p,\ell,d,D}{In \S\ref{probes}: a sampled prime $p$, an assigned label probe prime $\ell\mid p+2$, a tested divisor $d$, and the divisor cutoff $D$.}
\bottomrule
\end{tabularx}

\picturehead{Reading a tensor calculation}
\begin{tabularx}{\linewidth}{@{}>{\color{ink}}p{34mm}Y@{}}
\toprule
\entry{D,\ k,\ \Z,\ \Q}{A nonzero commutative base ring, a field, the integers, and the rationals (in \S\ref{spectral}, $D$ temporarily denotes a closed $2$-simplex).}
\entry{\otimes,\ \bo}{Tensor product of modules and Kronecker product of three-way tensors, where $(U\bo V)_{(i,i')(j,j')(k,k')}=U_{ijk}V_{i'j'k'}$.}
\entry{T\restr_D U}{Restriction over $D$: rectangular $D$-linear maps along the three axes transform $T$ into $U$.}
\entry{\dd_d,\ a\dd_d}{Unit diagonal tensor $\sum_{i=1}^d e_i^{\otimes3}$ of size $d$, and its scalar multiple by $a$.}
\entry{Q_D,\ R_D,\ \sr_k}{Subrank, tensor rank, and slice rank; ordinary matrix rank is written $\rk$.}
\entry{T^{\bo n}}{$n$-fold Kronecker tensor power, indexed along each axis by words of length $n$.}
\bottomrule
\end{tabularx}
\turnto{rankdefs}{Return to the definitions of rank and subrank}

\clearpage
\picturehead{Reading the topology}
\begin{tabularx}{\linewidth}{@{}>{\color{ink}}p{34mm}Y@{}}
\toprule
\entry{K,\ V,E,F}{A simplicial triangulation together with its vertex, edge, and triangle sets (here $E$ denotes edges rather than anchor extension).}
\entry{v,m,f,\chi,g}{Cardinals $|V|,|E|,|F|$, Euler characteristic $\chi=v-m+f$, and orientable genus $g$.}
\entry{G,\ G^*,\lambda}{Primal $1$-skeleton graph of $K$, dual face-adjacency graph, and primal edge-connectivity.}
\entry{\partial_i,\ H_i}{Simplicial boundary operator from $i$-chains to $(i-1)$-chains, and homology group $\ker\partial_i/\im\partial_{i+1}$.}
\entry{K^{(i)},\ \sd K}{The $i$-skeleton of simplices of dimension $\le i$, and the barycentric subdivision of $K$.}
\entry{A,B,\ a_e,b_e}{On a surface, $A=\partial_1$ and $B=\partial_2^t$, whose $e$th columns are $a_e$ and $b_e$.}
\entry{\T,\ \T_w,\ M_e}{Unweighted and weighted flag tensors, with unweighted edge slices $M_e=a_e b_e^t$.}
\entry{\Gamma,\sigma_\tau,\gamma}{Flag-adjacency graph (dual to $\sd K$), coherent orientation sign of flag $\tau$, and first positive Laplacian eigenvalue of $\Gamma$.}
\entry{C,\ \sigma}{In Corollary~\ref{canonical}: orthogonal projection off $\mathbb R\sigma$, and the vector $\sigma=(\sigma_\tau)$ of all flag signs.}
\entry{L,\ \partial_2^*}{In \S\ref{cycles}: top Hodge Laplacian $\partial_2^*\partial_2$ and the Euclidean transpose of $\partial_2$ (in \S\ref{tetra}, $L$ denotes the zero-sum lattice in $\Z^4$).}
\bottomrule
\end{tabularx}

\picturehead{Reading the arithmetic and the limits}
\begin{tabularx}{\linewidth}{@{}>{\color{ink}}p{34mm}Y@{}}
\toprule
\entry{\F_p,\ \Z_p}{Prime field $\Z/p\Z$ and ring of $p$-adic integers, equivalently compatible residues modulo $p^h$ for $h\ge1$.}
\entry{v_p(a),\ |a|_p}{$p$-adic valuation of $a\ne0$ and normalized absolute value $p^{-v_p(a)}$ (e.g.\ $v_2(12)=2$, $|12|_2=1/4$).}
\entry{D_j,\ \Tor H}{Greatest common divisor of all integer coefficients of $j\times j$ symbolic minors, and the torsion subgroup of $H$.}
\entry{S_b,\ q_b}{Subset of edges with $v_p(w_e)\le b$, and the size of a largest common primal-dual forest contained in $S_b$.}
\entry{W,\ \mu_n}{The $(2,3,5)$-weighted tetrahedral flag tensor, and the least positive integer $a$ with $W^{\bo n}\restr_\Z a\dd_{3^n}$.}
\entry{H,\ \Phi,\ \alpha_\Phi}{Logarithmic planar functional in bits, calibrated functional $2^{2H/3}$, and limiting per-face subdivision density ($H_i$ always denotes homology).}
\entry{\|u\|_2}{Standard Euclidean $\ell_2$-norm $(\sum_\tau u_\tau^2)^{1/2}$ of a real table.}
\bottomrule
\end{tabularx}
\turnto{hodge}{Return to the stability bound}

\clearpage
\section{Glossary of concepts}\label{terms}
\picturehead{From triangles to homology}
\defterm{Simplex and face}{Points, segments, and filled triangles are simplices of dimensions $0$, $1$, and $2$. Any simplex spanned by a subset of vertices is a face of the larger simplex, though on a triangulated surface \emph{face} ordinarily refers to a $2$-simplex.}
\defterm{Simplicial complex}{A family of simplices closed under taking faces, such that any two simplices are either disjoint or intersect in a single shared face; combinatorially, it is specified entirely by its vertex subsets.}
\defterm{Triangulated closed surface}{A finite $2$-dimensional simplicial complex in which every edge lies on two triangles and the link of each vertex is a single cycle; \emph{closed} means compact without boundary.}
\defterm{Link}{For a vertex $v$, the edges opposite $v$ in the incident triangles, together with their endpoints. On a closed surface every vertex link is a single cycle (though our edge-cut proof requires only triangular face boundaries and connected dual adjacency).}
\defterm{Orientation}{A cyclic ordering of a triangle's vertices, up to even permutation. Face orientations are \emph{coherent} if adjacent triangles traverse every shared edge in opposite directions; a surface admitting such a choice is \emph{orientable}.}
\defterm{Chain and boundary}{A formal linear combination of oriented simplices, where reversing orientation negates the coefficient. Setting $\partial[i,j]=[j]-[i]$ and $\partial[i,j,k]=[j,k]-[i,k]+[i,j]$ ensures $\partial_{i-1}\partial_i=0$ by pairwise endpoint cancellation.}
\defterm{Cycle and homology class}{A chain with vanishing boundary is a \emph{cycle}; two cycles are homologous if their difference bounds a higher-dimensional chain. The perimeter of a single face bounds that face, whereas a meridian loop on a torus bounds nothing.}
\defterm{Fundamental cycle}{On a coherently oriented closed connected surface, the sum of all oriented faces with unit coefficients; shared edges cancel pairwise, generating $H_2(K;\Z)\simeq\Z$.}
\defterm{Relative homology}{Given a subcomplex $L\subseteq K$, quotienting out chains supported in $L$ turns any chain in $K$ whose boundary lies wholly inside $L$ into a relative cycle.}
\defterm{Betti number and torsion}{Over a field, the $i$th Betti number is $\dim H_i(K;k)$. Over $\Z$, nonzero homology classes annihilated by some positive integer $m$ generate the finite \emph{torsion} subgroup $\Tor H_i(K;\Z)$.}
\defterm{Gluing and the quotient topology}{Starting from disjoint triangles, identifying paired boundary edges endows the glued space with the quotient topology, in which a set is open precisely when its preimage in every triangle is relatively open.}
\defterm{Homeomorphism}{A continuous bijection with continuous inverse, capturing topological equivalence independently of the chosen triangulation; Appendix~\ref{classification} constructs one explicitly via polygonal normal forms.}
\turnto{picglue}{See the polygon example}

\clearpage
\picturehead{From observations to linear algebra}
\defterm{Marginal and fibre}{Summing a three-way table along one axis produces a two-way \emph{marginal}; the set of admissible tables sharing all three pairwise marginals forms a \emph{fibre}, and differences within a fibre are signed cycles.}
\defterm{Kernel and image}{The input vectors mapped to zero and the subspace of attainable outputs, respectively; for the combined pairwise-margin operator, the kernel consists precisely of marginal-invisible perturbations.}
\defterm{Harmonic chain}{A chain annihilated by the Hodge Laplacian $\partial_i^*\partial_i+\partial_{i+1}\partial_{i+1}^*$; at the top dimension of a $2$-complex, $\partial_3=0$ reduces this operator to $\partial_2^*\partial_2$.}
\defterm{Eigenvalue and spectral gap}{An eigenvalue $\lambda$ satisfies $Lu=\lambda u$ for some nonzero $u$. For the graph Laplacian its smallest positive eigenvalue $\gamma$ gives $\langle Lu,u\rangle\ge\gamma\|u\|_2^2$ whenever $u\perp\ker L$.}
\defterm{Flag and subdivision}{A nested incidence triple $v\in e\subset t$ on a surface; connecting the vertex, edge midpoint, and face barycentre produces one $2$-simplex of $\sd K$ (Figure~2).}
\defterm{Dual graph}{The graph $G^*$ placing one vertex inside each $2$-simplex of $K$ and one edge across each shared $1$-simplex, encoding face-to-face walks.}
\defterm{Forest, tree and spanning tree}{An acyclic graph is a \emph{forest}, a connected forest is a \emph{tree} (isolated vertices included), and a tree visiting every vertex of $G$ is a \emph{spanning tree}.}
\defterm{Matroid and rank}{A finite set equipped with a hereditary family of independent subsets satisfying the exchange axiom; the \emph{rank} of any subset is the size of its largest independent subset, exemplified by forests in a graph.}
\defterm{Simple tensor, slice and flattening}{A simple tensor has entries $x_i y_j z_k$. A slice has the form $x_i B_{jk}$ or its analogue in a different position. A \emph{flattening} is a matrix with one axis indexing rows and the other two indexing columns.}
\defterm{Restriction and unit}{Applying separate linear maps along the three axes defines a restriction. Over $\Z$, only $\pm1$ are invertible units, whereas over $\Z_p$ every integer prime to $p$ becomes invertible.}
\defterm{Minor and Smith form}{A \emph{minor} is the determinant of a square submatrix. Every integer matrix reduces under unimodular row and column operations to a diagonal Smith normal form whose invariant factors record minor gcds and cokernel torsion.}
\defterm{Local and global}{Here \emph{local} properties hold over $\Z_p$ at each prime $p$ individually, whereas \emph{global} properties require a single triple of integer matrices over $\Z$; \S\ref{tetra} separates the two.}
\turnto{piclocal}{See the arithmetic example}

\clearpage
\section{From eight binary words to a closed surface}\label{piccube}
Write $x_i,y_j,z_k$ ($i,j,k\in\{0,1\}$) for the coloured vertices in the three coordinate positions, so each binary word $ijk$ names the triangle $[x_i,y_j,z_k]$. Arrange $y_0,z_0,y_1,z_1$ cyclically around a square, cone that square to $x_0$, and form a second square pyramid with apex $x_1$:

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \idx/\dx/\cA/\cB in {0/0/aqua/sand,1/7.55/sand/aqua}{
\begin{scope}[xshift=\dx cm]
\coordinate (w) at (-2.72,0);\coordinate (u) at (0,2.38);
\coordinate (e) at (2.72,0);\coordinate (r) at (0,-2.38);
\coordinate (x) at (0,0);
\foreach \s/\t/\col in {w/u/\cA,u/e/\cB,e/r/\cA,r/w/\cB}
  \filldraw[draw=slate,fill=\col,semithick] (x)--(\s)--(\t)--cycle;
\foreach \s/\where/\name in {w/left/y_0,u/above/z_0,e/right/y_1,r/below/z_1}{
\node[dotv] at (\s){};\node[\where,ink] at (\s){$\name$};}
\node[vtx] at (x){$x_{\idx}$};
\ifnum\idx=0
\node[sea] at (-.93,.79){$+000$};\node[copper] at (.93,.79){$-010$};
\node[sea] at (.93,-.79){$+011$};\node[copper] at (-.93,-.79){$-001$};
\else
\node[copper] at (-.93,.79){$-100$};\node[sea] at (.93,.79){$+110$};
\node[copper] at (.93,-.79){$-111$};\node[sea] at (-.93,-.79){$+101$};
\fi
\draw[very thick,sea] (w)--(u);
\end{scope}}
\end{tikzpicture}
\end{center}
\plate{C.1\quad Two hemispheres of the octahedron}{Identifying matching perimeter labels glues the two flat four-triangle disks along their equatorial square while keeping $x_0$ and $x_1$ distinct; the highlighted segments merge into $[y_0,z_0]$, and signs reflect parity $(-1)^{i+j+k}$ in colour order.}

\picturehead{Read a single measurement from the drawing}
Holding the last two labels fixed at $(y_0,z_0)$ selects one triangle from each disk, whose signed entries cancel across the highlighted equator:
\[
             (M_1u)_{00}=u_{000}+u_{100}=1-1=0.
\]
Holding $(x_0,z_0)$ fixed instead selects two adjacent triangles inside the left disk, where $(M_2u)_{00}=u_{000}+u_{010}=1-1=0$ cancels across the radial spoke $[x_0,z_0]$. Every one of the twelve edges cancels in the same way, without requiring any embedding in $\mathbb R^3$.

\picturehead{Why the surface is a sphere}
The complex has $6$ vertices, $3\times4=12$ bichromatic edges, and $8$ triangles, giving Euler characteristic $\chi=6-12+8=2$; lifting $x_0$ and $x_1$ above and below the equatorial square realizes the glued disks directly as the boundary of a regular octahedron.

\pan{\lead{What changes if one entry is known?} If two tables share all three pairwise marginals and also agree at cell $000$, their difference vanishes at $000$; edge cancellation then forces zero across every neighbouring triangle until all eight entries vanish. Measuring a single triple resolves the entire octahedral ambiguity.}
\turnto{cycles}{Return to the cycle interpretation}

\clearpage
\section{Gluing a polygon and computing the Euler characteristic}\label{picglue}
Figure~D.1 recalls two classical quotient recipes on a square: identify opposite $a$-sides so their arrows match, and do the same for the $b$-sides, merging arrow tails with arrow tails and heads with heads.
\begin{center}
\begin{tikzpicture}[font=\sffamily\small]
\foreach \idx/\dx/\titletext in {0/0/Torus,1/7.7/Projective plane}{
\begin{scope}[xshift=\dx cm]
\coordinate (a) at (0,0);\coordinate (b) at (4.35,0);\coordinate (c) at (4.35,3.55);\coordinate (d) at (0,3.55);
\fill[aqua!52] (a) rectangle (c);
\draw[sea,very thick,arrowat] (a)--(b);
\draw[copper,very thick,arrowat] (b)--(c);
\ifnum\idx=0
\draw[sea,very thick,arrowat] (d)--(c);
\draw[copper,very thick,arrowat] (a)--(d);
\foreach \i in {a,b,c,d}{\node[vtx] at (\i){$P$};}
\else
\draw[sea,very thick,arrowat] (c)--(d);
\draw[copper,very thick,arrowat] (d)--(a);
\foreach \i in {a,c}{\node[vtx] at (\i){$P$};}
\foreach \i in {b,d}{\node[vtx] at (\i){$Q$};}
\fi
\node[below,sea] at (2.18,-.05){$a$};\node[above,sea] at (2.18,3.60){$a$};
\node[left,copper] at (-.1,1.77){$b$};\node[right,copper] at (4.45,1.77){$b$};
\node[ink,align=center] at (2.18,1.77){\titletext};
\end{scope}}
\end{tikzpicture}
\end{center}
\plate{D.1\quad Arrow directions determine the quotient manifold}{Corner labels $P,Q$ track vertex equivalence classes after gluing; although we count polygonal cells here for brevity, the flag tensor in the main text always uses a genuine simplicial triangulation.}

\picturehead{Count once, after identifying equal corners}
After gluing, each quotient has one $2$-cell and two $1$-cells ($a$ and $b$), while the four corners coalesce into a single vertex $P$ on the torus versus two distinct vertices $P,Q$ on $\mathbb{RP}^2$:
\[
 \chi(\text{torus})=1-2+1=0,\qquad
 \chi(\text{projective plane})=2-2+1=1.
\]
Splitting an edge by a new vertex adds one $0$-cell and one $1$-cell, while cutting a polygon along a diagonal adds one $1$-cell and one $2$-cell; both moves leave $v-m+f$ invariant, so every simplicial refinement inherits the same $\chi$.

\picturehead{Where the coefficient field enters}
Traversing the perimeter of the square counterclockwise from the lower-left corner reads $a+b-a-b=0$ on the torus, but $a+b+a+b=2(a+b)$ on $\mathbb{RP}^2$. Over $\Q$ (or any field of odd characteristic), no nonzero multiple of the $\mathbb{RP}^2$ cell can have zero boundary, whereas over $\F_2$ the factor $2$ vanishes—explaining why the face-flattening rank drops only in characteristic two in Table~1.

\pan{\lead{Checking the same computation with triangles.} In the $6$-vertex, $10$-triangle triangulation of $\mathbb{RP}^2$ in Table~1, the face flattening has rank $10$ over $\Q$ and $9$ over $\F_2$: the single lost rank over $\F_2$ reflects the mod-$2$ fundamental cycle obtained by summing all ten triangles.}
\turnto{reconstruct}{Return to the reconstruction theorem}

\clearpage
\phantomsection\pdfbookmark[2]{A cycle of order two}{torsionpicture}
\picturehead{A cycle of order two}\label{torsionpic}
On the glued projective plane of Figure~D.1, walking along $a$ from $P$ to $Q$ and continuing along $b$ from $Q$ back to $P$ traces a closed $1$-cycle $c=a+b$, drawn below with the two arcs separated for clarity:
\begin{center}
\begin{tikzpicture}[font=\sffamily\small,>=Stealth]
\draw[sea,very thick,arrowat](0,0) to[bend left=56] (4.8,0);
\draw[copper,very thick,arrowat](4.8,0) to[bend left=56] (0,0);
\node[vtx] at (0,0){$P$};\node[vtx] at (4.8,0){$Q$};
\node[above,sea] at (2.4,1.4){$a$};
\node[below,copper] at (2.4,-1.4){$b$};
\node[ink] at (2.4,0){$c=a+b$};
\draw[->,slate,thick](5.55,0)--(7.43,0) node[midway,above]{$\bmod\,2c$};
\begin{scope}[xshift=8.3cm]
\foreach \k in {0,1,2,3,4}{
\pgfmathsetmacro{\xx}{1.2*\k}
\ifodd\k
\node[vtx,draw=copper,fill=sand] at (\xx,0){$1$};
\else
\node[vtx,draw=sea,fill=aqua] at (\xx,0){$0$};
\fi}
\foreach \k/\word in {0/0,1/c,2/2c,3/3c,4/4c}{\node[below] at (1.2*\k,-.34){$\word$};}
\draw[->,sea,thick](0,.42) to[bend left=56] (2.4,.42);
\draw[->,sea,thick](2.4,.42) to[bend left=56] (4.8,.42);
\node[ink] at (2.4,1.73){adding one boundary};
\node[ink] at (2.4,-1.43){two homology classes};
\end{scope}
\end{tikzpicture}
\end{center}
\plate{D.2\quad Wrapping twice around $\mathbb{RP}^2$}{Adding the boundary of the square shifts multiples of $c$ by two steps along $\Z c$, partitioning all integer multiples into just two homology residue classes ($0$ and $1$).}

\picturehead{Where does the two come from?}
Because $\partial(ra+sb)=(r-s)(Q-P)$, every integral $1$-cycle has the form $rc$ ($r\in\Z$), while the unique $2$-cell has boundary $2c$, making $\im\partial_2=2\Z c$. Consequently,
\[
  H_1(\mathbb{RP}^2;\Z)=\Z c/2\Z c\simeq\Z/2\Z :
\]
the class $[c]$ is nonzero, yet $2[c]=0$. Written in the cycle basis $\{c\}$, the incoming boundary map is simply the $1\times1$ matrix $(2)$, whose sole invariant factor $2$ equals $|\Tor H_1|$—the prototype of the first torsion factor in Theorem~\ref{content}.

\picturehead{What changes in the relative group?}
To visualize the second factor of \eqref{contentform}, consider a single filled triangle $[P,Q,R]$ and take $L$ to be its three-edge perimeter. In the relative chain group $C_*(K,L)=C_*(K)/C_*(L)$, every edge in $L$ is set to zero, turning the filled triangle itself into a relative $2$-cycle even though its ordinary boundary has three nonzero terms. In Theorem~\ref{content}, quotienting out the unselected simplices $K_{E\setminus I}$ plays this exact role.

\pan{\lead{What does the quotient remove?} In $H_1(\mathbb{RP}^2;\Z)$, $2c$ vanishes because we quotient cycles by boundaries of $2$-cells; in relative homology $H_i(K^{(i+1)},K_{E\setminus I})$, discarded $(i)$-simplices vanish before boundaries are even taken, isolating the incoming boundary minor on $I$.}
\turnto{content}{Return to the paired torsion formula}

\clearpage
\section{A reader's first Hodge calculation}\label{pichodge}
Whereas an algebraic uniqueness proof tells us what happens when pairwise marginals match \emph{exactly}, bounding reconstruction error under noisy marginals requires a quantitative coercivity constant. Figure~E.1 shows how flag signs turn marginal sums into graph differences:

\begin{center}
\begin{tikzpicture}[font=\sffamily\small,>=Stealth]
\filldraw[fill=aqua,draw=slate,thick] (0,0)--(3,1.8)--(3,-1.8)--cycle;
\filldraw[fill=sand,draw=slate,thick] (6,0)--(3,1.8)--(3,-1.8)--cycle;
\draw[ink,very thick] (3,-1.8)--(3,1.8);
\node[sea] at (1.95,0){$u_\tau=+4$};
\node[copper] at (4.05,0){$u_{\tau'}=-3$};
\node[above,ink] at (3,1.8){fixed pair};
\node[below,ink] at (3,-1.8){observed sum $4-3=1$};
\draw[->,slate,thick] (6.28,0)--(8.15,0) node[midway,above]{$u\mapsto y$};
\draw[sea,very thick] (9,0)--(13,0);
\node[vtx,minimum size=10mm,fill=aqua] at (9,0){$4$};
\node[vtx,minimum size=10mm,fill=sand] at (13,0){$3$};
\node[above,ink] at (11,.4){adjacent flags};
\node[below,ink] at (11,-.48){$(4-3)^2=1$};
\end{tikzpicture}
\end{center}
\plate{E.1\quad Twisting by orientation signs turns sums into differences}{Multiplying adjacent flag entries $u_\tau=+4$ and $u_{\tau'}=-3$ by their opposite orientation signs $\sigma_\tau=+1,\sigma_{\tau'}=-1$ produces $y_\tau=4,y_{\tau'}=3$, so the squared marginal sum $(u_\tau+u_{\tau'})^2$ becomes the squared graph difference $(y_\tau-y_{\tau'})^2=1$.}

\picturehead{The entire operator for this one edge}
In the twisted coordinates $y$, a single shared boundary segment applies the difference row $D=(1,-1)$, whose Gram matrix is the $2\times2$ edge Laplacian
\[
 D^tD=\begin{pmatrix}1&-1\\-1&1\end{pmatrix},
 \qquad D^tD\binom{1}{1}=\binom00,\qquad
 D^tD\binom{1}{-1}=2\binom{1}{-1}.
\]
Constant shifts on $y$ lie in the kernel, while the orthogonal mode carries eigenvalue $2$. Stacking one row per shared flag boundary across the entire subdivided surface sums these $2\times2$ blocks into the graph Laplacian of $\Gamma$, because every incident label pair occurs once among the three marginals.

\picturehead{Why removing flags helps}
With $N=4m$ total flags and mean $\bar y=N^{-1}\sum_\tau y_\tau$, the constant component $\bar y\mathbf1$ carries zero Dirichlet energy, leaving all energy in the mean-zero fluctuation $y-\bar y\mathbf1$ of squared norm
\[
 \|y-\bar y\mathbf1\|_2^2=\|y\|_2^2-N\bar y^2 .
\]
When $y$ vanishes on $4h$ erased flags, Cauchy--Schwarz bounds $(\sum_\tau y_\tau)^2\le(N-4h)\|y\|_2^2$, ensuring $\|y-\bar y\mathbf1\|_2^2\ge (h/m)\|y\|_2^2$; multiplying by the spectral gap $\gamma$ of $\Gamma$ immediately yields \eqref{hodgeineq} in Theorem~\ref{stability}.

\pan{\lead{Why the name Hodge?} Because $\sd K$ has no $3$-simplices, the top simplicial Hodge Laplacian reduces to $\partial_2^*\partial_2$, whose quadratic form $\|\partial_2 u\|_2^2$ equals the sum of squares of all three pairwise marginals; twisting by $\sigma$ identifies it isometrically with the scalar graph Laplacian on $\Gamma$.}
\turnto{hodge}{Return to the stability proof}

\clearpage
\phantomsection\pdfbookmark[2]{Which table has least norm?}{leastnormguide}
\picturehead{Which table has least norm?}\label{minpic}
Before any erasure, suppose a single pair measurement prescribes $u_1+u_2=1$. Every point along that affine line reproduces the observation; how do we single out one canonical representative without imposing sign constraints?
\begin{center}
\begin{tikzpicture}[font=\sffamily\small,>=Stealth]
\begin{scope}[scale=1.02]
\draw[->,slate] (-1.6,0)--(5.2,0) node[below]{$u_1$};
\draw[->,slate] (0,-3.6)--(0,2.4) node[left]{$u_2$};
\draw[very thick,sea](-1.25,2.25)--(4.5,-3.5);
\draw[very thick,copper] (0,0)--(.5,.5);
\draw[dashed,ink](0,0)--(4,-3);
\draw[ink,thin](.35,.35)--(.50,.2)--(.65,.35);
\node[dotv,fill=copper] at (.5,.5){};
\draw[slate] (.57,.57)--(1.05,1.35)--(1.5,1.35);
\node[right,copper] at (1.5,1.35){$(1/2,1/2)$};
\node[dotv,fill=sea] at (4,-3){};
\node[above right,sea] at (3.98,-3){$(4,-3)$};
\node[below left] at (0,0){$O$};
\node[ink,rotate=-45,above] at (2.43,-1.43){$u_1+u_2=1$};
\end{scope}
\begin{scope}[xshift=8.2cm]
\node[anchor=west,ink] at (0,1.73){\textbf{The same sum}};
\node[anchor=west] at (0,.97){$4+(-3)=1$};
\node[anchor=west] at (0,.31){$1/2+1/2=1$};
\node[anchor=west,ink] at (0,-.8){\textbf{Two squared lengths}};
\node[anchor=west] at (0,-1.6){$4^2+(-3)^2=25$};
\node[anchor=west] at (0,-2.27){$(1/2)^2+(1/2)^2=1/2$};
\end{scope}
\end{tikzpicture}
\end{center}
\plate{E.2\quad Orthogonal projection onto the observable subspace}{Dropping a perpendicular from the origin to $u_1+u_2=1$ selects $(1/2,1/2)$ by stripping away the null direction $(1,-1)$, which carries norm without altering the observed sum.}

\picturehead{From the picture to the entire graph}
On a coherently oriented connected surface with a flag system of size $N=4m$, the combined marginal operator $M$ has one-dimensional kernel spanned by $\sigma\in\{\pm1\}^N$, of squared norm $\langle\sigma,\sigma\rangle=N$. In Figure~E.2 ($N=2$, $\sigma=(1,-1)$), the invisible component of $u=(4,-3)$ is
\[
 \frac{\langle u,\sigma\rangle}{N}\sigma=\frac{4+3}{2}(1,-1)=(7/2,-7/2),
\]
and subtracting it leaves the minimum-norm point $(1/2,1/2)$. On the full flag complex, the exact same orthogonal projection defines $Cu=u-N^{-1}\langle u,\sigma\rangle\sigma$ in Corollary~\ref{canonical}, mapping the entire fibre $u+\mathbb R\sigma$ to its unique shortest real representative.

\pan{\lead{A restriction on this answer.} Orthogonal projection operates over $\mathbb R$: its shortest solution $(1/2,1/2)$ need not be integral, whereas among nonnegative integer pairs the norm is minimized equally by $(1,0)$ and $(0,1)$. Uniqueness of the minimum-norm real representative does not break the discrete symmetry between $\mathcal P_+$ and $\mathcal P_-$.}
\turnto{canonical}{Return to the sharp comparison}

\clearpage
\section{Which graph? A worked erasure on the tetrahedron}\label{picforest}
Indexing each face of the tetrahedron by the vertex it omits identifies the two faces incident to edge $01$—namely $012$ and $013$—with dual vertices $3$ and $2$. Duality therefore maps every edge $ij$ to its opposite edge $kl$, contrasting two three-edge selections below:

\begin{center}
\begin{tikzpicture}[font=\sffamily\small,line cap=round]
\foreach \x/\y/\i/\titletext in {0/0/1/Primal,7.6/0/2/Dual,0/-4.35/3/Primal,7.6/-4.35/4/Dual}{
\begin{scope}[xshift=\x cm,yshift=\y cm]
\coordinate (a) at (0,0);\coordinate (b) at (0,2.1);\coordinate (c) at (4.0,2.1);\coordinate (d) at (4.0,0);
\draw[slate!43,dashed] (a)--(b)--(c)--(d)--cycle (a)--(c) (b)--(d);
\ifcase\i\or
\draw[very thick,sea] (a)--(b)--(c)--(d);
\node[below,sea] at (2,-.4){path $0,1,2,3$};
\or
\draw[very thick,sea] (b)--(a)--(d)--(c);
\node[below,copper!0!sea] at (2,-.4){path $1,0,3,2$};
\or
\draw[very thick,sea] (a)--(b) (a)--(c) (a)--(d);
\node[below,sea] at (2,-.4){star at $0$};
\or
\draw[very thick,copper] (b)--(c)--(d)--cycle;
\node[below,copper] at (2,-.4){cycle $1,2,3,1$};
\fi
\foreach \pt/\lab in {a/0,b/1,c/2,d/3}{\node[vtx] at (\pt){\lab};}
\node[ink,above] at (2,2.32){\titletext};
\end{scope}}
\foreach \yy in {1.05,-3.3}{\draw[-{Stealth},slate] (4.71,\yy)--(6.89,\yy) node[midway,above]{$e\mapsto\bar e$};}
\end{tikzpicture}
\end{center}
\plate{F.1\quad Surviving solid edges versus erased dashed edges}{Crossing diagonals do not meet in the interior. In the top row, a spanning path dualizes to another spanning path; in the bottom row, a primal spanning star dualizes to a closed triangle isolating dual vertex $0$.}

\picturehead{Why the top row gives an integral diagonal}
Root the primal path $0\text{--}1\text{--}2\text{--}3$ at $0$: leaf $3$ meets only edge $23$, so reading coordinate $3$ isolates that boundary column up to sign, after which peeling $23$ and repeating triangularizes the $3\times3$ submatrix with $\pm1$ diagonal entries. Because the dual graph is also a tree, leaf-peeling supplies an integral left inverse on the face axis as well, and since the middle axis already indexes edges separately, integer maps extract $\dd_3$.

\picturehead{Why the bottom row loses a diagonal entry}
When the three erased edges form the perimeter $12,23,13$, the surviving primal star at $0$ dualizes to the closed cycle $1\text{--}2\text{--}3\text{--}1$, whose three dual incidence columns sum to zero (after cyclic orientation). The face flattening therefore drops to rank $2$, preventing any subsequent linear map from extracting $\dd_3$.

\turnto{sharp}{Return to the sharp erasure theorem}

\clearpage
\section{Why the second tensor power costs 30}\label{piclocal}
Recall from Figure~3 that the three path multipliers on $W$ are $6,10,15$: locally, $p=2$ inverts $15$, $p=3$ inverts $10$, $p=5$ inverts $6$, and every prime $p\ge7$ inverts all three, whereas no single path produces $\dd_3$ over $\Z$. In $W^{\bo2}$, however, we need not repeat the same path blindly in both copies:

\picturehead{Make a second choice after seeing the first edge}
\begin{center}
\begin{tikzpicture}[font=\sffamily\small,>=Stealth,box/.style={draw=sea,rounded corners=3pt,fill=aqua,minimum width=2.3cm,minimum height=7mm}]
\node[ink] at (0,2.38){First edge};
\node[ink] at (5.0,2.38){Second path};
\node[ink] at (10.68,2.38){Three products};
\foreach \y/\edge/\weight/\pathword/\res in
{1.48/01/2/{0,2,1,3}/{6,\ 10,\ 6},0/12/5/{0,1,3,2}/{10,\ 15,\ 10},-1.48/23/2/{0,2,1,3}/{6,\ 10,\ 6}}{
\node[box] (a) at (0,\y){$\edge$};
\node[box,minimum width=3.1cm] (b) at (5,\y){$\pathword$};
\node[box,draw=copper,fill=sand,minimum width=3.35cm] (c) at (10.68,\y){$\res$};
\draw[->,slate] (a)--node[above]{weight $\weight$}(b);
\draw[->,slate] (b)--node[above]{multiply}(c);}
\end{tikzpicture}
\end{center}
\plate{G.1\quad Adaptive path selection across nine coordinates}{Fixing the $(2,5,2)$ path $0\text{--}1\text{--}2\text{--}3$ in the first copy decouples three $3$-blocks, allowing each block to pick a complementary two-prime path in the second copy; scaling weights $6,10,15$ by $5,3,2$ respectively brings all nine entries to $30$, saving a factor of $6/5$ over $6^2=36$.}

\picturehead{Why 30 cannot be reduced}
Writing $(x,y,z)=(v_2(a),v_3(a),v_5(a))$, Theorem~\ref{full} at $n=2$ requires $x+y\ge2$, $x+z\ge2$, and $y+z\ge2$. If $x,y,z\ge1$, then $2\cdot3\cdot5=30$ divides $a$; if instead one valuation vanishes, the remaining two must each be at least $2$, forcing $|a|\ge 2^2\cdot3^2=36>30$. Thus $\mu_2=30$ is strictly minimal.

\picturehead{An integer test used by the formal proof}
The following integer calculation avoids division in Lean. For an oriented edge $e$ with primal endpoints $a,b$ and dual endpoints $c,d$, sum the entries in the rectangle $\{a,d\}\times\{a,c\}$. This gives $1$ on $(e_a-e_b)(e_c-e_d)^t$. Of the other edges only $\bar e$ can contribute. Since $w_e=w_{\bar e}$, products of these rectangle functionals recover the divisibility in \eqref{forced} over $\Z$.

\pan{\lead{Two questions, two answers.} Retaining all nine diagonal entries in $W^{\bo2}$ requires a least positive multiplier of $30$, whereas insisting on unit multiplier $a=1$ lowers the maximum attainable diagonal size to eight—constructed explicitly in Appendix~\ref{square8}.}
\turnto{full}{Return to the all-powers criterion}

\clearpage
\section{What is lost at the boundary of a patch?}\label{picpatch}
After two barycentric steps the same triangle has $36$ small triangles and $12$ boundary segments. The counts grow as $6^n$ and $3\cdot2^n$. The area and perimeter of the original triangle stay fixed.

\begin{center}
\begin{tikzpicture}[font=\sffamily\small,line join=round]
\foreach \offset/\lev/\lab in {0/0/{1 triangle},5.55/1/{6 triangles},11.10/2/{36 triangles}}{
\begin{scope}[xshift=\offset cm]
\coordinate (a) at (0,0);\coordinate (b) at (4.16,0);\coordinate (c) at (2.08,3.55);
\coordinate (p) at ($(a)!.5!(b)$);\coordinate (q) at ($(b)!.5!(c)$);\coordinate (r) at ($(c)!.5!(a)$);
\coordinate (o) at (barycentric cs:a=1,b=1,c=1);
\fill[aqua] (a)--(b)--(c)--cycle;
\ifnum\lev>0
\foreach \u/\v in {a/p,p/b,b/q,q/c,c/r,r/a}{
\ifnum\lev>1
\coordinate (z) at (barycentric cs:\u=1,\v=1,o=1);
\foreach \i/\j in {\u/\v,\v/o,o/\u}{
\draw[slate!90,line width=.35pt] (z)--(\i) (z)--($(\i)!.5!(\j)$);}
\fi
\draw[sea,semithick] (o)--(\u);}
\fi
\draw[copper,thick] (a)--(b)--(c)--cycle;
\foreach \u/\v in {a/b,b/c,c/a}{
\fill[copper] (\u) circle(1.7pt);
\ifnum\lev>0\fill[copper] ($(\u)!.5!(\v)$) circle(1.7pt);\fi
\ifnum\lev>1
\fill[copper] ($(\u)!.25!(\v)$) circle(1.7pt);
\fill[copper] ($(\u)!.75!(\v)$) circle(1.7pt);\fi}
\node[ink] at (2.08,-.54){\lab};
\end{scope}}
\end{tikzpicture}
\end{center}
\plate{H.1\quad Three subdivision stages of a triangular patch}{Projecting away the copper perimeter vertices severs every shared seam between adjacent patches while leaving all strictly interior vertices and all $6^n$ small faces block-disjoint.}

\picturehead{Count the incidences, not just the vertices}
At $n=1$, each of the six perimeter vertices meets two small triangles, giving $S_1=12$ boundary vertex-face incidences. Passing from $n$ to $n+1$ doubles the incidences at existing perimeter vertices and introduces $3\cdot2^n$ new edge midpoints meeting two child triangles each, yielding $S_{n+1}=2S_n+6\cdot2^n$, e.g.\ $S_2=2\cdot12+12=36$:

\begin{center}
\small\begin{tabular}{@{}rrrrr@{}}
\toprule
Step $n$&Triangles&Boundary vertices&Incidences $S_n$&$S_n/6^n$\\
\midrule
0&1&3&3&$3$\\
1&6&6&12&$2$\\
2&36&12&36&$1$\\
3&216&24&96&$4/9$\\
4&1296&48&240&$5/27$\\
\bottomrule
\end{tabular}
\end{center}
The sum of the boundary vertex degrees counts each perimeter edge twice. Subtracting these repetitions leaves at most $S_n$ distinct edges meeting the boundary. Charging one unit for each bounds the loss per face by $S_n/6^n=3(n+1)/3^n$.

\picturehead{Why the limit is common}
Projecting away the perimeter vertices leaves $f$ disjoint interior blocks, worth $f a_n^\circ$ by additivity. The full value lies between $f a_n^\circ$ and $f a_n$. Gluing six copies inside a triangle gives $a_{n+1}\le6a_n$, so $a_n/6^n$ decreases to its infimum. The gap between the two normalized bounds is at most $S_n/6^n$. Thus the limit $\alpha_\Phi$ is the same for every $K$.

\pan{At the integer level, $Q_n=\tfrac12 f6^n+\chi-1$ retains $\chi$ at every depth $n$; dividing by $f6^n$ shrinks $(\chi-1)/(f6^n)$ to zero, explaining how universal asymptotic density coexists with exact finite-depth topological memory.}
\turnto{density}{Return to the density theorem}

\clearpage
\subsection{Which of the six triangles contains a point?}\label{coordinates}
Placing nonnegative weights $x_i,x_j,x_k$ of sum $1$ at the corners of a triangle $[i,j,k]$ locates a unique centre of mass $P$, whose \emph{barycentric coordinates} are $(x_i,x_j,x_k)$. Locating $P$ among the six child triangles of $\sd[i,j,k]$ requires a single operation—sorting the three weights:

\begin{center}
\begin{tikzpicture}[font=\small]
\foreach \shift/\mode in {0/0,7.8/1}{
\begin{scope}[xshift=\shift cm]
\coordinate (i) at (0,0);\coordinate (j) at (5,0);\coordinate (k) at (2.5,4);
\coordinate (m) at (2.5,0);\coordinate (g) at (2.5,1.33333);
\coordinate (p) at (1.75,.4);
\ifnum\mode=0
\fill[aqua] (i)--(j)--(k)--cycle;
\fill[sea!35] (i)--(m)--(g)--cycle;
\draw[ink,thick] (i)--(j)--(k)--cycle;
\foreach \a/\b in {i/j,j/k,k/i}{\draw[slate] (g)--(\a) (g)--($(\a)!.5!(\b)$);}
\draw[sea,very thick] (i)--(m)--(g)--cycle;
\node[above] at (k) {$k$};\node[below] at (j) {$j$};
\node[right,fill=aqua,inner sep=1pt] at (2.7,1.55) {$G$};
\node[below] at (m) {$M$};
\node[below] at (i) {$i$};
\fill[copper] (p) circle(2.6pt);
\node[left,copper] at (1.68,.37) {$P$};
\node[ink] at (2.5,-1) {Sort the three old weights};
\else
\begin{scope}[scale=2,yshift=3mm]
\fill[aqua] (i)--(m)--(g)--cycle;
\draw[sea,very thick] (i)--(m)--(g)--cycle;
\draw[densely dashed,slate] (i)--(p)--(m) (g)--(p);
\foreach \a in {i,m,g}{\fill[ink] (\a) circle(1.25pt);}
\node[below] at (i) {$i\ (0.3)$};
\node[below] at (m) {$M\ (0.4)$};
\node[above] at (g) {$G\ (0.3)$};
\fill[copper] (p) circle(1.45pt);
\node[above left,copper,inner sep=2pt] at (p) {$P$};
\end{scope}
\node[ink] at (2.5,-1) {Read the three new weights};
\fi
\end{scope}}
\end{tikzpicture}
\end{center}
\plate{H.2\quad Barycentric coordinate transition}{The shaded child $[i,M,G]$ on the left is magnified on the right, where $M$ is the midpoint of $ij$ and $G$ is the face barycentre; $P$ itself stays fixed.}

\picturehead{Why sorting works}
Whenever $x_i\ge x_j\ge x_k$, transferring mass $x_k$ from each of the three corners concentrates $3x_k$ at the barycentre $G=\tfrac13(i+j+k)$; transferring $x_j-x_k$ from each of $i$ and $j$ places $2(x_j-x_k)$ at the midpoint $M=\tfrac12(i+j)$ and leaves $x_i-x_j$ at $i$. Thus $P$ lies in $[i,M,G]$ with nonnegative child coordinates
\[
  (x_i-x_j,\ 2(x_j-x_k),\ 3x_k)
\]
summing to $1$. Ties between old weights set the corresponding child coordinate to zero, placing $P$ consistently along the shared seam between adjacent children, whereas strict inequalities $x_i>x_j>x_k>0$ place $P$ inside a unique open child simplex.

\pan{\lead{Try one step.} Starting at $(0.6,0.3,0.1)$ yields child weights $(0.3,0.4,0.3)$ in $[i,M,G]$; at the next step, the tie between the first and third weights places $P$ right along a median cut, where either tie-break describes the exact same geometric point.}

\picturehead{Repeat the calculation}
After $n$ steps each of the $6^n$ triangles has $6^{-n}$ times the original area. If the spread of every Cartesian coordinate is at most $D$, the differences from corner to barycentre, corner to midpoint and midpoint to barycentre are at most $2D/3$, $D/2$ and $D/3$, respectively. Iteration bounds the $\ell_\infty$-diameter of each child at depth $n$ by $(2/3)^nD$.
\turnto{topcycles}{Return to the signs of the small triangles}

\clearpage
\subsection{The same leading term on the same sphere}\label{densitypicture}
After $n$ subdivisions of the four-face tetrahedron, there are $N=4\cdot6^n$ small faces and the vertex, edge, and face flattenings of $\T(K_n)$ have ranks
\[
  r_{V,n}=N/2+1,\qquad r_{E,n}=3N/2-1,\qquad r_{F,n}=N-1 .
\]
Averaging the first two gives $N$, whereas the third equals $N-1$ at every scale $n$ because the single global $2$-cycle of the original tetrahedron lifts intact through every subdivision.

\begin{center}
\begin{tikzpicture}[x=8cm,y=2.05cm,font=\small]
\fill[aqua] (.5,1)--(1,-1)--(1.5,-1)--cycle;
\draw[slate!45,dashed] (.5,1)--(.5,-1.25) (1.5,0)--(1.5,-1.25);
\draw[ink,->] (.4,-1.24)--(1.64,-1.24) node[right] {$a$};
\draw[ink,->] (.4,-1.24)--(.4,1.35) node[above] {$c$};
\foreach \x/\lab in {.5/{1/2},1/{1},1.5/{3/2}}{
  \draw[ink] (\x,-1.24)--(\x,-1.30) node[below] {$\lab$};}
\foreach \y in {-1,0,1}{
 \draw[slate!45,dashed] (.4,\y)--(1.55,\y);
 \node[left,ink] at (.4,\y) {$\y$};}
\draw[sea,very thick] (.5,1)--(1,-1)--(1.5,-1)--cycle;
\draw[copper,line width=2pt] (1,0)--(1,-1);
\foreach \y in {0,-1}{\fill[copper] (1,\y) circle(2.5pt);}
\node[above right,ink] at (1,0) {$\tfrac12(r_V+r_E)$};
\node[left,ink] at (.97,-1) {$r_F$};
\node[above,sea] at (.55,1.02) {$r_V$};
\node[above right,sea] at (1.49,-1) {$r_E$};
\node[right,copper] at (1.025,-.55) {$a=1$};
\end{tikzpicture}
\end{center}
\plate{H.3\quad Vertical slices of the $(a,c)$-triangle}{Writing $\Phi(\T(K_n))=aN+c$ maps the three flattening ranks to the corners $(1/2,1)$, $(3/2,-1)$, and $(1,-1)$, so convex combinations fill the shaded triangle; the vertical segment at $a=1$ spans all constant offsets $c\in[-1,0]$.}

\picturehead{Read down the middle of the picture}
Taking the midpoint functional $\tfrac14(r_V+r_E+2r_F)$ yields $N-\tfrac12$—distinct from both $N$ and $N-1$ at every finite depth, yet sharing the normalized limit $1$:
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Functional & $N=4$ & $N=24$ & $N=144$ & Limit after division\\
\midrule
$(r_V+r_E)/2$ & $4$ & $24$ & $144$ & $1$\\
$(r_V+r_E+2r_F)/4$ & $3.5$ & $23.5$ & $143.5$ & $1$\\
$r_F$ & $3$ & $23$ & $143$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

\pan{\lead{What the picture tests.} Convex combinations of flattening ranks satisfy the basic laws, but none can satisfy matrix normalization across all three axis permutations: a rank-$8$ identity matrix tensored with a single vector has flattening ranks $(8,8,1)$ in some order, so summing any fixed convex combination over the three axis placements gives $8+8+1=17$, whereas matrix normalization requires $8^{2/3}+8^{2/3}+8^{2/3}=12$.}
\turnto{range}{Return to the interval of corrections}

\clearpage
\section{What the Lean theorems check}\label{leanaudit}
\subsection{How to read one of the proofs}\label{readlean}
In Appendix~\ref{piclocal} the paths specify maps extracting $30\dd_9$ from $W^{\bo2}$. How do we know that no other three integer matrices give $29\dd_9$, $24\dd_9$, or $\dd_9$?

\picturehead{Start with the quantifiers}
The predicate \code{Blocks.Has} asks whether \emph{there exist} three integer matrices $X,Y,Z$ with $d$ rows. Their columns are indexed by length-$n$ words in vertices, edges and faces. The same three matrices must satisfy, for \emph{every} output triple $1\le i,j,k\le d$,
\[
 \sum_{\mathbf u,\mathbf e,\mathbf f}
 X_{i,\mathbf u}Y_{j,\mathbf e}Z_{k,\mathbf f}
 \prod_{\nu=1}^n W_{u_\nu e_\nu f_\nu}
 =a\,{\bf 1}_{i=j=k},
\]
enforcing vanishing off the diagonal as well as equality along it. Searching the proof index for \code{FullDiagonal.full_iff} shows this exact statement at $d=3^n$ on the left and \code{Powers.Capacity}—the three valuation inequalities \eqref{capacities}—on the right, for every nonzero integer $a$.

\picturehead{Follow the implication that excludes smaller answers}
\defterm{Pull a slice back}{At full size the outer maps are isomorphisms on $(L^{\otimes n})\otimes\Q$. In \code{FullSlices}, the expansion in \code{expand} and the factorization in \code{preimage} recover a rank-one slice. The inversion is the step that fails at size eight for $n=2$.}
\defterm{Find its support}{In \code{WordRigidity.rigid}, zero-diagonal and zero-line-sum constraints force the row and column supports of any pulled-back rank-one slice to split $\{0,1,2,3\}$ into complementary two-letter pairs at every word position, locking signs across the resulting hypercube.}
\defterm{Read off the divisors}{Finally, \code{WordDivisor.divisor} and \code{Necessity.avoiding} extract the edge-word weight divisor and exhibit a basis word avoiding each chosen prime weight, from which \code{WordDivisor.pair_bound} deduces \eqref{capacities}—immediately ruling out $a=24$, where $v_3(24)+v_5(24)=1+0<2$.}

\picturehead{Now go in the opposite direction}
The construction \code{Blocks.full_sufficiency} supplies the adaptive maps. In \code{FullDiagonal}, \code{even_min} and \code{odd_min} prove attainment and minimality, in particular $\mu_2=30$. For a unit diagonal, \code{SquareWitness.square_exact} combines the verified eight-entry restriction with the obstruction at full size. The six-cycle in Appendix~\ref{square8} explains how we found the matrices.

\medskip
\begin{center}\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
$a$ & $(x,y,z)$ & $(x+y,x+z,y+z)$ & smallest sum & full size at $n=2$\\
\midrule
$1$ & $(0,0,0)$ & $(0,0,0)$ & 0 & no\\
$24$ & $(3,1,0)$ & $(4,3,1)$ & 1 & no\\
$30$ & $(1,1,1)$ & $(2,2,2)$ & 2 & yes\\
$36$ & $(2,2,0)$ & $(4,2,2)$ & 2 & yes\\
\bottomrule
\end{tabular}\end{center}
\plate{Reading the valuation table}{Every nonzero candidate integer $a$ is decided by its $(2,3,5)$-valuations, and minimizing $2^x 3^y 5^z$ over all triples satisfying $\min(x+y,x+z,y+z)\ge2$ proves $30$ minimal.}
\turnto{full}{Full diagonals in all powers}

\clearpage
\subsection{The 25 results and their Lean proofs}\label{proofregister}
Each number links to the printed statement. The last column gives a Lean declaration to start with. For results with several parts, the full list is in \code{ResultIndex.json}. After \code{import Article}, the command \textcolor{sea}{\texttt{\#check}} followed by a declaration name prints its type.

\smallskip
\begingroup\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.29}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rll@{}}
\toprule
\textbf{No.} & \textbf{What to look for} & \textbf{Lean declaration}\\
\midrule
\ref{marginaliso} & The margin kernel as $H_2$ & \texttt{\detokenize{Pairwise.margins_homology}}\\
\ref{anchor} & Anchor coordinates & \texttt{\detokenize{Anchor.extend_rank_subrank}}\\
\ref{arith} & Real interval endpoints & \texttt{\detokenize{Realization.realization_real}}\\
\ref{indist} & Signed counts & \texttt{\detokenize{Anchor.signed_probe_equivalence_real}}\\
\ref{support} & Support and multiplicity & \texttt{\detokenize{LinkSupport.exact_support}}\\
\ref{minmax} & Common independence & \texttt{\detokenize{Intersection.slice_rank_eq}}\\
\ref{sharp} & Erasure threshold & \texttt{\detokenize{SurfaceModel.Surface.erasure}}\\
\ref{reconstruct} & Reconstruction & \texttt{\detokenize{SurfaceModel.Surface.article_reconstruction}}\\
\ref{stability} & Stability after erasure & \texttt{\detokenize{SurfaceModel.Surface.erased_stability}}\\
\ref{canonical} & Sharp projection & \texttt{\detokenize{SurfaceModel.Surface.sharp_projection}}\\
\ref{content} & Two torsion orders & \texttt{\detokenize{SimplicialChains.paired_content}}\\
\ref{local} & Local scalar profile & \texttt{\detokenize{SurfaceModel.Surface.surface_scalar_profile}}\\
\ref{directions} & Rank-one directions & \texttt{\detokenize{PathCriterion.rank_one_span}}\\
\ref{path} & Integral path criterion & \texttt{\detokenize{PathCriterion.one_criterion}}\\
\ref{gap} & Local and integral maxima & \texttt{\detokenize{Synthesis.local_integral_subrank}}\\
\ref{full} & Every full diagonal & \texttt{\detokenize{FullDiagonal.full_iff}}\\
\ref{powers} & The root limit & \texttt{\detokenize{IntegralSubrank.asymptotic}}\\
\ref{anchoredW} & The weighted cycle & \texttt{\detokenize{Anchor.EW_presented_real}}\\
\ref{squareexact} & The square and higher powers & \texttt{\detokenize{SquareWitness.article_bounds}}\\
\ref{replicate} & Repeating the labels & \texttt{\detokenize{Cplx.MatrixUnits.replication}}\\
\ref{density} & Surface-independent limit & \texttt{\detokenize{Cplx.subdivision}}\\
\ref{topcycles} & Three flattenings & \texttt{\detokenize{Bary.article_flattenings}}\\
\ref{uniform} & Uniform error & \texttt{\detokenize{Cplx.uniform_rate}}\\
\ref{range} & Constant terms & \texttt{\detokenize{Cplx.second_terms}}\\
\ref{squareconstruction} & The eight explicit rows & \texttt{\detokenize{SquareWitness.paper_L1}}\\
\bottomrule
\end{tabular*}\endgroup

\picturehead{How to repeat the verification}
In a fresh copy of the project, run \code{lake update}, \code{lake exe cache get} and \code{lake build}. We compiled all $201$ Lean files from source in an empty build directory, using the cache for the pinned external libraries. The default targets include the mathematical proofs, seven audits and two independent single-file checks.

\code{AuditResults.lean} checks $122$ distinct declarations, including $12$ for the cone following Theorem~\ref{content}. The example is separate from the $25$ numbered statements. \code{AuditArticle.lean} and \code{UpstreamAudit.lean} check the project and the adapted surface classification. The only permitted axiom dependencies are \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

\pan{\small\lead{What has been proved?} Lean checks each proof against its formal type. To compare it with the printed theorem, read the hypotheses and the definitions in that type. The questions in \S\ref{questions} remain open.}
\clearpage
\subsection{From the table to the surface}
\defterm{Theorem~\ref{marginaliso}}{In \code{Pairwise}, \code{incidence} verifies the boundary signs \eqref{boundary}, \code{margins_homology} establishes the canonical isomorphism with $H_2$, and \code{fixed_fibre} proves the nonnegativity criterion for fixed $V$.}

\defterm{Proposition~\ref{anchor}}{The inverse laws are \code{Anchor.active_extend} and \code{Anchor.extend_active}. The test for forbidden cells is \code{Anchor.forbidden}. The lemma \code{Anchor.both} gives restrictions in both directions. The proofs of \code{extend_sizes} and \code{extend_rank_subrank} transfer the sizes and both extrema.}
\defterm{Theorem~\ref{arith} and Corollary~\ref{indist}}{The proof of \code{PrimesInIntervals.primeAP} uses the arithmetic progression result of \cite{mathlibap}. It supplies the asymptotic for the normalized Chebyshev sum. The interval argument then supplies enough primes. In \code{Realization.realization_real}, the integer cutoff $D$ is chosen first, then the probes and finally a real threshold $X_0$. The conclusion holds for every real $X\ge X_0$. The signed statement is \code{Anchor.signed_probe_equivalence_real}.}
\defterm{Theorem~\ref{support}}{\code{LinkSupport.exact_support} combines the cycle parameterization of \code{Cycles} with the greedy interval bounds of \code{Branches} to characterize joint $(r,s)$-feasibility from an observed table.}
\defterm{Lemma~\ref{minmax}}{\code{Intersection.Rank.minmax} formalizes finite matroid intersection, while \code{SliceEquiv} equates slice rank and subrank on slice-diagonal tensors via common independent column sets.}
\defterm{Theorem~\ref{sharp}}{\code{SurfaceModel} axiomatizes primal and dual graphs sharing edge labels with triangular face walks, connected dual adjacency, and full vertex coverage; binary vertex-colouring equations drive the dual-cycle count in \code{FlagGraph} to prove \code{SurfaceModel.Surface.erasure}, while \code{TetraErasure} decides all $64$ edge subsets on the tetrahedron directly.}
\defterm{Theorem~\ref{reconstruct}}{What justifies replacing homology by the kernel of a matrix? In the namespace \code{SurfaceModel.Surface}, \code{edgeIndex} and \code{triangleIndex} identify the original labels with simplices. There is no $3$-simplex. Thus the incoming boundary has zero image. The map \code{secondHomologyEquivCycles} sends a class to its unique cycle, and \code{face_rank_secondHomology} gives $r_F=f-\dim_k H_2(K;k)$. The theorem \code{article_reconstruction} joins this calculation to the rank and subrank over $\Z$ and over a field, to slice rank and to Euler's formula. Its last clause uses connected vertex links on both surfaces and the rational face rank to obtain a homeomorphism.}
\defterm{Theorem~\ref{stability}}{The kernel argument gives the real line through the two sign tables. The lemma \code{two_tables} identifies the nonnegative integral possibilities. With coherent orientations, \code{erased_unique}, \code{erased_stability} and \code{erased_distance} give recovery and its error bound. The rank formula for every nonempty loss is \code{rank_after_nonempty_loss}.}

\defterm{Corollary~\ref{canonical}}{The lemmas \code{least_flag} and \code{sharp_projection} prove minimum norm and attainment of the sharp constant on the flag space.}

\pan{\small\lead{A sign worth checking.} In the torus computation the stored incidence vector puts $+1$ at the first endpoint, and the face traversal is reversed relative to the drawing. Both signs change. Their product, the coefficient read by the three probes, stays the same.}
\turnto{pichodge}{A reader's first Hodge calculation}

\clearpage
\subsection{From integral chains to limits}
\defterm{Theorem~\ref{content}}{In \code{SimplicialChains} the finite ordered complex determines the alternating boundary maps by vertex deletion. The proofs of \code{square_zero}, \code{paired_content} and \code{paired_prime} use the actual subcomplex $K_I$ and the relative chains modulo $K_{E\setminus I}$. The index $n$ in these declarations corresponds to $i-1$ here.}

\picturehead{Which space has the torsion?}
The cone itself is contractible. If we keep its entire $1$-skeleton and just the ten base triangles, we obtain a different space. The six edges to the apex add five free generators to the first homology of the projective plane. The element of order two survives.

In \code{ConeExample.Simplicial}, the complex $K$ has $7$ vertices, $21$ edges, $25$ triangles and $10$ tetrahedra. The proof of \code{boundary_blocks} computes all three signed matrices from these simplices. The maps in \code{absoluteEquiv} and \code{relative_trivial} identify the groups for the selected triangles and the relative pair. Thus the two torsion orders are $2$ and $1$. The declarations \code{contents} and \code{paired_torsion} give $D_{10}=2$ and $D_9=1$ and identify the product in \eqref{contentform}. The proof of \code{simplicial_subrank} tests whether $2$ is a unit in the coefficient ring.
\defterm{Theorem~\ref{local}}{We first work with compatible residues. In the namespace \code{IncidenceMinors}, the theorem \code{scalar_profile} gives the maximum for these systems and for finite quotients. The map \code{AdicPrice.integers} identifies the compatible systems with the $p$-adic integers. The theorem \code{scalar_profile_padic} transfers the maximum across this isomorphism.}
\defterm{Lemma~\ref{directions} through Theorem~\ref{squareexact}}{The path criterion uses ordinary labels. The power theorems use words. Even for a single copy we need to pass from $v$ to the one-letter word $(v)$ and back. In \code{Synthesis}, \code{one_letter_scalar} and \code{one_letter_diagonal} transport witnesses both ways. Thus \code{local_integral_subrank} proves in the original coordinates the divisibility test and all three maxima of Corollary~\ref{gap}, including every prime $p$ and every modulus $N\ge2$.}
The proof of \code{Synthesis.table_to_topology} joins cycle completion, prime realization and the power bounds. The version for real endpoints is \code{Anchor.EW_presented_real}. In \code{SquareWitness}, \code{paper_L1} verifies the rows, the eighteen nonzero middle coefficients and the $512$ output entries. The theorem \code{article_bounds} transfers the construction to higher powers.
\defterm{The finite place}{In \code{AdicPrice}, the lemma \code{contractive_iff} equates $\ell_\infty$-contractions over $\Q_p$ with $\Z_p$-integral matrices, \code{arbitrary_scalar} proves \eqref{allscalars}, and \code{optimal_price} maximizes over all nonzero $p$-adic scalar diagonals for $\tau\ge0$.}

\pan{\small\lead{What is local here?} At a given prime one may choose the path after seeing the prime. Over $\Z$ the same three maps have to work at once. The proof keeps these two orders of quantification separate.}
\turnto{readlean}{Return to the worked example}

\clearpage
\subsection{Following a surface through all subdivisions}
\picturehead{Which facts have to be supplied?}
The input is a closed triangulation and a functional satisfying the laws specified for each statement in \S\ref{spectral}. The construction produces every subdivision, its incidence data and the estimates for the seams.

\defterm{Repeated measurements}{The shared-anchor bound is \code{Cplx.MatrixUnits.replication}. The limit accounting for the occupied labels and the total multiplicity is \code{Cplx.Tagging.joint_limit}.}

\defterm{The geometric models}{Two representations of $\sd^n K$ are linked: in \code{TriangleGeometry}, six-letter words index affine barycentric charts (\code{covers}, \code{common_face}, \code{disjoint_interiors}, \code{equal_area}, \code{mesh_points}), connected to flag arrays by \code{geometric_table}; in \code{SurfaceCharts}, \code{Bary.stage} builds the abstract simplicial complex $K_n$, and \code{Represents.stage_table} identifies its flag tensor with the iterated algebraic construction.}

\defterm{The points}{The realization $|K|\subset\mathbb R^V$ consists of barycentric weight vectors supported on a face. In \code{Bary.Geometry.surfaceHomeomorph}, two refined triangle records are identified precisely when they give the same old vertex weights. The quotient maps homeomorphically to $|K|$. The combined result \code{Bary.surface_subdivision} includes the $(2/3)^n$ mesh bound.}

\defterm{The signs}{In Corollary~\ref{topcycles} we take the head minus the tail. With the face traversal held fixed this reverses the sign of the incidence convention used by the underlying model. The proof of \code{PaperOrientation.step_apply} gives exactly $A_{ve}B_{Fe}z_F$. After $n$ steps \code{PaperOrientation.tower_eq} gives the factor $(-1)^n$ relative to \code{Bary.stageCycleEquiv}. The lemma \code{Bary.article_flattenings} computes the three ranks from the original cycle space.}

\defterm{The cut}{Projecting away the boundary vertices separates the patches. The maps are in \code{Bary.whole} and \code{Bary.disk_nested}. The bound \code{touched_card} counts distinct edge slices lost, using the incidence sum $S_n$ as an upper bound. With matrix normalization, \code{matrix_loss} and \code{cost_step_paired} group the losses by vertex.}

\defterm{The limit}{The real estimates pass to complex tensor functionals by \code{Cplx.Spectral.pullback}. In \code{Cplx}, the declarations \code{subdivision}, \code{simultaneous} and \code{uniform_rate} give the common limit and the two error bounds. The proofs of \code{density_range} and \code{second_terms} give Theorem~\ref{range}. The explicit formula is \code{Cplx.Flat.family_exact}. The obstruction to matrix normalization for these weighted ranks is \code{Cplx.Flat.weighted_obstruction}.}

\pan{\small\lead{Where the surface hypothesis enters.} The vertex links are connected. This identifies the vertex colourings used to compute $\chi$ and makes all the records at one vertex equivalent under the gluings. Appendix~\ref{classification} explains both steps and the use of the normal forms of \cite{sflean}.}

\turnto{classification}{From ranks to a homeomorphism}

\clearpage
\section{From the three ranks to a homeomorphism}\label{classification}

Suppose two closed connected triangulated surfaces share the same subrank $Q$, rank $R$, and rational face-flattening rank $r_F$. By Theorem~\ref{reconstruct}, they share $f=\tfrac23(R+1)$, Euler characteristic $\chi=\tfrac13(3Q-R+2)$, and orientability (detected by whether $r_F=f-1$ or $f$). How do we pass rigorously from those matching integers to an explicit homeomorphism between their geometric realizations?

We bridge our simplicial complexes to the Lean surface-classification library of the SF Lean meetup \cite{sflean}, which reduces connected polygonal boundary presentations to canonical normal forms while transporting homeomorphisms across every cut-and-paste step.

\picturehead{Where have the vertices gone?}
Traversing each triangle's perimeter cyclically records a three-letter word in directed edges, writing $a$ along an edge's chosen arrow and $\bar a$ against it. Collecting these $f$ cyclic words forms a polygonal presentation $P$ in which every edge symbol occurs twice and face-to-face adjacency is connected—even though explicit vertex labels have disappeared.

To recover the vertex count purely from $P$, assign a binary bit $c(d)\in\{0,1\}$ to the tail of each directed half-edge $d$ (so $c(\bar d)$ sits at its head) subject to the corner-continuity rule
\[
  c(\bar d)=c(d')\qquad\text{whenever $d'$ immediately follows $d$ in a cyclic face word.}
\]
Stepping across the edges incident to any vertex $v$ walks around its link; because every vertex link in $K$ is a single connected cycle, corner continuity forces a single constant bit around $v$, while distinct vertices remain unconstrained. Thus the space $\mathcal C(P)$ of valid half-edge colourings has cardinality $2^v$, recovering the Euler characteristic combinatorially from $m(P)$ edge symbols and $f(P)$ words:
\[
  \chi_{\mathrm w}(P)=\log_2|\mathcal C(P)|-m(P)+f(P)=\chi(K).
\]

\begin{center}
\begin{tikzpicture}[font=\sffamily\small]
\node[ink] at (2.5,1.58) {P1\quad Split an edge};
\draw[sea,very thick] (0,0)--(5,0);
\node[vtx] at (0,0) {$0$};
\node[vtx] at (5,0) {$1$};
\node[vtx,draw=copper,fill=sand] at (2.5,0) {$b$};
\node[copper] at (2.5,-.82) {$b=0$ or $b=1$};
\node[ink] at (10.3,1.58) {P2\quad Cut a face};
\filldraw[fill=aqua,draw=sea,very thick] (8.3,-.88) rectangle (12.3,.88);
\draw[copper,very thick,dashed] (8.3,-.88)--(12.3,.88);
\foreach \x/\y/\b in {8.3/-.88/0,8.3/.88/0,12.3/-.88/1,12.3/.88/1}
  \node[vtx] at (\x,\y) {$\b$};
\end{tikzpicture}
\end{center}
\plate{J.1\quad Tracking vertex bits across elementary moves}{Holding existing corner bits fixed, subdividing an edge (P1) introduces one free midpoint bit $b\in\{0,1\}$ shared by both occurrences, whereas cutting a polygon along a diagonal (P2) connects two pre-existing corners and adds no free bit.}

\picturehead{When even the ranks differ}
Remarkably, we can identify the same underlying manifold even when two measurements are taken at different subdivision depths and over different odd-characteristic fields—for example, measuring the tetrahedron over $\F_3$ versus its first barycentric subdivision over $\F_5$:
\begin{center}
\begin{tabular}{@{}lrrrrcc@{}}
\toprule
Triangulation & $Q$ & $R$ & Face rank $d$ & $f$ & $3Q-R$ & $d+1=f$\\
\midrule
Four original faces & $3$ & $5$ & $3$ & $4$ & $4$ & yes\\
Twenty-four small faces & $13$ & $35$ & $23$ & $24$ & $4$ & yes\\
\bottomrule
\end{tabular}
\end{center}
Although all three raw ranks jump, both rows yield $\chi=(4+2)/3=2$ and pass the orientability test $d+1=f$, identifying $S^2$: Euler's formula keeps $3Q-R$ invariant under subdivision, and Corollary~\ref{topcycles} preserves the top cycle test across any fields of characteristic $\ne2$. In Lean, \code{Atlas.compare_at_depths} turns agreement of those two invariants at arbitrary depths directly into a homeomorphism of the unsubdivided surfaces.

\clearpage
\picturehead{Which changes of the words preserve the answer?}
To express orientability on general polygonal words, assign an arbitrary integer weight $u_e\in\Z$ to each edge symbol $e$, let a directed letter $d$ contribute $\epsilon(d)u_{e(d)}$ with $\epsilon(d)=+1$ along its arrow and $-1$ against it, and ask whether there exist face signs $\sigma_F\in\{\pm1\}$ satisfying
\[
  \sum_F \sigma_F \sum_{d\text{ in } W_F}\epsilon(d)u_{e(d)}=0
  \qquad\text{for all weight assignments }u.
\]
Testing $u$ on standard basis vectors forces the two occurrences of every edge to cancel with opposite effective signs—which on a triangulation coincides with coherent orientation ($r_F=f-1$). Both word-reduction moves preserve $\chi_{\mathrm w}$ and this sign test in both directions:

\lead{P1 (Edge subdivision).} Replacing an edge by two consecutive segments in both of its word occurrences doubles $|\mathcal C(P)|$ (adding $1$ to $\log_2|\mathcal C(P)|$) while adding $1$ to $m(P)$, leaving $\chi_{\mathrm w}$ invariant; the two new edge weights enter only through their sum, preserving solvability for $\sigma_F$.

\lead{P2 (Face diagonal cut).} Factoring a cyclic word as $UV$ and splitting it into $Ud$ and $\bar d V$ along a fresh edge $d$ pins both endpoint bits of $d$ to existing corners of $UV$ (even when $U$ is empty, where the closing corner of $V$ fixes both ends), leaving $|\mathcal C(P)|$ unchanged while incrementing both $m(P)$ and $f(P)$ by $1$. In the sign test, the isolated weight $u_d$ appears with coefficient $\sigma_1-\sigma_2$, forcing $\sigma_1=\sigma_2$ and collapsing the remaining sum back to that of $UV$.

Every elementary move—P1, P2, arrow reversal, face-walk reversal, cyclic rotation, and symbol renaming—preserves the two-occurrence property, $\chi_{\mathrm w}$, and the sign test (\code{Atlas.euler_invariant}, \code{Atlas.sign_invariant}).

\picturehead{Reading the last word}
For this connected, valid, closed presentation the normalization theorem of \cite{sflean} gives one of three forms. In the last two rows $p\ge1$ counts edge-disjoint blocks.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Normal form & $m(P)$ & $f(P)$ & $\chi_{\mathrm w}$ & Signs exist\\
\midrule
Sphere: two cancelling monogons $a,\bar a$ & $1$ & $2$ & $2$ & yes\\
Orientable genus $p$: $\prod_{i=1}^p a_i b_i\bar a_i\bar b_i$ & $2p$ & $1$ & $2-2p$ & yes\\
Nonorientable ($p$ crosscaps): $\prod_{i=1}^p a_i a_i$ & $p$ & $1$ & $2-p$ & no\\
\bottomrule
\end{tabular}
\end{center}
In every row, corner continuity forces all corners into a single vertex class ($|\mathcal C(P)|=2$, $\log_2|\mathcal C|=1$). Together, $\chi_{\mathrm w}$ and the boolean sign column separate all three families—distinguishing the torus ($p=1$ handle) from the Klein bottle ($p=2$ crosscaps) at $\chi_{\mathrm w}=0$—and uniquely determine $p$ (\code{Atlas.read_closed_name}).

\clearpage
\picturehead{Does gluing the words give back the original surface?}
It remains to identify the polygonal quotient space of $P$ homeomorphically with the simplicial realization $|K|\subset\mathbb R^V$, where points of $|K|$ are formal convex combinations of vertices supported on a single face while points of the polygonal quotient are equivalence classes of pairs consisting of a face label and a point of its three-arc disk.

\lead{The map on one disk.} Ordering a face's corners $0,1,2$ along its boundary walk and parameterizing boundary arc $i$ by $t\in[0,1]$, map radial polar coordinates $(r,t)$ ($0\le r\le1$) on the closed disk to the standard $2$-simplex via
\[
 b=(1-t)e_i+t e_{i+1}, \qquad
 x=(1-r)\frac{(1,1,1)}3+r b, \qquad 0\leq r\leq1 ,
\]
with indices modulo $3$, sending arc $i$ affinely onto side $[e_i,e_{i+1}]$ and radial rays onto segments from the barycentre. Because at least one coordinate of $b$ vanishes, $\min_i x_i=(1-r)/3$ recovers $r$ continuously, and for $r>0$ recovers $b$ uniquely (while $r=0$ collapses to the barycentre), defining a continuous bijection—hence a homeomorphism—between the compact disk and the $2$-simplex.

\lead{Comparing two faces.} Embedding $x\in\Delta^2$ into $\mathbb R^V$ at the face's three vertices assigns zero to all other vertices. Whenever two faces traverse a shared edge in opposite directions, the polygonal edge gluing sends $t\mapsto 1-t$—matching, say, weights $\tfrac34 e_A+\tfrac14 e_B$ at $t=1/4$ along $A\to B$ with $t=3/4$ along $B\to A$—so glued boundary points map to the identical vector in $|K|$. For equal traversal directions the gluing preserves $t$ instead.

\lead{Why there are no extra identifications.} Conversely, suppose two disk records map to the same weight vector in $|K|$, classified by the size of its positive support:

\defterm{Three positive weights}{The three vertices span a unique $2$-simplex of $K$, on which the single-disk chart is injective.}
\defterm{Two positive weights}{The two vertices span a unique edge of $K$, placing both records at the exact parameter-matched boundary points glued across that edge.}
\defterm{One positive weight}{Both records sit at corners corresponding to the same vertex $v\in V$; walking step-by-step around the connected vertex link of $v$ crosses shared incident edges that identify all corner copies of $v$ into a single quotient point.}

Formalized in \code{Atlas.exact_gluing}, this continuous surjection from the compact polygonal quotient onto the Hausdorff space $|K|$ is bijective, yielding the homeomorphism \code{Atlas.polygonBridge}.

\pan{\lead{Putting the maps together.} Given two triangulations $K_1,K_2$ with matching $(Q,R,r_F)$, compose $|K_1|\xrightarrow{\sim}\text{Polygon}(P_1)$ with the reduction homeomorphism to their shared canonical normal form and return along the inverse chain to $|K_2|$, producing the homeomorphism of Theorem~\ref{reconstruct}.}
\turnto{reconstruct}{Return to the reconstruction theorem}

\clearpage
\section{The 108 primes of the opening example}\label{primecertificate}
Adding $10^{12}$ to each offset in the last four columns recovers the explicit primes of $\mathcal P_+$ (columns $+a,+b$) and $\mathcal P_-$ (columns $-a,-b$), where $a$ and $b$ refer to the two endpoints of edge $ab$; row $04$ highlighted in teal contains the opening pair of p.~\pageref{intro} under $+a$ and $-a$.
\begin{center}
\small\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.01}
\begin{tabular}{@{}crrrrr@{}}
\toprule
Edge $ab$ & Probe & $+a$ & $+b$ & $-a$ & $-b$\\
\midrule
$01$ & 97 & 860\,002\,627 & 1\,019\,584\,699 & 63\,713\,137 & 153\,923\,719\\
$02$ & 101 & 1\,005\,331\,171 & 462\,752\,101 & 428\,845\,189 & 1\,148\,286\,571\\
$03$ & 103 & 118\,327\,729 & 1\,081\,150\,099 & 54\,621\,199 & 20\,411\,191\\
\bfseries\color{sea}$04$ & 107 & 17\,000\,209 & 792\,154\,861 & 48\,406\,207 & 98\,168\,911\\
$06$ & 109 & 288\,607\,189 & 1\,801\,423\,639 & 22\,229\,719 & 141\,756\,721\\
$08$ & 113 & 1\,004\,640\,157 & 192\,857\,197 & 207\,480\,301 & 3\,649\,971\,061\\\addlinespace[2pt]
$12$ & 127 & 157\,105\,471 & 48\,012\,979 & 713\,011\,141 & 441\,064\,771\\
$14$ & 131 & 1\,640\,520\,169 & 1\,407\,985\,999 & 934\,105\,027 & 316\,811\,281\\
$15$ & 137 & 241\,043\,827 & 274\,627\,459 & 95\,695\,321 & 267\,246\,721\\
$16$ & 139 & 46\,202\,581 & 1\,984\,284\,307 & 409\,884\,127 & 82\,748\,461\\
$17$ & 149 & 617\,738\,059 & 1\,127\,237\,599 & 98\,611\,927 & 976\,236\,529\\
$23$ & 151 & 685\,830\,931 & 906\,061\,411 & 709\,871\,641 & 404\,662\,891\\\addlinespace[2pt]
$25$ & 157 & 98\,020\,657 & 1\,641\,991\,627 & 596\,503\,507 & 334\,062\,307\\
$27$ & 163 & 711\,773\,377 & 5\,025\,183\,697 & 608\,863\,327 & 232\,670\,737\\
$28$ & 167 & 694\,141\,327 & 573\,786\,097 & 2\,522\,300\,347 & 408\,806\,797\\
$34$ & 173 & 1\,891\,487\,227 & 990\,568\,621 & 251\,036\,179 & 306\,356\,389\\
$35$ & 179 & 92\,348\,287 & 200\,487\,199 & 60\,686\,767 & 204\,485\,701\\
$36$ & 181 & 542\,124\,781 & 1\,644\,621\,121 & 1\,072\,195\,951 & 113\,369\,809\\\addlinespace[2pt]
$37$ & 191 & 1\,169\,699\,041 & 1\,163\,763\,907 & 642\,206\,701 & 950\,128\,879\\
$45$ & 193 & 972\,317\,929 & 363\,112\,657 & 265\,160\,911 & 14\,409\,907\\
$47$ & 197 & 412\,440\,187 & 430\,359\,307 & 913\,958\,059 & 3\,500\,101\\
$48$ & 199 & 54\,109\,861 & 1\,044\,192\,571 & 1\,622\,004\,991 & 280\,246\,297\\
$56$ & 211 & 1\,032\,513\,751 & 3\,421\,576\,021 & 327\,826\,501 & 232\,029\,547\\
$58$ & 223 & 248\,682\,967 & 261\,748\,537 & 2\,185\,851\,409 & 2\,238\,509\,737\\\addlinespace[2pt]
$67$ & 227 & 505\,580\,161 & 406\,248\,139 & 384\,102\,019 & 1\,568\,361\,019\\
$68$ & 229 & 134\,395\,501 & 1\,516\,449\,889 & 1\,669\,018\,849 & 983\,038\,357\\
$78$ & 233 & 1\,859\,621\,797 & 238\,681\,339 & 756\,834\,661 & 4\,600\,418\,971\\
\bottomrule
\end{tabular}
\end{center}

\lead{How to read a row.} Use the first 54 primes greater than 50 in increasing order. Give the first nine to vertices $0,\ldots,8$, the next 27 to the edges in the displayed order and the last 18 to faces $0,\ldots,17$. Vertex $(i,j)$ has number $3i+j$, with coordinates taken modulo three. In the square with lower left vertex $k$, the lower right triangle is face $2k$ and the upper left triangle is face $2k+1$.

\lead{Independent checks.} Lean verifies the primes by Lucas certificates. In \code{Torus108}, \code{small_counts} uses cancellation along the three kinds of sides. The theorem \code{signed_counts} recovers every flag coefficient. The program \code{torus.py} uses trial division and counts directly for all $125\,000$ small divisors and $4\,374$ triple products. The factorizations are in \code{torus.csv}.
\turnto{firstedge}{See row 04 on the subdivided square}

\clearpage
\section{Eight unit entries in the square of the weighted tetrahedron}\label{square8}

In Theorem~\ref{squareexact} we needed eight unit entries. Here we construct the maps. Each of the two outside maps first forgets one direction. We choose it so that several different slices acquire a common factor.

\begin{thm}[An integral restriction with eighteen middle coefficients]\label{squareconstruction}
For the weights \eqref{weights} there are integer matrices $X,Y,Z$ giving
\[
  W^{\bo 2}\restr_{\Z}\dd_8 .
\]
The two outside matrices have the same rows in opposite orders. Six rows of $Y$ have two nonzero entries each and the other two rows have three each.
\end{thm}
\begin{proof}

\lead{The one direction we forget.}
Think of a vector in $L\otimes L$ as a $4$ by $4$ array with zero row and column sums. Its upper left $3$ by $3$ square determines the array. In that square put
\[
 C=\begin{pmatrix}1&-1&0\\0&1&-1\\-1&0&1\end{pmatrix}.
\]
The six nonzero entries trace an alternating cycle between the row and column labels. Subtract $A_{00}C$ from the upper left square of an array $A$. Omit position $00$ and read the entries in the order $01,02,10,11,12,20,21,22$. Call the map $P$. It is integral on all sixteen input coordinates. On $L\otimes L$ it kills precisely the multiples of $C$, extended by zeros.

\begin{center}
\begin{tikzpicture}[x=8mm,y=-8mm,font=\small]
\draw[slate!45] (0,0) grid[step=8mm] (3,3);
\draw[sea,thick,dashed] (.5,.5)--(1.5,.5)--(1.5,1.5)--(2.5,1.5)--(2.5,2.5)--(.5,2.5)--cycle;
\foreach \x/\y in {.5/.5,1.5/1.5,2.5/2.5}\node[circle,fill=sea,text=white,inner sep=1.3pt] at (\x,\y) {$+$};
\foreach \x/\y in {1.5/.5,2.5/1.5,.5/2.5}\node[circle,fill=copper,text=white,inner sep=1.3pt] at (\x,\y) {$-$};
\node[anchor=west,align=left,text width=98mm] at (3.45,1.5) {Start at $00$. Move along a row, then a column, and repeat. The six signs cancel in every row and column. Adding a multiple of this cycle changes no coordinate of $P(A)$.};
\end{tikzpicture}
\end{center}
\lead{What this does to the slices.}
Number the edges $01,02,03,12,13,23$ from $0$ to $5$. For the edge pair numbered $j=6e+f$ write
\[
 u_j=P(a_e\otimes a_f),\quad v_j=P(b_e\otimes b_f),
 \qquad S_j=w_e w_f u_jv_j^t .
\]
Use $a_e=\mathbf e_b-\mathbf e_a$ on the edge $ab$ with $a<b$. In this ordering $b_e=\varepsilon_e a_{5-e}$, where the six signs are $-,+,-,-,+,-$. Opposite edges have equal signs and equal weights, so $S_j^t=S_{35-j}$. We need only four rows of the middle map. Reversing their word indices gives the other four.

The projection has made some of the right vectors coincide. For example $v_{16}=v_{35}=u_0$. Thus $S_{16}-11S_{35}$ is still rank one although its two summands carry different weights, $15$ and $4$. Here are three such pairs.
\[
\begin{array}{c|c|c}
\text{middle combination}&\text{new left vector}&\text{right vector}\\\hline
 S_{16}-11S_{35} &h_7=15u_{16}-44u_{35} & h_0=u_0\\
 S_{29}-S_{14}   &h_6=25u_{14}-6u_{29} & h_1=u_6\\
 S_{28}-S_{32}   &h_5=9u_{28}-10u_{32} & h_2=u_3
\end{array}
\]
Each first entry is the outer product of the other two. Indeed $v_{29}=v_{14}=-u_6$ and $v_{28}=v_{32}=u_3$.

\clearpage
\picturehead{How three slices take the place of one}
\lead{The remaining pair.}
The three preceding rows and their transposes account for six entries. For the other two, neither side stays fixed. Write $x=u_{27},\,y=u_{31},\,p=u_4,\,q=u_{23}$. Directly from $P$,
\[
 S_{12}=10(y-x)q^t,\quad
 S_{27}=-15x(p+q)^t,\quad S_{31}=-6yp^t .
\]
For any integers $s,t$ we therefore have
\[
 (sx+ty)((s+t)p+sq)^t
 =\frac{st}{10}S_{12}-\frac{s(s+t)}{15}S_{27}
                 -\frac{t(s+t)}6 S_{31}.
\]
All three coefficients are integral if $5\mid s$, $2\mid t$ and $3\mid s+t$. Taking $s=5$ and $t=-8$ gives
\[
 -4S_{12}+S_{27}-4S_{31}=h_3 h_4^t,\qquad
 h_3=5x-8y,\quad h_4=-3p+5q .
\]

\lead{Why the multiplier is one.}
Let $H=[h_0\,\cdots\,h_7]$. The rows indexed by $02,10,21$ each have a single nonzero entry, equal to $\pm1$, in the first three columns. Expanding there leaves
\[
 \det H=\begin{vmatrix}
 0&-3&0&25&15\\
 5&3&9&-25&0\\
 -5&5&0&19&0\\
 -8&0&-10&25&0\\
 8&-5&0&-25&-44
 \end{vmatrix}
 =15(-1845)-44(-629)=1 .
\]
Where did the $-11$ come from? Start with $S_{16}+z S_{35}$. The bottom right entry in the displayed minor becomes $4z$. We want $-27675-2516z=1$. The integer $z=-11$ solves this equation.

The columns of $H$ and their reverse are two integral bases. Apply \cite[Lemma~3.2]{ganz2} to the compressed $8\times8$ slices. Row $i$ of $Y$ uses the coefficients of $h_i h_{7-i}^t$ above, starting at $i=0$. Replacing $S_j$ by $S_{35-j}$ gives row $7-i$. With $J$ the reversal matrix, $X=H^{-1}P$ and $Z=JH^{-1}P$ send combination $i$ to $\mathbf e_i\mathbf e_i^t$.
\end{proof}

\lead{A row one can check directly.} Row seven of $Y$ has $1$ in position $16$ and $-11$ in position $35$. Its transpose partner, row zero, has $1$ in position $19$ and $-11$ in position $0$. The coefficient $-11$ occurs in both. The reversal on the right is what places the two units at $(7,7)$ and $(0,0)$.

For three and four copies, Theorem~\ref{squareexact} gives $Q_3\ge16$ and $Q_4\ge64$. Whether either bound is attained as a maximum is a separate question.

\pan{\small\lead{Checking the calculation.} The three matrices are \code{X}, \code{Y} and \code{Z} in \code{SquareWitness}. They have sizes $8\times16$, $8\times36$ and $8\times16$. Lean evaluates the $512$ integer entries on the original tensor and proves maximality in \code{square_greatest}. The separate script \code{VerifySquare.py} reconstructs the matrices from the cycle and the columns above.}
\turnto{piclocal}{Return to the calculation for nine entries}

\clearpage
\section{Proofs for surfaces, erasures and the Hodge estimate}\label{prsurfaces}

\subsection{Selecting the same columns twice}\label{pr:minmax}
{\small\sffamily\hyperref[minmax]{Lemma~\ref*{minmax}\enspace$\longleftarrow$\enspace p.~\pageref*{minmax}}}\par
\begin{proof}
Project onto the common independent set $I$ in the middle factor, absorb the nonzero weights and apply left inverses on the two outer factors. This extracts $\dd_{|I|}$. Conversely the terms on $J$ take at most $\rk A_J$ first-factor slices and the rest at most $\rk B_{S\setminus J}$ last-factor slices. The extrema agree by \cite{edmonds}.

Tao’s diagonal lemma \cite[Lemma~1]{tao} gives $\sr_k(\dd_d)=d$ over every field. Since local maps preserve a slice or kill it, $Q_k(T)\le\sr_k(T)$. This closes the chain of inequalities.
\end{proof}
\noindent For coordinate columns indexed by the endpoints of a simple bipartite graph, common independence is matching. Compare the bounds by matching and vertex cover in \cite[Proposition~7.1]{graph}. In our surface application the columns are incidence vectors, so the two independence tests are forest tests.\par
\subsection{A spanning tree whose dual edges contain no cycle}\label{pr:sharp}
{\small\sffamily\hyperref[sharp]{Theorem~\ref*{sharp}\enspace$\longleftarrow$\enspace p.~\pageref*{sharp}}}\par
\begin{proof}
A primal cut lowers the vertex flattening rank over $\Q$ and over every field. This also rules out an integral restriction. For the converse it is enough to find a primal spanning tree whose dual edges form a forest, by the unit minors of \S\ref{flags}.

Let $D$ be the set of erased edges, $k=|D|\le\lambda$, and assume $G-D$ connected. Put $S=E\setminus D$. For $J\subseteq S$ colour each vertex by its component in $(V,J)$ and let $c$ be the number of colours. The primal rank of $J$ is $v-c$. By the graphic instance of \eqref{edmonds} it suffices to find dual graphic rank at least $c-1$ in $S\setminus J$. The case $c=1$ is immediate. Suppose $c>1$. Let $M$ be the set of edges joining different colours. As each edge has a unique dual edge, we use the same set of indices for both graphs. All surviving edges of $M$ lie in $S\setminus J$.

\lead{A counting fact about the dual graph.}
Suppose the surface is not the tetrahedron. Any nonempty set $U$ of dual edges satisfies
\begin{equation}\label{strictdensity}
                  |U|<2\rho(U),
\end{equation}
where $\rho$ is dual graphic rank, the size of a largest forest on the given edges. Indeed a connected component on $t\ge2$ vertices contributes $t-1$ to the rank. It has at most $2(t-1)$ edges. For $t=2,3$ use simplicity, and for $t\ge4$ use the degree bound $3t/2$. Equality requires a complete graph on four vertices. Its vertices already have degree three, so this component exhausts the connected dual. A closed simplicial surface with four triangles is the tetrahedral sphere. This proves \eqref{strictdensity}.

\lead{The case $\lambda\ge4$.}
Summing the cuts of the $c$ colour classes counts every crossing twice. Thus $2|M|\ge c\lambda$. For $U=M\setminus D$ the number of surviving crossings satisfies
\[
 |U|\ge \lambda(c-2)/2\ge 2(c-2).
\]
Since $G-D$ is connected and $c>1$, at least one crossing survives. Apply \eqref{strictdensity} to get $\rho(U)>c-2$.

\lead{The case $\lambda=3$ away from the tetrahedron.}
Here the cut count needs one more piece of information. Work over the binary field for this count alone. Write zero or one on each of the $c$ colours. Mark every edge whose endpoint labels differ. These marks vanish outside $M$. The vector space of possible markings has dimension $c-1$, since on a connected graph exactly the two constant assignments give no marks.

Around any triangle the labels change an even number of times. Every marking is therefore a cycle of the dual graph on $M$, including when the original surface is nonorientable. Its binary cycle space has dimension $|M|-\rho(M)$ by rank and nullity for the dual incidence matrix. Consequently
\[
 c-1\le |M|-\rho(M),\qquad |M|<2\rho(M).
\]
It follows first that $\rho(M)\ge c$ and then that $|M|\ge2c-1$. At most three crossings have been deleted. Hence $|M\setminus D|\ge2c-4$. As above at least one survives, and applying \eqref{strictdensity} again proves $\rho(M\setminus D)\ge c-1$. The forests obtained by this binary argument supply integral inverses, so the coefficient ring of the original tensor is unrestricted among the rings of the statement.

\lead{The tetrahedron.}
Identify each face by its missing vertex. Duality sends an edge to its opposite edge. Three edges form a forest on both sides precisely when they make a path through all four vertices. Removing two adjacent edges or two disjoint edges leaves such a path, as does removing fewer. For three deletions the remaining graph is a path, a star or a triangle. A remaining triangle disconnects the primal graph, and a remaining star disconnects the dual. The latter lowers the face flattening rank since the tetrahedron is orientable and $f=v=4$.
\end{proof}

\lead{All 64 choices on four vertices.} For $h$ deleted edges the tetrahedron has rank $5$ at $h=0$ and $6-h$ otherwise. Its subrank is $\min(3,6-h)$ except for the four stars and the four triangles of deleted edges, where it is two. Indeed any two surviving edges are independent on both sides, and the preceding path test decides when three suffice. Appendix~\ref{picforest} draws the two obstructions.

\subsection{Three flattenings and the classification of surfaces}\label{pr:reconstruct}
{\small\sffamily\hyperref[reconstruct]{Theorem~\ref*{reconstruct}\enspace$\longleftarrow$\enspace p.~\pageref*{reconstruct}}}\par
\begin{proof}
Theorem~\ref{sharp} supplies the integral diagonal even with no deletions. The vertex flattening has image spanned by the $a_e$ and rank $v-1$, since the middle coordinate isolates each nonzero slice. Similarly the last image is spanned by the $b_e$. There are no $3$-simplices, so $C_3(K;k)=0$ and $\im\partial_3=0$. Sending $[z]$ to its unique cycle $z$ identifies $H_2(K;k)$ linearly with $\ker\partial_2$. Rank--nullity on the $f$ face coordinates gives $r_F=\rk\partial_2=f-\dim_k H_2(K;k)$.

The middle flattening has columns $M_e=a_e b_e^t$. The triangle argument after Figure~2 shows that $\sum z_e M_e=0$ exactly for constant $z_e$. Its rank is therefore $m-1$. Choosing one edge $e_*$ and using $\sum_e M_e=0$ gives the matching decomposition
\[
 \T(K)=\sum_{e\ne e_*}a_e\otimes(e_e-e_{e_*})\otimes b_e .
\]
Extension to $\Q$ gives the lower bound over $\Z$. Now $3f=2m$ and $\chi=v-m+f$ prove \eqref{euler}. Lemma~\ref{minmax} gives the slice rank. By \cite[Theorem~3.26]{hatcher}, $f-r_F$ is one for an orientable surface and otherwise equals $\dim_k\{x\in k:2x=0\}$. Thus $\Q$ and any field of odd characteristic detect orientability. In characteristic two $r_F=f-1$ in both cases.

The classification theorem \cite[Ch.~I, Theorem~8.2]{massey} now applies to our closed connected surfaces. Appendix~\ref{classification} explains how the Lean proof passes from the finite triangle data to the actual homeomorphism.\par\smallskip\noindent The restriction to this family matters. Ozawa \cite[Theorem~B]{ozawa} constructs lattice-knot tests with the same three cut ranks and the same distributions of success counts per input, yet an unbounded gap in the logarithms of their uniform quantum functionals. Those ranks concern a different tensor and a different recovery question.
\end{proof}

\Needspace{12\baselineskip}\subsection{The energy of the observed sums}\label{pr:stability}
{\small\sffamily\hyperref[stability]{Theorem~\ref*{stability}\enspace$\longleftarrow$\enspace p.~\pageref*{stability}}}\par
\begin{proof}
Extend $u$ by zero. Every pair of incident labels in a flag has exactly two completions, with opposite coefficients in the fundamental cycle. Write $u_\tau=\sigma_\tau y_\tau$. Then
\[
 \sum_i\|M_i u\|_2^2
   =\sum_{\{\tau,\tau'\}\in E(\Gamma)}(y_\tau-y_{\tau'})^2
   =\langle y,L_\Gamma y\rangle .
\]
Use the continuous-time walk with generator $-L_\Gamma$ and uniform stationary law. For each connected component $B$ of surviving flags, kill the walk on $B^c$. By \cite[Theorem~3.33 and Corollary~3.34]{aldous} the least Dirichlet eigenvalue is at least $\gamma |B^c|/(4m)\ge\gamma h/m$. One may apply the bound to $|y|$, since taking absolute values only lowers energy. Sum over components to obtain \eqref{hodgeineq}, trivially true if $h=m$.\par For uniqueness over arbitrary coefficients propagate the equalities $y_\tau=y_{\tau^\prime}$ from an erased flag. The surviving middle slices are independent by their unique original relation. Each is simple, giving rank $m-h$. Apply Theorem~\ref{sharp} for the subrank.
\end{proof}

\subsection{Why the projection constant is optimal}\label{pr:canonical}
{\small\sffamily\hyperref[canonical]{Corollary~\ref*{canonical}\enspace$\longleftarrow$\enspace p.~\pageref*{canonical}}}\par
\begin{proof}
Since $\ker M=\mathbb R\sigma$ and $\|\sigma\|^2=N$, every solution has the form $Cu+t\sigma$ with squared norm $\|Cu\|^2+Nt^2$. Multiplication by the signs takes $\sigma^\perp$ isometrically onto the mean-zero space and turns the squared margin norm into graph energy. The sharp gap formula \cite[Theorem~3.25]{aldous} gives \eqref{optprojection} since $MC=M$. A gap eigenvector multiplied by the signs gives equality with $v=0$.
\end{proof}

\Needspace{12\baselineskip}
\section{Proofs for torsion and local diagonal extraction}\label{prtorsion}

\subsection{Two homology groups in a single coefficient}\label{pr:content}
{\small\sffamily\hyperref[content]{Theorem~\ref*{content}\enspace$\longleftarrow$\enspace p.~\pageref*{content}}}\par
\begin{proof}
For row and column selections $U,V$, Cauchy--Binet gives
\[
 \det P_{U,V}(x)=
 \sum_{|I|=j}\det A_{U,I}\det B_{V,I}\prod_{e\in I}w_e x_e .
\]
Different $I$ give different monomials. If either column set is dependent over $\Q$, the corresponding coefficients vanish. For a common independent $I$ the two row selections are independent, so the gcd of their products is the product of the two gcds. By Smith normal form \cite[Theorems~2.3--2.4]{stanley} these are the torsion orders of $\operatorname{coker} A_I$ and $\operatorname{coker} B_I^t$. In the first cokernel the subgroup $H_{i-1}(K_I)$ has free quotient $\im\partial_{i-1}$. In the relative chain complex for the second group the $i$-chains have basis $I$, the outgoing boundary vanishes and the incoming matrix is $B_I^t$. This proves \eqref{contentform}.

A coefficient prime to $p$ selects unit weights and two unit minors. They give the required left inverses over both local rings. Reduction modulo $p$ gives the converse by Lemma~\ref{minmax}.
\end{proof}

For the tetrahedron with one opposite pair of weight 2 and the other edges of weight 1, a common tree avoiding that pair still exists. More generally the torsion formula tests which selections survive a prime without asking for the same selection at all primes.

\Needspace{12\baselineskip}\subsection{Extracting a diagonal with a prescribed scalar}\label{pr:local}
{\small\sffamily\hyperref[local]{Theorem~\ref*{local}\enspace$\longleftarrow$\enspace p.~\pageref*{local}}}\par
\begin{proof}
Select the common forest. Take the two integral left inverses and multiply the selected middle coordinates by $p^b/w_e$, which belongs to $\Z_p$. Reduce these maps for the finite-ring assertion.

Conversely, contract the output middle index against the all-ones functional. The output matrix is $p^b I_d$. In the finite-ring case lift all maps to $\Z_p$ first, obtaining this identity modulo $p^h$. Removing the terms outside $S_b$ leaves a matrix of the form $p^b(I_d+pC)$ with $C$ integral over $\Z_p$. Its rank over $\Q_p$ is $d$. For any $J\subseteq S_b$ the retained sum has rank at most $\rk A_J+\rk B_{S_b\setminus J}$, since left and right multiplication cannot increase these ranks. Minimize and apply \eqref{edmonds} to the two incidence matrices.
\end{proof}

\subsection{Why another scalar cannot improve the local bound}\label{pr:adic}
{\small\sffamily\hyperref[adicbound]{The local bound\enspace$\longleftarrow$\enspace p.~\pageref*{adicbound}}}\par
To indicate what Theorem~\ref{local} measures in the arithmetic setting, let $P_{p,\tau}$ be any logarithmic functional on the three sites which is monotone under maps of operator norm at most one for the standard $p$-adic sup norms and satisfies
\[
 P_{p,\tau}(cT)=P_{p,\tau}(T)+\tau\log_2 |c|_p,\qquad
 P_{p,\tau}(\dd_d)=\tfrac32\log_2 d,\qquad |p|_p=p^{-1},\quad \tau\ge0 .
\]
We require $c,T\ne0$, nonzero outputs and $d\ge1$. For $\tau>0$ these rules follow from \cite[Theorem~A.1(2)]{adelic} at a place above $p$ of $\Q(i)$. Restrict to $\Q_p$ and divide natural logarithms by $\log 2$, as in \cite[\S6.1, (A2) and (6.1)]{wang}. At $\tau=0$ we assume the rules separately. For comparison across all finite places see \cite[Theorem~1.3]{simul}. Whenever some $q_b>0$, Theorem~\ref{local} gives
\[
 P_{p,\tau}(\T_w(K))\ \ge\
 \max_{b\ge0,\ q_b>0}
 \left(\tfrac32\log_2 q_b-\tau b\log_2 p\right).
\]
Why does the maximum exist? Each positive size is at most the number of edges. For each attainable size keep only its first exponent $b$. Later occurrences can only increase the penalty. This leaves a finite nonempty list. To obtain the bound, observe that each selected matrix has entries in $\Z_p$. The assertion is a lower bound. For $W$ each prime already admits $q_0=3$, although the integral subrank drops to two.

\lead{Could another scalar improve this bound?} Let $T=\T_w(K)\ne0$, and let $\restr_1$ denote restriction by three contractions for the $p$-adic sup norms. For $s\in\Q_p^\times$ and $d\ge1$ we have
\begin{equation}\label{allscalars}
 T\restr_1 s\dd_d\quad\Longleftrightarrow\quad
 v_p(s)\ge0\ \ \text{and}\ \ d\le q_{v_p(s)} .
\end{equation}
Indeed, a matrix is contractive precisely when its entries are integral. Test on the coordinate vectors in one direction and use the ultrametric inequality in the other. The entries of the output are therefore integral. Write $s=p^b u$ with $u$ a unit. Multiplication by $u$ or its inverse on one factor is an isometry, so Theorem~\ref{local} gives \eqref{allscalars}. A nonzero entry already supplies a diagonal of size one. At fixed $b$ the best value occurs at $d=q_b$. Thus the displayed maximum is exactly the best lower bound obtainable from a single nonzero scalar diagonal, even allowing arbitrary $p$-adic scalars. The value on $T$ itself can only be bounded from below by this argument.

\clearpage
\section{Proofs for the weighted tetrahedron and its powers}\label{prweights}

\subsection{The common path and its divisibility conditions}\label{pr:path}
{\small\sffamily\hyperref[path]{Theorem~\ref*{path}\enspace$\longleftarrow$\enspace p.~\pageref*{path}}}\par
\begin{proof}
The outer factors of $W$ lie in $L$. A restriction to $a\dd_3$ induces isomorphisms on the two copies of $L\otimes\Q$, by dimension and the two output flattenings. Before applying the outer maps each output middle slice must therefore have rank one. Lemma~\ref{directions} gives $dM_e$. Since the outer maps are integral, $d\mid a$. The three corresponding $a_e$ must be independent, as must the three $b_e$. On the tetrahedron these two conditions say exactly that the three edges make a path.

Which multiples $dM_e$ can a middle row produce? By the unique relation in \eqref{opposite},
\[
 \sum_f x_f w_f M_f=dM_e
 \quad\Longleftrightarrow\quad
 w_f x_f=c\ (f\ne e),\qquad w_e x_e=c+d
\]
for a common integer $c$. The first equations require $\lcm_{f\ne e}|w_f|$ to divide $c$. The last is solvable with them precisely when $h_e\mid d$. This proves necessity.

Conversely, take $d=a$ for each edge of a qualifying path. Solve the three systems separately as rows of the middle map. The two incidence forests give integral left inverses on the two outside factors. The image is $a\dd_3$.
\end{proof}

\subsection{How two units survive over the integers}\label{pr:gap}
{\small\sffamily\hyperref[gap]{Corollary~\ref*{gap}\enspace$\longleftarrow$\enspace p.~\pageref*{gap}}}\par
\begin{proof}
The divisibility assertion follows from Theorem~\ref{path}, also for $a=0$. One of the three scalars is a unit at any given prime, so the corresponding restriction can be rescaled there. Reduce and combine the three factor maps separately by the Chinese remainder theorem for $N$. Reduction to a residue field bounds the size by three.

For an integral diagonal of size two, keep only coordinates $2,3$ on each outside factor. The edges $01,23$ disappear. Edges $02,12$ now give the same matrix unit $e_2 e_3^t$ with coefficients of absolute values $3,5$. Edges $03,13$ give $e_3 e_2^t$ with coefficients of absolute values $5,3$. Absorb signs in the middle rows and use $2\cdot3-5=1$ separately on each pair. Swap the last two retained coordinates on the last axis. The result is $\dd_2$, while $a=1$ fails the size-three criterion.
\end{proof}

\subsection{The obstruction at every finite power}\label{pr:full}
{\small\sffamily\hyperref[full]{Theorem~\ref*{full}\enspace$\longleftarrow$\enspace p.~\pageref*{full}}}\par
\begin{proof}
\lead{Necessity.}

Consider a nonzero rank-one matrix $uv^t$ in the rational span of the matrices
\[
 M_{\mathbf e}=M_{e_1}\otimes\cdots\otimes M_{e_n}.
\]
Rows and columns are indexed by words in $\{0,1,2,3\}^n$. An entry vanishes if its two words agree in even one position. Also the sum over any one row or column coordinate, with the others fixed, vanishes.

In position $i$ let $U_i,V_i$ be the projections of the supports of $u,v$. These projections are disjoint, since otherwise two words in the two supports would give a nonzero entry with an equal coordinate. Each projection has at least two elements by the line sums. They are therefore complementary pairs. On the box $\prod U_i$ changing one coordinate to the other available letter reverses the sign of the entry of $u$. Starting from one nonzero entry gives the entire box. The same holds for $v$. Thus the matrix is $dM_{\mathbf e}$, with $d$ integral when the matrix is integral.

For a fixed edge $e$ define a linear functional $\ell_e$ on the span in \eqref{opposite} by its values $1$ at $M_e$, $-1$ at $M_{\bar e}$ and zero elsewhere. These assignments respect the unique relation. If an integral middle row in $W^{\bo n}$ yields $dM_{\mathbf e}$, apply $\bigotimes_i\ell_{e_i}$ to it. Only words formed from $e_i$ or its opposite contribute. Their weights are identical. We obtain
\begin{equation}\label{forced}
 \prod_{i=1}^{n} w_{e_i}\mid d .
\end{equation}
A restriction to $a\dd_{3^n}$ forces the outside maps to be rational isomorphisms on the two copies of $L^{\otimes n}\otimes\Q$. Each output middle row therefore has a rank-one preimage $dM_{\mathbf e}$, with $d\mid a$ by integrality. The resulting $3^n$ vectors $\bigotimes_i a_{e_i}$ form a basis, since their images are nonzero multiples of distinct coordinate vectors.

Fix one colour, say weight 5. Its two opposite edge vectors span a plane in the three-dimensional space $L\otimes\Q$. Choose a nonzero covector annihilating the plane. Its $n$th tensor power is nonzero and so cannot kill our entire basis. At least one edge word uses \emph{no} weight 5. For this word \eqref{forced} gives $x+y\ge n$. Avoiding each of the other colours in turn gives the remaining inequalities.

\lead{A two-copy construction.}
In the first copy choose the path $0,1,2,3$ with weights $2,5,2$. Keeping its weights and applying the forest inverses gives a diagonal with those three coefficients. In the block indexed by the first edge, choose in the second copy a path using the other two weights. Here is a complete list, writing $ij$ for the edge joining $i$ and $j$.
\[
\begin{array}{c|c|c|c}
 \text{first edge}&\text{second path}&\text{second edges}&\text{products}\\\hline
 01 & 0,2,1,3 &02,\ 12,\ 13&6,\ 10,\ 6\\
 12 & 0,1,3,2 &01,\ 13,\ 23&10,\ 15,\ 10\\
 23 & 0,2,1,3 &02,\ 12,\ 13&6,\ 10,\ 6
\end{array}
\]
The three blocks occupy disjoint coordinates in all factors. The two outside changes of basis are integral in every block. All nine products divide 30, so scaling individual middle coordinates gives $30\dd_9$. This use of different paths according to the first coordinate saves a factor $36/30$ compared with repeating a fixed least-scalar path.

\lead{Sufficiency.}
Let $t=\min(x,y,z,\lfloor n/2\rfloor)$. Use $t$ copies of the two-copy construction, consuming $t$ units of each valuation. If $2t=n$ we are done. Otherwise at least two of $x-t,y-t,z-t$ are at least $n-2t$. Indeed, if $t$ is a smallest original valuation, add it to each other valuation in \eqref{capacities}. If all three are larger than $t$, then $n-2t=1$. The remaining $n-2t$ copies can all use one path on these two colours. The resulting scalar divides $a$, so one last scaling suffices.

\lead{Minimality.}
For a fixed $t$ the construction gives a divisor of $|a|$ at least $30^t6^{n-2t}$. This expression decreases with $t$ since $30<36$. At $t=\lfloor n/2\rfloor$ equality is attained by using the two-copy blocks and, for odd $n$, one path of scalar six.
\end{proof}

\subsection{Gluing three scaled diagonals}\label{pr:powers}
{\small\sffamily\hyperref[powers]{Corollary~\ref*{powers}\enspace$\longleftarrow$\enspace p.~\pageref*{powers}}}\par
\begin{proof}
Taking products gives $2^n$. Theorem~\ref{full} rules out the full diagonal. For $n\ge2$ put $t=n-1$. Select the path $0,1,3,2$ in the first copy and keep its coefficients $2,3,2$. This supplies three independent weighted blocks of $W^{\bo t}$. In succession extract
\[
 2\cdot6^t\dd_{3^t},\qquad 3\cdot15^t\dd_{3^t},\qquad 2\cdot10^t\dd_{3^t}.
\]
The gcd is one. Identify corresponding coordinates in two factors and apply Bézout coefficients in the third to obtain $\dd_{3^t}$. The local and finite-ring equalities follow by powering Corollary~\ref{gap} and reducing to residue fields.\par For the limit apply \cite[\S12.6]{ganz2}, since $Q_\Z(W)=2$. At each localization $\Z_{(p)}$ one of $6,10,15$ is a unit. The path maps give three units there, and reduction modulo $p$ bounds every power by $3^n$. Thus the infimum of the local rates is $3$.
\end{proof}

\subsection{The maximum over all integral maps}\label{pr:squareexact}
{\small\sffamily\hyperref[squareexact]{Theorem~\ref*{squareexact}\enspace$\longleftarrow$\enspace p.~\pageref*{squareexact}}}\par
\begin{proof}
Corollary~\ref{gap} gives $Q_1=2$. At $a=1$ all three valuations in Theorem~\ref{full} vanish, so $Q_2<9$. To attain eight we use Theorem~\ref{squareconstruction} in Appendix~\ref{square8}. Here is the point at which the argument for nine ceases to apply.

In each outside factor the tensor is supported on the nine-dimensional subspace $(L\otimes L)\otimes\Q$ of $\Q^{16}$. At full size each map is invertible on this subspace. A middle combination giving a matrix of rank one must therefore have had rank one before we applied the maps. At size eight we can give both maps a kernel. Put the same alternating six-cycle in both kernels. After passing to the quotient, distinct edge pairs can now have the same right vector. Their coefficients can be combined while keeping rank one.

Three pairs of slices and their transposes give six entries. A combination of three further slices and its transpose give the last two. The eight left vectors and the eight right vectors form integral bases in opposite orders. In fact the determinant in Appendix~\ref{square8} is $27676-27675=1$. The inverse changes of basis therefore give $\dd_8$ over $\Z$.

Products of integral restrictions give $Q_{m+n}\ge Q_m Q_n$. Group $2k$ copies in pairs and apply the one-copy restriction if $r=1$. Corollary~\ref{powers} supplies the other bound. The two integral maps of Proposition~\ref{anchor} transfer the result to $EW$ in every degree.
\end{proof}

\Needspace{15\baselineskip}
\section{Proofs for subdivision, density and boundary estimates}\label{prsubdiv}

\subsection{Gluing triangular patches}\label{pr:density}
{\small\sffamily\hyperref[density]{Theorem~\ref*{density}\enspace$\longleftarrow$\enspace p.~\pageref*{density}}}\par
\begin{proof}
View $\sd^n K$ as $f$ copies of $\sd^n D$ glued along old edges. For the upper bound start with their direct sum and identify the coordinates for common vertices and edges. The edge orientations can be chosen consistently, and signs of triangle coordinates can be changed independently. This gives
$\Phi(\T(\sd^n K))\le f a_n$.

For a lower bound project away the vertices on the boundaries of all patches. This kills every shared edge slice since both endpoints have disappeared. All remaining terms lie in disjoint blocks in all three factors, even for an edge with just one endpoint remaining. Let $a_n^\circ$ be the value for one such projected disk. The lost part is a sum of at most one simple tensor for every edge touching a boundary vertex.

Let $S_n$ count incidences of boundary vertices with small triangles. At a boundary vertex the degree is one more than the number of incident triangles. In summing degrees the boundary edges are counted twice. There are as many boundary edges as boundary vertices, so at most $S_n$ distinct edges touch the boundary vertices. Hence $a_n-a_n^\circ\le S_n$. Each old incidence gives two new ones at the old vertex, and every new boundary midpoint belongs to two small triangles. Thus
\[
 S_0=3,\qquad S_{n+1}=2S_n+6\cdot 2^n,\qquad S_n=3(n+1)2^n .
\]
It follows that
\begin{equation}\label{sandwich}
 f(a_n-S_n)\le\Phi(\T(\sd^n K))\le f a_n .
\end{equation}
The same gluing argument on $6^k$ patches inside a triangle gives
\[
 \frac{a_n-S_n}{6^n}\le\frac{a_{n+k}}{6^{n+k}}\le\frac{a_n}{6^n}.
\]
The right inequality gives monotonicity and a limit. Letting $k$ tend to infinity shows that this limit and the normalized value in \eqref{sandwich} belong to the same interval of length $S_n/6^n$. Finally \eqref{euler} gives
\[
 Q_n=\tfrac12 f6^n+\chi(K)-1,\qquad R_n=\tfrac32 f6^n-1 .
\]
These two bounds on $\Phi$ prove the stated range.
\end{proof}

\Needspace{11\baselineskip}\subsection{How the six coefficients recover the old one}\label{pr:topcycles}
{\small\sffamily\hyperref[topcycles]{Corollary~\ref*{topcycles}\enspace$\longleftarrow$\enspace p.~\pageref*{topcycles}}}\par
\begin{proof}
Let $s$ be the usual barycentric subdivision chain map. It is a chain homotopy equivalence by \cite[Theorem~17.2]{munkres}. Tensoring the maps and their homotopies with the coefficient ring preserves this conclusion. Both complexes have dimension two, hence $H_2=Z_2$ canonically. We need only check the sign of our map on top chains.

In $F=[i,j,k]$ orient $e$ from $i$ to $j$ and write $b$ for a barycentre. The triangle $[i,b_e,b_F]$ has the orientation of $F$. Its subdivision coefficient is $+1$, whereas
\[
 A_{ie} B_{Fe}=(-1)(+1)=-1 .
\]
Reversing $e$ changes both factors. Permuting $i,j,k$ multiplies both coefficient conventions by the sign of the permutation. Thus one step is $-s_2$ and $n$ steps give $(-1)^n$ times the iterated subdivision on top chains. To invert one step, multiply any one child coefficient by its incidence sign. This works over the integers and in every characteristic.

One step replaces $(v,m,f)$ by $(v+m+f,2m+6f,6f)$. There are two half edges on each old edge and six radial edges in each old face. This preserves $v-m+f$, and $3f=2m$ gives \eqref{stagecounts}. Use Theorem~\ref{reconstruct} for the first two ranks in \eqref{stageranks}. The kernel of the face flattening is the space of top cycles, of dimension $\beta_2$ at every step.
\end{proof}

\subsection{Why the surface itself is unchanged}\label{pr:geometry}
{\small\sffamily\hyperref[topcycles]{Subdivision in Corollary~\ref*{topcycles}\enspace$\longleftarrow$\enspace p.~\pageref*{topcycles}}}\par
The flags describe the usual geometric subdivision \cite[Lemma~15.3 and proof of Theorem~15.4]{munkres}. Here is the coordinate identification used in Lean. In the standard realization in $\mathbb R^V$, record a point by a face $F$, a word $w$ of length $n$ on six letters and local weights $x$. To undo one letter replace the masses $(u,v,t)$ at a vertex, a midpoint and the centre by
\[
  (u+v/2+t/3,\quad v/2+t/3,\quad t/3)
\]
in the corner order specified by the letter. Undo the letters from last to first and extend by zero off $F$. Call the result $p(F,w,x)$.

Sorting the corner weights inverts the formula on each piece (Appendix~\ref{coordinates}). Ties put the point on a common subface. On an old edge the centre weight vanishes and either adjacent face gives the same midpoint subdivision.

Thus the quotient by equality of the old weights is $|K|$ with its usual topology. The explicit estimate of Appendix~\ref{coordinates} bounds each cell diameter in the maximum norm by $(2/3)^n$.

\Needspace{10\baselineskip}\subsection{Grouping the contributions at a boundary vertex}\label{pr:uniform}
{\small\sffamily\hyperref[uniform]{Theorem~\ref*{uniform}\enspace$\longleftarrow$\enspace p.~\pageref*{uniform}}}\par
\begin{proof}
Write $D_n=\sd^n D$. For each boundary vertex $x$ let $d_n(x)$ count the triangles of $D_n$ containing $x$. Fix the first index at $x$. What is left is an edge by face matrix. Only the $d_n(x)$ columns for those triangles can be nonzero. Grouping by the first index separates the deleted entries without counting any of them twice. Thus
\[
 a_n-a_n^\circ\le C_n,\qquad C_n=\sum_{x\in\partial D_n}d_n(x)^{2/3}.
\]
At an old vertex each triangle gives two new triangles. The $3\cdot2^n$ new boundary midpoints each meet two triangles. Consequently
\[
 C_0=3,\qquad C_{n+1}\le rC_n+3r\,2^n.
\]
We have equality for this incidence count on the disk. The inequality suffices even if contributions at a midpoint are grouped together, since $(2k)^{2/3}\le rk$ for integral $k\ge0$. Subtract $C2^{n+1}$ from both sides and use $2C=rC+3r$. Iteration gives $C_n\le C2^n-(C-3)r^n$.

In the gluing proof both the surface value per face and its limit belong to
$[a_n^\circ/6^n,a_n/6^n]$. The length of this single interval is at most $C_n/6^n$. No second boundary loss has to be added. Finally $r^3=4$ implies $1<r<8/5$, so $3<C<12$.
\end{proof}

\Needspace{12\baselineskip}\subsection{Changing the constant while preserving the limit}\label{pr:range}
{\small\sffamily\hyperref[range]{Theorem~\ref*{range}\enspace$\longleftarrow$\enspace p.~\pageref*{range}}}\par
\begin{proof}
Let $r_V,r_E,r_F$ be the three flattening ranks over $\C$. For $0\le s\le b(a)$ take
\[
 \Phi_{a,s}=(3/2-a-s/2)r_V+(a-1/2-s/2)r_E+s r_F .
\]
The three coefficients are nonnegative and sum to one. Each rank decreases weakly under restriction, adds on separated sums and equals $d$ on $\dd_d$. Substitution of \eqref{stageranks} gives the exact identity
\begin{equation}\label{secondterm}
 \Phi_{a,s}(\T(K_n))=a f6^n+(3/2-a)\chi-1+s(1-\beta_2-\chi/2).
\end{equation}
After division by $f6^n$ the limit is $a$. Theorem~\ref{density} gives the reverse inclusion for the range. On the tetrahedron $\chi=2$ and $\beta_2=1$, so $c=2-2a-s$.
\end{proof}


\clearpage
\begin{thebibliography}{99}
\fontsize{9.5}{11.2}\selectfont\raggedright\setlength{\itemsep}{1.0pt}\setlength{\parskip}{0pt}
\bibitem{tomov} L. P. Tomov. \emph{Arithmetic Sensors for Prime Pairs}. Working manuscript in Bulgarian, 21 December 2026, \S\S1, 36--38.
\bibitem{bolker} E. D. Bolker. \href{https://doi.org/10.1090/S0002-9947-1976-0411983-9}{Simplicial geometry and transportation polytopes}. Trans. Amer. Math. Soc. \textbf{217} (1976), 121--142.
\bibitem{deloera} J. A. De Loera and S. Onn. \href{https://doi.org/10.1137/040610623}{All linear and integer programs are slim 3-way transportation programs}. SIAM J. Optim. \textbf{17} (2006), 806--821.
\bibitem{martin} J. L. Martin and V. Reiner. \href{https://doi.org/10.1007/BF02762381}{Cyclotomic and simplicial matroids}. Israel J. Math. \textbf{150} (2005), 229--240.
\bibitem{betti} B. Betti, S. Grate, T. Holleben and F. Salizzoni. \emph{Incidence toric ideals and three-point functions}. \href{https://arxiv.org/abs/2605.23849v1}{arXiv 2605.23849v1}, 2026.
\bibitem{houlberg} A. Houlberg. \href{https://aixiv.online/pdf/2612.06588}{\emph{The Markov degree of multiway tables with fixed line sums and fixed alphabet size}}. aiXiv 2612.06588, 17 December 2026. \href{https://doi.org/10.5281/zenodo.25303631}{Zenodo 25303631}.
\bibitem{edmonds} J. Edmonds. \href{https://doi.org/10.1016/S0167-5060(08)70817-3}{Matroid intersection}. Ann. Discrete Math. \textbf{4} (1979), 39--49.
\bibitem{furue} H. Furue and H. Hirai. \href{https://doi.org/10.1007/s13160-020-00413-3}{On a weighted linear matroid intersection algorithm by deg-det computation}. Japan J. Indust. Appl. Math. \textbf{37} (2020), 677--696.
\bibitem{ganz1} D. Ganz. \emph{The complexity of tensor subrank and border subrank}. \href{https://hexagonmath.org/2612.02495v1}{Hexagon 2612.02495v1}, 15 December 2026.
\bibitem{duval} A. M. Duval, C. J. Klivans and J. L. Martin. \href{https://doi.org/10.1090/S0002-9947-09-04898-3}{Simplicial matrix-tree theorems}. Trans. Amer. Math. Soc. \textbf{361} (2009), 6073--6114.
\bibitem{ganz2} D. Ganz. \emph{Universal Computation in Tensor Rank and Subrank over Subrings of the Rationals}. \href{https://hexagonmath.org/2612.03148v1}{Hexagon 2612.03148v1}, 17 December 2026.
\bibitem{alasmari} F. Alasmari. \emph{Arithmetic Tensor Geometry: A Sharp Local--Global Principle for Integral Restrictions of Diagonal Tensors}. \href{https://hexagonmath.org/2612.04054v1}{Hexagon 2612.04054v1}, 19 December 2026. \href{https://doi.org/10.5281/zenodo.25393045}{Zenodo version 2}.
\bibitem{potapov} V. N. Potapov. \href{https://doi.org/10.1134/S0037446613020146}{Multidimensional Latin bitrades}. Siberian Math. J. \textbf{54} (2013), 317--324.
\bibitem{coshida} T. Coshida. \href{https://aixiv.online/pdf/2612.07844}{\emph{Universality and sharp imbalance thresholds in fixed-alphabet line-sum systems}}. aiXiv 2612.07844, 21 December 2026. \href{https://doi.org/10.5281/zenodo.25466797}{Zenodo 25466797}.
\bibitem{wang} L. Wang. \emph{Three-Point Counting Tensors for Quadratic Polynomial Values, Sieve Parity, and Arithmetic Tensor Geometry}. \href{https://hexagonmath.org/2612.02382v1}{Hexagon 2612.02382v1}, 15 December 2026.
\bibitem{davenport} H. Davenport. \emph{Multiplicative Number Theory}. Third edition, revised by H. L. Montgomery, Springer, 2000.
\bibitem{hatcher} A. Hatcher. \href{https://pi.math.cornell.edu/~hatcher/AT/ATpage.html}{\emph{Algebraic Topology}}. Cambridge University Press, 2002.
\bibitem{euclid} OpenAI. \href{https://github.com/openai/math/tree/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026}{\emph{Euclidean geometry in the asymptotic spectrum of tensors}}. Preprint, 24 November 2026.
\bibitem{atg} OpenAI. \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{\emph{Arithmetic tensor geometry}}. Preprint, 11 December 2026.
\bibitem{cvz} M. Christandl, P. Vrana and J. Zuiddam. \href{https://doi.org/10.1090/jams/996}{Universal points in the asymptotic spectrum of tensors}. J. Amer. Math. Soc. \textbf{36} (2023), 31--79. \href{https://arxiv.org/abs/1709.07851v3}{arXiv 1709.07851v3}.
\bibitem{marte} J. Märte. \emph{Universal Limit Theorem for Spectra of iterated inclusion-uniform Subdivisions}. \href{https://arxiv.org/abs/2212.03006v3}{arXiv 2212.03006v3}, 2022.
\bibitem{mathlibap} The PrimeNumberTheoremAnd contributors and the Mathlib community. \href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/LSeries/WeakPNT.html}{\emph{Weak prime number theorem and arithmetic progressions}}. Lean source. See \code{THIRD_PARTY.md} for adaptations and credits.
\bibitem{sflean} ClassificationOfSurfaces contributors, SF Lean meetup. \href{https://github.com/mccorvie/classification-of-surfaces/tree/e3c7230fe78d7b056a415d9ecae6f77887046b32}{\emph{Classification of Compact Surfaces}}. Lean source, revision \code{e3c7230}. Adapted under Apache 2.0.
\bibitem{tao} T. Tao. \href{https://terrytao.wordpress.com/2016/05/18/a-symmetric-formulation-of-the-croot-lev-pach-ellenberg-gijswijt-capset-bound/}{A symmetric formulation of the Croot--Lev--Pach--Ellenberg--Gijswijt capset bound}. \emph{What’s new}, 18 May 2016.
\bibitem{graph} D. Ganz. \emph{Graph Tensors and the Complexity of Geometric, Partition and Analytic Rank}. \href{https://hexagonmath.org/2612.04195v3}{Hexagon 2612.04195v3}, 2026.
\bibitem{massey} W. S. Massey. \href{https://doi.org/10.1007/978-1-4939-9063-4}{\emph{A Basic Course in Algebraic Topology}}. Graduate Texts in Mathematics 127, Springer, 1991.
\bibitem{ozawa} M. Ozawa. \emph{Arithmetic Tensor Geometry and Lattice Knots: Knot Equivalence, BFACF Filtrations and Spectral Separation}. \href{https://hexagonmath.org/2612.04735v3}{Hexagon 2612.04735v3}, 2026.
\bibitem{aldous} D. Aldous and J. A. Fill. \href{https://www.stat.berkeley.edu/~aldous/RWG/Book_Ralph/Ch3.S6.html}{\emph{Reversible Markov Chains and Random Walks on Graphs}}, \S3.6. Unfinished monograph, 2002, recompiled 2014.
\bibitem{stanley} R. P. Stanley. \href{https://doi.org/10.1016/j.jcta.2016.06.013}{Smith normal form in combinatorics}. J. Combin. Theory Ser. A \textbf{144} (2016), 476--495. \href{https://arxiv.org/abs/1602.00166}{arXiv 1602.00166}.
\bibitem{adelic} OpenAI. \href{https://github.com/openai/math/tree/main/preprints/Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026}{\emph{Adelic comparison for tensors and Hodge filtrations}}. Preprint, 11 December 2026.
\bibitem{simul} OpenAI. \href{https://github.com/openai/math/tree/main/preprints/Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14-2026}{\emph{Simultaneous adelic comparison and arithmetic tensor geometry}}. Preprint, 14 December 2026.
\bibitem{munkres} J. R. Munkres. \emph{Elements of Algebraic Topology}. Addison-Wesley, 1984.
\bibitem{sendovcontrol} L. P. Tomov. \emph{A reciprocal-matrix proof of Sendov's theorem and applications to control theory}. \href{https://arxiv.org/abs/2611.26766}{arXiv 2611.26766}, 2026.
\bibitem{primecontrol} L. P. Tomov. \emph{How Complex Must a Polynomial Controller Be? A Sharp Doubly Logarithmic Degree Threshold for a Growing Arithmetic System}. \href{https://arxiv.org/abs/2612.21130v1}{arXiv 2612.21130v1}, 2026.
\end{thebibliography}
\end{document}